\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[a4paper,margin=1.1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype}
\usepackage{indentfirst}
\usepackage{amsmath,amssymb,amsthm,mathtools,mathrsfs}
\usepackage{booktabs,array,longtable,enumitem}
\usepackage[dvipsnames]{xcolor}
\usepackage[colorlinks=true,linkcolor={red!50!black},citecolor={blue!50!black},urlcolor={blue!75!black}]{hyperref}

\allowdisplaybreaks
\newtheorem{theorem}{Theorem}[section]
\newtheorem{introtheorem}{Theorem}

\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}

\newtheorem{example}[theorem]{Example}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\C}{\mathbb C}
\newcommand{\Z}{\mathbb Z}
\newcommand{\N}{\mathbb Z_{\ge0}}
\newcommand{\Spec}{\operatorname{Spec}}
\newcommand{\Newt}{\operatorname{Newt}}
\newcommand{\Supp}{\operatorname{supp}}
\newcommand{\conv}{\operatorname{conv}}

\newcommand{\ind}{\mathbf 1}
\newcommand{\cI}{\mathcal I}

\newcommand{\ubar}{\bar u}
\newcommand{\vbar}{\bar v}

\numberwithin{equation}{section}
\hypersetup{pdftitle={Laurent phenomenon algebras on minuscule Grassmannians and their mirrors},pdfauthor={Jiarui Fei},pdfsubject={Laurent phenomenon algebras, intrinsic mirrors, and theta functions},pdfkeywords={Laurent phenomenon algebras, minuscule Grassmannians, mirror symmetry, theta functions, Newton polytopes, Coxeter boundaries}}

\title[LP algebras on minuscule Grassmannians]{\small Laurent Phenomenon Algebras on Minuscule Grassmannians\\and their Mirrors}
\author{Jiarui Fei}
\address{School of Mathematical Sciences, Shanghai Jiao Tong University}
\email{jiarui@sjtu.edu.cn}
\thanks{The author was supported in part by the National Natural Science Foundation of China (Nos.~12131015 and 12571038).}
\subjclass[2020]{Primary 13F60, 14J33; Secondary 14M15, 14M17, 14M25.}
\keywords{Laurent phenomenon algebras, minuscule Grassmannians, mirror symmetry, theta functions, Newton polytopes, Coxeter boundaries.}

\begin{document}
\begin{abstract}
We construct Laurent phenomenon (LP) seeds whose upper algebras are the
homogeneous coordinate rings of the half-spin Grassmannians and the
Freudenthal variety. The frozen coordinate lines form a Coxeter orbit and
define an anticanonical divisor. For these varieties and for the Cayley
plane with the seed of Daisey and Ducat, we identify the Keel--Yu mirror
of the affine boundary complement with an explicit upper LP algebra
after specializing the curve-class parameters to one. We determine the theta function of each
boundary component and hence the superpotential. The half-spin formulas
are uniform in the rank. In the exceptional cases we compute the theta
functions from contact orders and Laurent divisibility. The mirror
identifications hold over the integers, and the intrinsic theta basis is
valuatively independent in every reachable seed.
\end{abstract}
\maketitle
\setcounter{tocdepth}{1}
{\tableofcontents}
\section*{Introduction}
	\phantomsection
\emph{Laurent phenomenon algebras} (LP algebras), introduced by Lam and Pylyavskyy, generalize
cluster algebras by allowing irreducible exchange polynomials with more than
two terms \cite{LP}. A seed assigns an exchange polynomial to each
\emph{mutable variable}. Mutation replaces one such variable and leaves
the coefficient variables, called \emph{frozen variables}, fixed.
Daisey and Ducat constructed a finite-type LP algebra on the homogeneous
coordinate ring of the Cayley plane \cite{DD}. We construct LP seeds
for the half-spin Grassmannians and the Freudenthal variety. In all
three families we identify the intrinsic mirror of the open variety
obtained by inverting the frozen variables.

For a simple group $G$, a \emph{Coxeter element} in its Weyl group
is a product of the simple reflections, each taken once. Its order is
the Coxeter number $h(G)$. In the Cayley-plane seed the frozen coordinate
lines form a full orbit of a Coxeter element. For a parabolic subgroup
$P\subsetneq G$, let the \emph{Fano index} of $G/P$ be the largest
positive integer dividing its anticanonical class. This index equals
$h(G)$ precisely when $P$ is maximal and its fundamental weight is
\emph{minuscule}, meaning that the weights of the corresponding
irreducible representation form one Weyl-group orbit (Proposition~\ref{prop:index-minuscule}). In that case a full
Coxeter orbit of linear sections defines an anticanonical divisor.
We ask when these sections can serve as frozen variables of an LP seed.

For example, Scott's cluster algebra on
$\operatorname{Gr}(k,N)$ has the $N$ cyclic interval Pl\"ucker coordinates as
frozen variables \cite{Scott}. Projective space admits a rank-zero seed, and
the relation $uv=\sum_{i=1}^{r-1}a_i b_i$ defines a rank-one seed on the
even-dimensional quadric $D_r/P_1$, with the $a_i,b_i$ frozen. We consider the half-spin Grassmannians $X_n=\operatorname{OG}^{+}(n,2n)$
for $n\ge4$, the Cayley plane $E_6/P_6$, and the Freudenthal variety
$E_7/P_7$. Here $P_i$ is the maximal parabolic at node $i$ in
Bourbaki numbering.
The polarized isomorphism $B_n/P_n\simeq D_{n+1}/P_{n+1}$ allows us to
treat the type-$B$ case together with type~$D$.

\subsection*{Coordinate rings and anticanonical boundaries}

Let $\mathcal O_X(1)$ denote the primitive ample generator of
$\operatorname{Pic}(X)$. Write
\[ R_X=\bigoplus_{d\ge0}H^0(X,\mathcal O_X(d)),\qquad D=\sum_{i=1}^{h}\{a_i=0\}, \]
where $h=h(G)$ and $a_1,\ldots,a_h$ span the coordinate lines in
the chosen Coxeter orbit. Write $\widehat X=\Spec R_X$ for the affine cone.
We call $D$ the \emph{Coxeter boundary}.
The seeds are defined over $S_X=\mathbb C[a_1,\ldots,a_h]$, with these
variables kept polynomial. Write $\Sigma_X$ for the chosen seed. Its
\emph{mutable rank} is the number of mutable variables. Following
\cite{LP}, we write $\mathcal A(\Sigma_X)$ for the $S_X$-algebra
generated by the mutable variables in all reachable seeds and
$\mathcal U(\Sigma_X)$ for the \emph{upper LP algebra}, the intersection
of all seed Laurent rings over $S_X$. Daisey and Ducat use the upper
algebra convention \cite[Definition~2.6]{DD}.

\begin{introtheorem}\label{thm:intro-source}
For each seed $\Sigma_X$ described in Part~I, the upper LP algebra
$\mathcal U(\Sigma_X)$ equals the homogeneous coordinate ring $R_X$.
For the half-spin Grassmannians and the Cayley plane we also have
$\mathcal A(\Sigma_X)=R_X$. The half-spin seed has mutable rank
$\binom{n-2}{2}$, with interval Pfaffians as mutable variables. The
Cayley-plane seed has rank five and is due to Daisey and Ducat. The
Freudenthal seed has mutable rank ten and eighteen frozen variables.
The half-spin seeds have infinitely many cluster variables for
$n\ge7$, as does the Freudenthal seed.
\end{introtheorem}

For the half-spin Grassmannians, we combine the multidimensional cube
recurrence of Henriques--Speyer \cite{HS} with the wiring-diagram
construction of Lam and Pylyavskyy \cite{LP}. Signed Pfaffians satisfy the
exchange relations, and two complementary wiring charts identify the
upper LP algebra with $R_{X_n}$. Every spinor coordinate is a cluster
variable, yielding the asserted equality with $\mathcal A(\Sigma_{X_n})$.
For the Freudenthal variety, five mutations connect our seed to an
auxiliary chart. Laurent expansions and prime factorization in these
charts give the coordinate-ring equality. In both families, alternating
two mutations produces infinitely many variables in the stated ranks.
The finite-type conjecture of Daisey and Ducat concerns the existence
of a positive seed \cite[Conjecture~6.1]{DD}.

\subsection*{Intrinsic mirrors and boundary functions}

For each $X$ above, consider the affine boundary complement
$U_X=\operatorname{Spec}R_X[(a_1\cdots a_h)^{-1}]$. It is a smooth
affine \emph{log Calabi--Yau variety}. The logarithmic volume form
of the initial torus extends over $U_X$ without zeros or poles and
has at most simple poles along the compactifying boundary.
Choose a smooth projective compactification $Y$ as in \cite[\S2]{KY},
and write $\operatorname{NE}(Y)$ for the monoid of effective numerical
curve classes. The \emph{intrinsic mirror algebra} $A_Y$ of Keel and
Yu has a theta basis $\{\vartheta_m\}$ over the monoid ring
$\mathbb Z[\operatorname{NE}(Y)]$ \cite{KY,KWY}. Here $m$ ranges over
the integral points of the \emph{essential skeleton} of $U_X$.
In the initial torus these are the monomial valuations of integral
weight, hence are indexed by the cocharacter lattice. We study the algebra
\[ A_{\mathrm{int}}(U_X)_1 =A_Y\otimes_{\mathbb Z[\operatorname{NE}(Y)],\,q^\beta\mapsto1}\mathbb C. \]
The specialization is independent of the compactification
\cite[Proposition~17.3(1) and Remark~17.8]{KY}. The subscript $1$
records the specialization of the curve-class parameters. The Laurent
coefficient characters remain independent. We write $\Theta_m$
for the Laurent expansion of $\vartheta_m$ in a specified chart.
When we fix the torus coordinates and their identification with the
theta labels, we call the chart \emph{marked}.

A \emph{Newton polytope} is the convex hull of the exponents with
nonzero coefficient in a Laurent polynomial.
The order of vanishing along each boundary component $b$ determines
a theta label. We identify the corresponding \emph{boundary theta
function} $W_b$ on the mirror. Their sum
$W=\sum_bW_b$ is the \emph{superpotential}.

\begin{introtheorem}\label{thm:intro-mirror}
For each $X$, we construct a mirror seed $\Sigma_X^\vee$ and regular
functions $W_b$ for which the intrinsic Laurent expansion induces an isomorphism
\[ \Phi_X:A_{\mathrm{int}}(U_X)_1\xrightarrow{\ \sim\ } \mathcal U(\Sigma_X^\vee). \]
It preserves the full lattice of coefficient characters and identifies
each boundary theta function with $W_b$. These upper LP algebras are
finitely generated, normal, and factorial.
\end{introtheorem}

The table gives the mutable ranks of the coordinate-ring and mirror
seeds. The unit rank is the rank of the mirror's unit group modulo constants.

\begin{center}
\begin{tabular}{@{}lrrrrl@{}}
\toprule
$X$ & $\dim\widehat X$ & Source rank & Mirror rank & Unit rank & Mirror seed\\
\midrule
$D_n/P_n$ & $\binom n2+1$ & $\binom{n-2}{2}$ & $n(n-3)/2$ & $n+1$ & \S\ref{subsec:spinor-mirror-seed}\\
$E_6/P_6$ & $17$ & $5$ & $10$ & $7$ & \S\ref{subsubsec:e6-mirror-seed}\\
$E_7/P_7$ & $28$ & $10$ & $20$ & $8$ & \S\ref{subsubsec:e7-mirror-seed}\\
\bottomrule
\end{tabular}
\end{center}
For the Cayley-plane mirror, Proposition~\ref{e6mirror:thm:main} also
proves that the generated LP algebra equals the upper LP algebra.

We use the intrinsic Laurent expansion of \cite[Proposition~A.5]{ThetaBases}.
Regular functions on each minuscule variety bound the possible
exponents. Contact counts determine the wall functions, and Laurent
divisibility identifies the boundary theta functions within these bounds.
For the Cayley plane the resulting functions
generate the proposed mirror algebra. For the half-spin and Freudenthal
varieties we show that the initial and adjacent charts account for all
prime divisors, then apply \cite[Proposition~B.8]{ThetaBases}.

For the half-spin family, let $m=n-1$. In the triangular coordinates
$y_{ab}$ ($1\le a\le b\le m$), with $\mathfrak q$ the character dual
to scalar multiplication on the cone, the superpotential is
\[ W=y_{11} +\sum_{1\le a<b\le m}\frac{y_{a+1,b}}{y_{ab}} +\sum_{1\le a\le b<m}\frac{y_{a,b+1}}{y_{ab}} +\frac{\mathfrak q}{y_{mm}}. \]
The Newton polytopes of the boundary sums control the possible missing
divisors. The Cayley-plane mirror has a smooth complete-intersection
presentation. For the Freudenthal mirror, twenty binomial exchanges
give eighteen boundary functions and a forty-term superpotential.
Its global comparison uses an exact finite calculation of divisorial
valuations.

\subsection*{Integral forms and theta bases}

In a Laurent chart, the \emph{Gauss valuation} of weight $w$ assigns to a
nonzero Laurent polynomial the minimum of $\langle a,w\rangle$ over
its exponents $a$, with the convention $\nu(0)=+\infty$.
A family is \emph{valuatively independent} if, whenever finitely many
scalars are chosen and at least one is nonzero, the valuation of the
resulting sum is the minimum valuation among its nonzero summands.
Here the scalars carry the trivial valuation.
An \emph{extended cluster monomial} is a monomial of coefficient one
in a single seed, with nonnegative exponents on mutable variables and
arbitrary exponents on invertible frozen variables.

\begin{introtheorem}\label{thm:intro-bases}
The comparisons descend to the specified integral counting algebras
and upper LP algebras over their Laurent coefficient rings. In every
reachable seed, the intrinsic theta functions are integral Laurent
polynomials and are valuatively independent for every real
Gauss valuation. Thus the Newton polytope of a finite signed sum is
the convex hull of the Newton polytopes of its nonzero theta terms.
Every regular extended cluster monomial agrees up to sign with an intrinsic
theta function. The theta function is the signed representative whose least term
in the marked chart has positive coefficient, for the order fixed
in \S\ref{sec:newton-program}.
\end{introtheorem}

The integral comparison follows from primitive exchange polynomials and
the coefficient-one leading terms of the theta functions. For valuative
independence we use \cite[Theorem~4.10]{ThetaBases}, which extends the
methods of \cite{CMMM} to these Laurent charts. In the $D_4$ mirror, every
theta function is an extended cluster monomial. The basis is
\emph{atomic} in the LP seed charts. A function has nonnegative
integral Laurent coefficients in every chart exactly when its theta
coefficients are nonnegative integers.

\subsection*{The projective complement}

A frozen linear section trivializes the tautological line bundle on
$X^\circ=X\setminus D$, giving $U_X\simeq X^\circ\times\mathbb G_m$.
The split torus factor contributes the character $\mathfrak q$ to the
mirror coefficient ring. By the torus product formula \cite[Lemma~3.7]{ThetaBases},
\[ A_{\mathrm{int}}(U_X)_1\simeq A_{\mathrm{int}}(X^\circ)_1[\mathfrak q^{\pm1}]. \]
The fibre $\mathfrak q=1$ is therefore the marked intrinsic mirror of
the projective complement. This specialization of a torus character
is distinct from the earlier specialization $q^\beta=1$.

We work over $\mathbb C$ except in the integral comparisons of
Part~II. We write $\mathbb N=\mathbb Z_{\ge0}$.

\part{Laurent phenomenon structures}
\section{The index condition and Coxeter boundaries}
\label{sec:index-boundary}

Let $G$ be a connected simple complex algebraic group, with Coxeter
number $h(G)$.  We may replace $G$ by its simply connected cover.
For a Fano variety $X$, let $\iota(X)$ be the largest positive integer
dividing $-K_X$ in $\operatorname{Pic}(X)$.

\begin{proposition}\label{prop:index-minuscule}
For a proper parabolic subgroup $P\subset G$, the index
satisfies $\iota(G/P)\le h(G)$. Equality holds if and only if $P$ is maximal at a minuscule node.
\end{proposition}
\begin{proof}
Let $I$ be the set of simple roots of the Levi subgroup and let $J$ be
its complement.  Write $\rho$ and $\rho_I$ for the half-sums of the
positive roots of $G$ and of the Levi, and let $w_I$ be the longest
Levi Weyl-group element.  The anticanonical weight is $2\rho-2\rho_I=\rho+w_I\rho$
\cite[\S2.7]{KP}. Here $\alpha_j^\vee$ denotes a simple coroot and
$\operatorname{ht}$ denotes height in the simple coroot basis.
For $j\in J$, its coefficient at the fundamental weight $\omega_j$ is
\[ r_j=\langle\rho+w_I\rho,\alpha_j^\vee\rangle =1+\operatorname{ht}(w_I\alpha_j^\vee), \qquad \iota(G/P)=\gcd_{j\in J}r_j. \]
The coefficient of $\alpha_j^\vee$ in $w_I\alpha_j^\vee$ is one,
so this is a positive coroot.  Let $\Theta^\vee$ be the highest root
of the dual root system.  It is the unique positive coroot of maximal height, namely $h(G)-1$.
Thus $r_j\le h(G)$.

If the gcd is $h(G)$, then every $r_j=h(G)$ and
$w_I\alpha_j^\vee=\Theta^\vee$.  The left side has coefficient zero
at each node of $J\setminus\{j\}$, whereas the highest coroot has
full support.  Thus $J=\{j\}$.  Its coefficient at $j$ is one, which
is precisely the minuscule criterion
$\langle\omega_j,\Theta^\vee\rangle=1$.

Conversely, suppose $J=\{j\}$ and $\omega_j$ is minuscule.  Pairing
the anticanonical weight $r_j\omega_j$ with $\Theta^\vee$ gives
$r_j=h(G)-1+\operatorname{ht}(w_I\Theta^\vee)$.
The last coroot still has coefficient one at $j$, so it is positive.
Therefore $r_j\ge h(G)$, and equality follows from the upper bound.
\end{proof}

The use of the dual root system matters in non-simply-laced type.
For example, the cominuscule variety $C_r/P_r$ ($r\ge2$) has index
$r+1$, whereas $h(C_r)=2r$ \cite[\S2.1]{CMP}.
With Bourbaki numbering, the complete list is
\[ A_n/P_i\ (1\le i\le n),\quad B_n/P_n,\quad C_n/P_1,\quad D_n/P_1,D_n/P_{n-1},D_n/P_n,\quad E_6/P_1,E_6/P_6,E_7/P_7. \]
Type $A$ has the Grassmannian cluster structures of \cite{Scott};
$C_n/P_1$ is projective space, and $D_n/P_1$ is an even quadric.
We concentrate on the half-spin and exceptional varieties.  The
polarized isomorphism
$B_n/P_n\simeq D_{n+1}/P_{n+1}$
accounts for type $B$.

Suppose $H$ is the primitive ample generator of $\operatorname{Pic}(G/P)$
and $-K_{G/P}=hH$.  A product of $h$ nonzero linear sections defines an
anticanonical divisor.  A full Coxeter orbit specifies such sections
compatibly with the Weyl-group action.  The existence of an LP chart
with these sections frozen is an additional assertion, established by
the constructions below.  The affine cone has dimension $\dim(G/P)+1$,
so such a seed has mutable rank $\dim(G/P)+1-h$.

\begin{proposition}
\label{prop:coxeter-highest-orbit}
Fix a simple-root system and a fundamental weight $\omega_k$ of a finite
irreducible root system.  As $c$ ranges over products of all the simple
reflections, each used once, the sets $\langle c\rangle\omega_k$ are
Weyl-equivalent.
\end{proposition}
\begin{proof}
Since the finite Dynkin diagram is a tree, any two Coxeter words
are related by cyclic rotations and commutations of commuting
reflections \cite[Propositions~2.3 and~4.1]{Eriksson}.  Commutations leave the element
unchanged.  Consider a rotation from $c=s_i v$ to $c'=v s_i=s_i c s_i$.
The reflection $s_i$ takes $\langle c\rangle\omega_k$ to
$\langle c'\rangle(s_i\omega_k)$. For $i\ne k$ we have
$s_i\omega_k=\omega_k$. For $i=k$ all factors of $v$ fix $\omega_k$,
so $s_i\omega_k=(c')^{-1}\omega_k$. In either case the image is
$\langle c'\rangle\omega_k$.
\end{proof}

\section{Upper Laurent phenomenon algebras}
\label{sec:upper-algebras}
\label{sec:newton-global}

We use Lam--Pylyavskyy's convention for LP mutation \cite[Section~2]{LP}, including the normalized exchange Laurent polynomials.
Let $S$ be a unique factorization domain (UFD), let $r\ge1$, and write
$\mathcal F=\operatorname{Frac}(S)(x_1,\ldots,x_r)$.
An \emph{LP seed} consists of the algebraically independent variables $x_i$
and irreducible polynomials $F_i\in S[x_1,\ldots,x_r]$ such that $F_i$
is independent of $x_i$ and is not divisible by any $x_j$.
Following Lam--Pylyavskyy, we associate to $F_i$ an
\emph{exchange Laurent polynomial}
$\widehat F_i=F_i/M_i$,
where $M_i$ is a monomial in the other mutable variables.  Mutation
replaces $x_i$ by $x_i'=\widehat F_i/x_i$ and updates the exchange
polynomials by the substitution and cancellation rule of \cite[\S2]{LP}.
The $x_i$ are the mutable variables. Together with the frozen
variables they form the \emph{extended cluster}.

\subsection{The Laurent intersection}

Write $\mu_i t$ for mutation of a seed $t$ in direction $i$ and
$t'\sim t$ when $t'$ is obtained from $t$ by a sequence of mutations.
The Laurent ring of $t$, its \emph{upper bound}, and the upper LP algebra are
\[ L(t)=S[x_1^{\pm1},\ldots,x_r^{\pm1}],\qquad \operatorname{UB}(t)=L(t)\cap\bigcap_{i=1}^{r}L(\mu_i t), \qquad \mathcal U(t)=\bigcap_{t'\sim t}L(t'). \]
The LP algebra $\mathcal A(t)$ is the $S$-algebra generated by all
cluster variables of seeds mutation-equivalent to $t$.  The Laurent phenomenon gives
$\mathcal A(t)\subseteq\mathcal U(t)$ \cite{LP}.

We use the following LP starfish theorem of Fei \cite[Theorem~1.3]{Fei}.

\begin{theorem}
\label{thm:newton-starfish}
The finite upper bound is invariant under LP mutation over $S$.
Consequently,
\[ \mathcal U(t)=L(t)\cap\bigcap_{i=1}^{r}L(\mu_i t). \]
\end{theorem}

We apply the theorem over polynomial coefficient rings in Part I and
Laurent coefficient rings in Part II. It allows repeated exchange
polynomials and nontrivial normalizing monomials. In rank zero, the finite upper bound and the upper LP algebra both equal $S$.

\subsection{Laurent regularity and boundary valuations}

Set $L_0=L(t)$ and $L_i=L(\mu_i t)$.  Expand an element of $L_0$ as
$f=\sum_k x_i^k f_{i,k}$, with $f_{i,k}\in S[x_j^{\pm1}:j\ne i]$.  Substitution of
$x_i=F_i/(M_i x_i')$ gives
\begin{equation}
\label{eq:newton-divisibility}
 f\in L_i
 \quad\Longleftrightarrow\quad
 F_i^{-k}\mid f_{i,k}\quad\text{for every }k<0.
\end{equation}
Indeed, $M_i$ is a unit in this coefficient ring, and distinct powers of
$x_i'$ cannot cancel.  On a fixed finite support, these conditions are
linear equations for the coefficients of $f$.

No mutable variable divides $F_i$, so it remains a nonunit prime in
$S[x_j^{\pm1}:j\ne i]$ and hence in $L_i$. We call
$\nu_i=\operatorname{ord}_{F_i}$ in the adjacent Laurent ring the
corresponding \emph{boundary valuation}.
It satisfies
\[ \nu_i(x_j)=\delta_{ij},\qquad \nu_i(f)=\min_k\{k+\operatorname{ord}_{F_i}(f_{i,k})\}. \]
The independent coordinate $x_i'$ again prevents cancellation.
The starfish theorem therefore gives
\begin{equation}
\label{eq:newton-valuative-membership}
 \mathcal U(t)=\{f\in L_0:\nu_i(f)\ge0\text{ for all }i\}.
\end{equation}

For later use, suppose that $F_i=F$ for $i\in I$, that $F$ is
independent of the variables indexed by $I$, and that no other normalization
factors occur.  Then
\[ \widehat F_i=\frac{F}{\prod_{j\in I\setminus\{i\}}x_j}, \qquad x_i'=\frac{F}{\prod_{j\in I}x_j}. \]
The coefficient of $\prod_{i\in I}x_i^{k_i}$ must then be divisible by
$F^{\max(\{0\}\cup\{-k_i:i\in I\})}$. This condition for every exponent
vector suffices for regularity in the adjacent charts indexed by $I$.
This follows by imposing \eqref{eq:newton-divisibility} for each $i$.

Pompili determines the units of an upper LP algebra and proves
factoriality when it equals its upper bound
\cite[Proposition~5.14(1) and Theorem~5.19]{Pompili}. Daisey proves
primality of the cluster variables over a coefficient UFD by computing
their boundary orders \cite[Lemma~3.4]{Daisey}. We give the valuation
argument here to identify the other prime elements explicitly.

\begin{proposition}
\label{thm:newton-ufd}
The upper LP algebra $\mathcal U(t)$ is a UFD.  If $P$ is irreducible in
$L_0$, then
$P^\circ=P\prod_i x_i^{-\nu_i(P)}$
is prime in $\mathcal U(t)$.  These elements and the initial variables
represent all prime elements up to associates, and
$\mathcal U(t)^\times=S^\times$.
\end{proposition}
\begin{proof}
All boundary orders of $P^\circ$ are zero, so
$P^\circ\in\mathcal U(t)$ by \eqref{eq:newton-valuative-membership}.
If $P^\circ$ divides an element of $\mathcal U(t)$ in $L_0$, the
quotient has nonnegative boundary orders and belongs to $\mathcal U(t)$.
Primality in $L_0$ therefore implies primality in $\mathcal U(t)$.
Likewise, for $f\in\mathcal U(t)$ we have
$f\in x_i\mathcal U(t)$ exactly when $\nu_i(f)>0$, so each $x_i$ is prime.  Factor a nonzero $f\in\mathcal U(t)$ in
$L_0$ and normalize its irreducible factors.  The result is
\[ f=c\prod_i x_i^{\nu_i(f)}\prod_j(P_j^\circ)^{e_j}, \qquad c\in S^\times, \]
with nonnegative exponents.  This is a finite factorization into primes;
no Noetherian hypothesis is required.  Finally, a unit and its inverse
have boundary order zero, so the mutable exponents in a Laurent unit
must vanish.
\end{proof}

\subsection{Rank-one charts and extension across codimension two}

Let $s_i=\prod_{j\ne i}x_j$ and
$B_0=S[x_1,\ldots,x_r,x_1',\ldots,x_r']$.  Localizing the finite
intersection at $s_i$ gives
\begin{equation}
\label{eq:newton-rank-one}
 \mathcal U(t)[s_i^{-1}]=B_0[s_i^{-1}]=L_0\cap L_i
 =\frac{S[x_j^{\pm1}:j\ne i][x_i,x_i']}
        {(x_ix_i'-F_i/M_i)}.
\end{equation}
All other adjacent rings contain $L_0$ after this localization, and the
last equality follows from \eqref{eq:newton-divisibility}.
If $S$ is a finitely generated $\C$-algebra, the open set
$X^\circ=\operatorname{Spec}B_0\setminus V(s_1,\ldots,s_r)$
is quasi-affine of finite type and has ring of global functions
$\mathcal U(t)$.  If $S$ is smooth over $\C$, these \emph{rank-one charts} are smooth
whenever $F_i=0$ is smooth in $\operatorname{Spec}S[x_j^{\pm1}:j\ne i]$.
For polynomial or Laurent polynomial coefficient rings, the rational
logarithmic forms in the mutable and coefficient coordinates agree
up to sign under mutation.

\begin{proposition}
\label{prop:newton-hartogs}
Let $B_0\subseteq B\subseteq\mathcal U(t)$ be an intermediate ring
and let $J=(s_1,\ldots,s_r)B$. Here $(B:_{\operatorname{Frac}B}J^m)$ consists of the fractions $u$
such that $uJ^m\subseteq B$. Then
\[ \mathcal U(t)=\bigcap_iB[s_i^{-1}] =\bigcup_{m\ge0}(B:_{\operatorname{Frac}B}J^m). \]
If $B$ is Noetherian, then $\operatorname{depth}_J B\ge2$ suffices
for $B=\mathcal U(t)$. In particular, this equality holds if $B$ is
Noetherian and normal and $V(J)$ has codimension at least two.
\end{proposition}
\begin{proof}
Write $D(s_i)$ for the principal open set where $s_i$ is invertible.
By \eqref{eq:newton-rank-one}, the three rings agree there.
A fraction regular on every $D(s_i)$ has denominator ideal containing
a power of each $s_i$, hence a power of $J$. This proves the saturation
formula. For normal $B$, the open set contains every height-one point
when $V(J)$ has codimension at least two. Intersecting the corresponding
local rings gives $B$. The depth condition likewise gives extension
across $V(J)$.
\end{proof}

\begin{lemma}\label{lem:homogeneous-cone}
Let $X=G/P$ be a positive-dimensional homogeneous variety with Picard group generated by the primitive ample line
bundle $\mathcal O_X(1)$. Then its homogeneous coordinate ring $R_X$
is factorial, and every nonzero element of degree one is prime.
\end{lemma}
\begin{proof}
The homogeneous embedding is projectively normal, and $R_X$ is
generated in degree one; see \cite{Brion}. The punctured cone is
$\mathcal O_X(-1)^\times$. Since the vertex has codimension at least
two, the class-group formula for the affine cone
\cite[II, Exercise~6.3]{Hartshorne} gives
\[ \operatorname{Cl}(R_X)=\operatorname{Pic}(X)/\mathbb Z[\mathcal O_X(1)]=0. \]
Thus $R_X$ is factorial. A nonzero degree-one element is irreducible
in a positively graded domain with degree-zero part $\C$, and is
therefore prime.
\end{proof}

\section{Half-spin Grassmannians}
\label{sec:classical-spinor}

Let $n\ge4$ and $m=n-1$. Write $X=\operatorname{OG}^{+}(n,2n)$
for one component of the Grassmannian of maximal isotropic subspaces
of $\mathbb C^{2n}$, and $R_X=\mathbb C[\widehat X]$ for its cone ring.
The half-spin polarization $H$ is the primitive ample generator.  Thus
$\dim X=m(m+1)/2$ and $\dim R_X=m(m+1)/2+1$.  We index the
coordinates by subsets of $[m]=\{1,\ldots,m\}$; the resulting boundary also gives the
type-$B_m$ construction in Remark~\ref{rem:spinor-type-b}.

\subsection{Signed principal Pfaffians and the interval seed}

Let $p_I$, for even subsets $I\subseteq[m+1]$, denote the degree-one
spinor coordinates.  Our convention on the standard big cell is
$p_I=t\operatorname{Pf}(B_I),\qquad p_{\varnothing}=t$,
where $t$ is the cone coordinate, $B$ is a skew-symmetric
$(m+1)\times(m+1)$ matrix, and $B_I$ is its principal submatrix
with indices in increasing order.  These coordinates generate
$R_X$ and satisfy the quadratic \emph{Wick relations}; see \cite{Rincon}.
For every $S\subseteq[m]$, define
\[
S^+=
 \begin{cases}S,&|S|\text{ even},\\S\cup\{m+1\},&|S|\text{ odd},\end{cases}
 \qquad
 \epsilon(k)=
 \begin{cases}-1,&k\equiv0\pmod4,\\1,&\text{otherwise},\end{cases}
 \qquad q_S=\epsilon(|S|)p_{S^+}.
\]
This is a signed relabeling of all spinor coordinates.  In particular,
$q_{\varnothing}=-p_{\varnothing}$.  Write
\[ z=q_{\varnothing},\qquad X_{ij}=q_{[i,j]} \quad(1\leq i\leq j\leq m),\qquad X_{i,i-1}=z. \]

The frozen and mutable variables are, respectively,
\begin{equation}
\label{eq:spin-frozen}
\begin{aligned}
\mathcal B_m&=\{z\}\cup\{X_{1j}:1\leq j\leq m\}
                    \cup\{X_{im}:2\leq i\leq m\},
                    \\
 \mathcal M_m&=\{X_{ij}:2\leq i\leq j\leq m-1\}.
\end{aligned}
\end{equation}
We use the polynomial coefficient ring $S_m=\mathbb C[\mathcal B_m]$;
the frozen variables are not inverted.  Define
\begin{equation}
\label{eq:spin-singleton}
 F_{ii}=X_{i-1,i-1}X_{i,i+1}+zX_{i-1,i+1}
                         +X_{i+1,i+1}X_{i-1,i},
 \qquad 2\leq i\leq m-1,
\end{equation}
and, for $2\leq i<j\leq m-1$, define
\begin{equation}
\label{eq:spin-interval}
 \begin{split}
 F_{ij}={}&X_{i-1,j-1}X_{i+1,j}X_{i,j+1}
       +X_{i+1,j-1}X_{i-1,j}X_{i,j+1}\\
       &+X_{i-1,j+1}X_{i,j-1}X_{i+1,j}
       +X_{i+1,j+1}X_{i,j-1}X_{i-1,j}.
 \end{split}
\end{equation}
All factors on the right are members of the extended cluster.

\begin{theorem}\label{thm:spinor-uniform-lpa}
For every $m\geq3$, \eqref{eq:spin-frozen}--\eqref{eq:spin-interval}
define a Laurent phenomenon seed $\Sigma_m$ in $\operatorname{Frac}(R_X)$.
Its $2m$ frozen coordinate lines form a full Coxeter orbit.  Its mutable rank is $\binom{m-1}{2}$, and its initial exchange
Laurent polynomials satisfy $\widehat F_{ij}=F_{ij}$.  With polynomial
frozen coefficients,
\[ \mathcal A_{S_m}(\Sigma_m) =\mathcal U_{S_m}(\Sigma_m) =R_X. \]
Every nonfrozen $q_S$ is a cluster variable in a reachable wiring seed.
\end{theorem}

There are $m-2$ quadratic three-term exchanges and
$\binom{m-2}{2}$ cubic four-term exchanges. Their first mutants
therefore have degrees one and two, respectively. The cube recurrence
below gives the degree-one mutations.

\subsection{The Coxeter orbit and the anticanonical boundary}

For type $D_{m+1}$ take
\[ \alpha_i=e_i-e_{i+1}\quad(1\leq i\leq m),\qquad \alpha_{m+1}=e_m+e_{m+1},\qquad c_D=s_1\cdots s_{m+1}, \]
where the rightmost reflection acts first.  Then
\[ e_1\longmapsto e_2\longmapsto\cdots\longmapsto e_m \longmapsto-e_1,\qquad e_{m+1}\longmapsto-e_{m+1}. \]
Encode the half-spin weight
$\frac12\sum_{i=1}^{m+1}e_i-\sum_{i\in I}e_i$, with $|I|$ even,
by $S=I\cap[m]$.  The induced operation on labels is
\[
c_D(S)=\{i+1:i\in S,\ i<m\}\cup
 \begin{cases}\{1\},&m\notin S,\\\varnothing,&m\in S.\end{cases}
\]
Its orbit through $\varnothing$ is
\begin{equation}
\label{eq:spin-coxeter-orbit}
 \varnothing,[1,1],[1,2],\ldots,[1,m],[2,m],\ldots,[m,m].
\end{equation}
The $2m$ entries are distinct and are exactly the frozen labels.
Replacing weight vectors by dual coordinate functions gives the same
permutation of their one-dimensional weight spaces.

If $\mathcal S$ is the tautological bundle, then
\[ T_{X}\simeq\Lambda^2\mathcal S^*,\qquad \det\mathcal S^*\simeq\mathcal O(2H),\qquad -K_{X}=2mH. \]
Thus the sum of the frozen hyperplane divisors is anticanonical.
The frozen coordinates are pairwise nonassociate degree-one primes by
Lemma~\ref{lem:homogeneous-cone}, so the components are reduced and distinct.

\subsection{The signed cube recurrence}

For distinct $a<b<c$ outside $S\subseteq[m]$, use $Sa$, $Sab$, and
similar expressions for unions with the indicated indices.  The Wick
relations give
\begin{equation}
\label{eq:spin-cube}
 q_{Sac}q_{Sb}=q_Sq_{Sabc}+q_{Sab}q_{Sc}+q_{Sbc}q_{Sa}.
\end{equation}
This identity holds for every common subset $S$. To check the signs,
write $P_T=p_{T^+}$.  The unsigned identity is
\[ P_{Sac}P_{Sb}+P_SP_{Sabc}=P_{Sab}P_{Sc}+P_{Sbc}P_{Sa}. \]
For even $|S|$, this is the four-index principal-Pfaffian identity
with additional indices $a,b,c,m+1$.  For odd $|S|$, it is the odd-base
Wick identity on the same four additional indices.  Ordering common
indices before the additional indices introduces in every product the
same sign: each element of $\{a,b,c,m+1\}$ occurs exactly once outside
the two copies of $S$.  The identities therefore hold also when elements
of $S$ are interleaved with $a,b,c$.  Finally, the identity
$\epsilon(k)\epsilon(k+3)=-\epsilon(k+1)\epsilon(k+2)$ converts the unsigned identity into \eqref{eq:spin-cube}.

Equation \eqref{eq:spin-cube} is the multidimensional cube recurrence
of Henriques--Speyer \cite{HS}. Their bigraded projective quotient
for $m$ cube directions is $\operatorname{IG}(m-1,2m)$. The grading
here is the ordinary homogeneous grading of the half-spin cone,
in which each principal Pfaffian coordinate has degree one.

\subsection{Wiring diagrams and LP mutation}

We use a \emph{reduced wiring diagram} for the longest permutation on $m$
wires, labeled $1,\ldots,m$ from top to bottom at the left boundary.
Label each chamber by the set of wires above it.  The unbounded
chambers have the labels \eqref{eq:spin-coxeter-orbit}.  The reduced word
$(s_1)(s_2s_1)\cdots(s_{m-1}\cdots s_1)$
has chamber collection
$\{\varnothing\}\cup\{[i,j]:1\leq i\leq j\leq m\}$.
Its bounded singleton chambers are triangular, and its other bounded
chambers are quadrilateral.

For an arbitrary bounded chamber $r$, let $s_1,\ldots,s_d$ be its
neighboring chambers across its sides, in cyclic order.  Let $c_i$ denote the chamber
opposite $r$ at the vertex between sides $s_i$ and $s_{i+1}$, with
cyclic subscripts. Lam--Pylyavskyy's wiring rule \cite[Section~7.5]{LP} is
\begin{equation}
\label{eq:spin-wiring-rule}
 F_r=\sum_{i=1}^d q_{c_i}
              \prod_{j\notin\{i,i+1\}}q_{s_j}.
\end{equation}
The side and corner labels are all distinct. Reading the interval
diagram gives precisely \eqref{eq:spin-singleton} and
\eqref{eq:spin-interval}.

We first check that the chamber variables form a transcendence basis.
Indeed, a triangular braid move replaces $Sb$ by $Sac$
and has coordinate transformation \eqref{eq:spin-cube}; commutations
of crossings on disjoint pairs of wires leave the chamber set unchanged.  Reduced
diagrams are connected by these moves, equivalently by rhombus-tiling
flips \cite[Theorem~2.2]{HS}.  Every subset $S\subseteq[m]$ occurs as
a chamber: choose a permutation with the elements of $S$ in its first
$|S|$ positions and extend a reduced word for that permutation to one
for the longest permutation.  Hence every $q_S$ is rational in the
chamber variables of any fixed diagram.  Those variables number
$m(m+1)/2+1=\operatorname{trdeg}_{\mathbb C}R_X$, and therefore form
a transcendence basis.  In particular $S_m$ is a polynomial ring.

\begin{lemma}\label{lem:spin-wiring-compatibility}
The polynomials \eqref{eq:spin-wiring-rule} satisfy the LP seed axioms,
are pairwise nonassociate, and satisfy $\widehat F_r=F_r$.
A braid move at a triangular chamber induces an LP mutation of seeds.
\end{lemma}
\begin{proof}
For a fixed chamber, regard $F_r$ as a linear polynomial in its corner
variables over the polynomial ring in the remaining variables.  Its
coefficients are monomials in the side variables and have greatest
common divisor one: every side variable is absent from two summands.
It is irreducible over the fraction field of the coefficient ring,
and Gauss's lemma proves irreducibility in the full polynomial ring.
No variable divides $F_r$, and $q_r$ does not occur in it.

The variables occurring in $F_r$ are the $2d$ labels of its side and
corner neighbors. For each wire bounding $r$, exactly three neighboring labels differ
from $r$ in that wire: the label across the side and the two labels
across its corners. Membership of every other wire is constant.
For $d\ge4$ the majority of the $2d$ labels therefore recovers $r$
one wire at a time. For $d=3$, all six neighbors
agree with $r$ off the three boundary wires. In the given wiring
diagram these three wires cut the plane into seven regions. The
neighbors realize six of their sign patterns. The seventh gives the
label of the triangle. Thus the
variables occurring in $F_r$ determine $r$, so distinct exchanges
are nonassociate.

To verify normalization, observe that $q_t$ occurs in $F_r$ if and
only if $q_r$ occurs in $F_t$: the two chambers then share a side or
a crossing.  If they do not meet, $F_r$ and $F_t$ remain coprime after
localization at variables, because they are distinct irreducibles
and neither is divisible by a variable.  If they meet, write $F_r$
as a polynomial in $q_t$.  Its nonzero constant coefficient is
independent of $q_r$.  The irreducible polynomial $F_t$ has positive
$q_r$-degree and nonzero $q_r$-constant coefficient, and therefore
cannot divide that constant coefficient even in the Laurent ring.
Modulo $F_t$, substituting $q_t=F_t/q_t'$ into $F_r$ leaves precisely
this coefficient.  These are the LP normalization tests, so
$\widehat F_r=F_r$.

Now let $x$ be a triangular chamber, with sides $a,b,c$ and opposite
corners $\alpha,\beta,\gamma$, labeled so that
$xx'=\alpha a+\beta b+\gamma c$.
For a mutable side chamber $a$, its exchange has the form
$F_a=M(\beta b+\gamma c)+xP$.
The LP update sets $a=0$ in $F_x$, substitutes
$x=(\beta b+\gamma c)/x'$, clears the denominator, and cancels the
common factor $\beta b+\gamma c$.  The result is
$F_a'=Mx'+P$,
which is exactly the new wiring polynomial.  For a mutable corner
chamber $\alpha$, write $F_\alpha=xN+Q$.  Its updated exchange is
$F_\alpha'=(\beta b+\gamma c)N+x'Q$,
again the new wiring polynomial. Cyclic permutation accounts for
the other side and corner chambers. All more distant exchanges are unchanged.
The new wiring polynomials are irreducible and divisible by no
variable, so the update requires no further cancellation.
\end{proof}

It follows that every wiring seed is reachable from $\Sigma_m$, and
every nonfrozen spinor coordinate occurs in one of them.  Since the
spinor coordinates generate $R_X$, this proves
\begin{equation}
\label{eq:spin-one-inclusion}
 R_X\subseteq\mathcal A_{S_m}(\Sigma_m).
\end{equation}

\subsection{The coordinate-ring equality}

For any wiring seed, let $f$ be the product of its mutable coordinates.
Its Laurent ring is $(R_X)_f$. Indeed, every spinor coordinate is a
cluster or frozen variable, hence Laurent over $S_m$ by
\cite[Theorem~5.1]{LP}. Conversely, the Laurent generators belong to
$(R_X)_f$.

Take the interval diagram and its $180$-degree rotation, and let $f,g$
be their respective products. The rotation replaces a label by its
complement. Each bounded interval has both endpoints in $[2,m-1]$,
so its complement is the union of two disjoint nonempty end intervals.
The two diagrams therefore have disjoint sets of mutable coordinates.
These coordinates are pairwise nonassociate primes by
Lemma~\ref{lem:homogeneous-cone} and their distinct weights. Thus a
fraction regular in both localizations belongs to $R_X$. Since both
seeds are reachable, \eqref{eq:spin-one-inclusion} gives
\[ R_X\subseteq\mathcal A_{S_m}(\Sigma_m) \subseteq\mathcal U_{S_m}(\Sigma_m) \subseteq(R_X)_f\cap(R_X)_g=R_X. \]
This proves Theorem~\ref{thm:spinor-uniform-lpa}.

\begin{remark}[Transfer to type $B$]\label{rem:spinor-type-b}
Intersection with a nondegenerate hyperplane gives the polarized
isomorphism $D_{m+1}/P_{m+1}\simeq B_m/P_m$: a maximal isotropic
$(m+1)$-plane meets the hyperplane in an isotropic $m$-plane, and each
such $m$-plane has one extension in either even-dimensional component.
The half-spin representation restricts to the spin representation, with
the same subset coordinates.  The type-$B$ Coxeter element
$s_1\cdots s_m$ acts by the negative cycle
$e_1\mapsto\cdots\mapsto e_m\mapsto-e_1$, giving exactly
\eqref{eq:spin-coxeter-orbit}.  Thus the coordinate-ring theorem and the mirror theorem, including its
boundary functions, transfer by replacing the type-$D$ index
by $m+1$.  The two smaller cases
$B_1/P_1\simeq\mathbb P^1$ and $B_2/P_2\simeq\mathbb P^3$ have
polynomial coordinate rings and no mutable variables.
\end{remark}

\subsection{The examples $D_4$ and $D_5$}

For $m=3$ (type $D_4$), the seed has rank one, with exchange polynomial
$F_{22}=X_{11}X_{23}+zX_{13}+X_{33}X_{12}$. Its other cluster variable
is $q_{\{1,3\}}$, giving the quadric.
For $m=4$ ($D_5$), write
\[ (x,y,w)=(X_{22},X_{23},X_{33}),\qquad (a,b,c,d,e,f,g)=(X_{11},X_{12},X_{13},X_{14},X_{24},X_{34},X_{44}). \]
Then
\[ F_x=ay+bw+zc,\qquad F_y=dxw+cfx+bew+zce,\qquad F_w=fx+gy+ze. \]
This is the rank-three wiring example with ten mutable cluster
variables and sixteen seeds, up to the coefficient relabeling in
\cite[Example~7.7]{LP}; see also \cite[Section~4.2]{DD}.
Its eight wiring seeds are a proper part of its LP mutation class.

\subsection{Infinite type for $n\ge7$}
\label{sec:classical-infinitude}

\begin{proposition}\label{thm:classical-infinite}
The Coxeter-boundary seeds of Theorem~\ref{thm:spinor-uniform-lpa}
have infinitely many cluster variables for $D_n$ with $n\geq7$.
\end{proposition}
\begin{proof}
We first give a rank-two reduction in $D_7$, so $m=6$.
Index mutation directions by the intervals in the initial seed.
In order from left to right, perform the six mutations
\begin{equation}
\label{eq:spin-infinite-word}
 \mu_{X_{33}},\quad\mu_{X_{44}},\quad\mu_{X_{23}},\quad
 \mu_{X_{33}},\quad\mu_{X_{45}},\quad\mu_{X_{24}}.
\end{equation}
After these mutations, let $Y_{ij}$ denote the variable in the
direction originally occupied by $X_{ij}$. Write
\[
\begin{array}{c|ccccccccc}
 \text{symbol}&a&u&b&v&d&e&f&g&k\\ \hline
 \text{variable}&Y_{22}&Y_{33}&Y_{44}&Y_{55}&Y_{34}&Y_{45}
                 &Y_{24}&Y_{35}&Y_{25}
 \end{array}
\]
and the unchanged frozen coordinates
\[ z=q_\varnothing,\quad A=q_{12},\quad B=q_{1234},\quad C=q_{12345},\quad D=q_{3456},\quad E=q_{56},\quad H=q_6. \]
Here subscripts such as $1234$ denote subsets, whereas $Y_{ij}$
records the original mutation direction. With $T=vD+gE$ and
$S=ud+gzB$, the mutation rule gives
\begin{align*}
F_u&=T\bigl[adfB+bA(dC+gB)+kAB(vd+gz)\bigr]+bdef,
                   \\
 F_v&=E\bigl[S\{adf+kz(u+gA)\}
                     +bz(u+gA)(dC+gB)\bigr]
                     +bdf(uH+ez).
\end{align*}
Their exchange Laurent polynomials are
\begin{equation}
\label{eq:spin-infinite-hats}
 \widehat F_u=F_u/d,\qquad \widehat F_v=F_v/d.
\end{equation}
The denominator $d$ is independent of both $u$ and $v$. Reading off
the leading coefficients gives
\[ \deg_v F_u=\deg_u F_v=2,\qquad [v^2]F_u=dkABD,\qquad [u^2]F_v=dkzE. \]
Here $[v^2]$ and $[u^2]$ denote coefficient extraction.
Freeze every current mutable variable except $u$ and $v$ using
the LP freezing construction \cite[Proposition~3.7]{LP}.  The
new coefficient ring inverts those variables; in particular $d$
is a unit, so \eqref{eq:spin-infinite-hats} changes the rank-two
exchange polynomials only by coefficient units.  They have degrees
$(2,2)$.  The rank-two classification
\cite[Theorem~6.4 and Corollary~6.5]{LP} therefore supplies infinitely
many distinct cluster variables, even up to units of the enlarged
coefficient ring.  The freezing construction realizes their mutation
path in the original $D_7$ algebra.

For $n>7$, the same rank-two reduction is obtained by freezing.  In the initial $D_n$ interval seed,
$n\geq7$, keep the ten mutable variables
$\{X_{ij}:2\leq i\leq j\leq5\}$
and freeze all other mutable variables, whose right index is at least six.  Each exchange at a variable we keep involves only intervals in $[6]$
and is exactly the corresponding $D_7$ exchange.  The resulting coefficient ring is obtained from
the $D_7$ polynomial coefficient ring by inverting some of its
frozen coordinates and adjoining independent coefficient variables,
some invertible.  The initial normalizers are trivial, so no
additional factor enters this identification.  The six mutations
\eqref{eq:spin-infinite-word} therefore give the same pair of quadratic exchanges over this
coefficient extension. Multiplication by coefficient units preserves
their degrees.  A second application of freezing lifts
the infinite rank-two path to the original $D_n$ seed.
\end{proof}

\section{The exceptional varieties}
\label{sec:exceptional-source}

The Cayley-plane and Freudenthal cones have dimensions $17$ and $28$.
Their Coxeter boundaries contain $12$ and $18$ linear coordinates,
respectively, so the mutable ranks are $5$ and $10$.  We work over the
polynomial rings generated by these frozen coordinates.

\subsection{The Cayley plane}

We use the labels of Daisey and Ducat \cite[Section 5]{DD}.  The $27$
degree-one coordinates split into Coxeter orbits
\[ (a_i)_{i\in\mathbb Z/12},\qquad (x_i)_{i\in\mathbb Z/12},\qquad (z_i)_{i\in\mathbb Z/3}. \]
Take $a_1,\ldots,a_{12}$ as frozen variables.  When a subscript on $z$ is
an element of $\mathbb Z/12$, it is reduced modulo $3$.  Set
\[ y_i=x_i z_i-a_i x_{i-1}-a_{i+7}x_{i+1} \qquad (i\in\mathbb Z/12). \]
In particular $y_3=x_3z_3-a_3x_2-a_{10}x_4$ is a degree-two
coordinate function, and we take $\mathbf x_6=(x_1,x_2,x_3,x_4,y_3)$ as our initial cluster.
Over $\mathbb C[a_1,\ldots,a_{12}]$ its ordinary exchange polynomials
are
\begin{equation}
\label{eq:e6-seed}
 \begin{aligned}
 F_{x_1}&=y_3+a_{12}a_1,\\
 F_{x_2}&=a_2x_1(y_3+a_{10}x_4)
        +a_9x_3(y_3+a_1a_{12})
        +x_1x_3(a_7x_4+a_4a_{12}),\\
 F_{x_3}&=y_3+a_3x_2+a_{10}x_4,\\
 F_{x_4}&=a_{11}(y_3+a_3x_2)
        +x_3(a_4x_1+a_6x_2+a_1a_9),\\
 F_{y_3}&=x_1x_4(a_5x_2+a_7x_3+a_2a_{10})
        +a_{12}x_3(a_4x_1+a_1a_9)+a_{12}x_2(a_6x_3+a_8x_4+a_3a_{11}).
        \end{aligned}
\end{equation}
These are the exchanges of \cite[Proposition~5.3]{DD}. Their associated
Laurent polynomials satisfy
\[ \widehat F_{x_2}=F_{x_2}/x_1,\qquad \widehat F_v=F_v\quad(v\ne x_2). \]
Indeed, substituting $x_1=(y_3+a_1a_{12})/x_1'$ into $F_{x_2}$
introduces one common factor $y_3+a_1a_{12}$; the other normalization
orders are zero.

Daisey and Ducat prove that the LP algebra of \eqref{eq:e6-seed}
has $264$ seeds up to equivalence and $32$ mutable cluster variables.
Its exchange polynomials and the Laurent expansions of its cluster
variables have positive coefficients
\cite[Theorem~5.4 and Corollary~5.5]{DD}.

The $32$ mutable variables consist of the fifteen linear coordinates
$x_i,z_j$, twelve quadratics $y_i$, two cubics, and three quartics.
We use one of these quartics, $t_1$, in the mirror chart of
Section~\ref{sec:e6-intrinsic-comparison}.

\subsection{The Freudenthal seed}
\label{sec:primary-freudenthal-original}

Let $R_7$ be the homogeneous coordinate ring of $E_7/P_7$, in the
coordinate convention of \cite[Section~6.1]{DD}, reproduced in
Appendix~\ref{app:e7-coordinate-convention}, with the upper signs
in their equations (e)--(g).  Subscripts of $a_i,x_i,y_i$ are read modulo
$18$.  The Coxeter orbit $a_0,\ldots,a_{17}$ gives the frozen variables, with
polynomial coefficient ring $S_{E_7}=\mathbb C[a_0,\ldots,a_{17}]$.

We take the seven linear functions
\[ (h,b,c,d,e,f,g)=(x_1,x_{11},x_9,x_{16},x_6,x_{14},x_4) \]
and set
\[
\begin{aligned}
 r&=x_4y_{15}-a_4x_{14},&
 q&=x_{11}y_0-a_{11}x_1,\\
 u&=x_1x_{11}y_8-a_1x_{11}x_9-a_{11}x_1y_5-a_{12}x_1x_6.
\end{aligned}
\]
The cluster $\mathbf x=(h,b,c,d,e,f,g,r,q,u)$ has degrees
$(1,1,1,1,1,1,1,2,2,3)$.  This choice gives the binomial mirror
of Subsection~\ref{sec:e7-mirror}.  For its exchange polynomials, write
\[
\begin{aligned}
 A_0&=g\{b(a_0f+a_1a_{14}+a_{15}h)+a_{11}a_{16}h\}
       +a_{17}b(a_4f+r),\\
 A_1&=g\{b(a_0f+a_1a_{14}+a_{15}h)+h(a_{11}a_{16}+a_{12}d)\}
       +a_{17}a_4bf,\\
 A_2&=a_3f+dg,\\
 A_3&=a_1a_6c+a_2ce+a_4a_9h+a_5ch+a_8gh.
\end{aligned}
\]
Define
\[ F_h=a_1bc+u,\qquad F_b=a_{11}h+q,\qquad F_g=a_4f+r \]
and
\[
\begin{aligned}
 F_c&=a_9hF_g+a_8fgh+gu,\\
 F_d&=A_0+a_{16}gq,\\
 F_e&=a_6qF_h+h(a_6a_{11}+a_7b)(br+u)
              +bhq(a_4a_9+a_5c+a_8g),\\
 F_f&=a_{14}gF_h+h\{cg(a_{11}a_{16}+a_{12}d+a_{15}b)
                       +r(a_{13}c+a_{14}a_9)\},\\
 F_r&=cA_2(eA_1+dgu)+dgq(fA_3+gu)+a_{16}a_3cefgq,\\
 F_q&=eA_1+br(a_{17}e+dg)+dgu,\\
 F_u&=F_r|_{u=0}+r\{dgh[f(a_{10}e+a_{11}a_6+a_7b)
                   +e(a_{13}c+a_{14}a_9)]+a_{17}a_3bcef\}.
\end{aligned}
\]
The exchange Laurent polynomial is $\widehat F_\xi=F_\xi/M_\xi$, where
\[
\begin{array}{c|cccccccccc}
\xi&h&b&c&d&e&f&g&r&q&u\\\hline
M_\xi&1&1&g&bg&hb&h&1&1&g&dg.
\end{array}
\]

\begin{theorem}
\label{thm:primary-freudenthal-lpa}
These functions and exchanges define a rank-ten LP seed $\Sigma_{E_7}$
over the polynomial coefficient ring $S_{E_7}$, with
\[ \mathcal A(\Sigma_{E_7})\subseteq\mathcal U(\Sigma_{E_7})=R_7. \]
The LP algebra has infinitely many cluster variables.
\end{theorem}
\begin{proof}
Proposition~\ref{prop:primary-chart-change} obtains this seed from the
auxiliary Freudenthal seed by five LP mutations over $S_{E_7}$.
Propositions~\ref{thm:e7-upper} and~\ref{thm:e7-infinite} identify the
upper algebra of that mutation class with $R_7$ and exhibit infinitely
many cluster variables. The Laurent phenomenon gives
$\mathcal A(\Sigma_{E_7})\subseteq\mathcal U(\Sigma_{E_7})$.
\end{proof}

\part{Algebraic mirrors and intrinsic comparison}
\section{Newton reconstruction and intrinsic comparison}
\label{sec:newton-program}

For a boundary complement $U$ from Part~I, let $T$ be its initial
torus, with character lattice $M_T$ and cocharacter lattice
$N_T=\operatorname{Hom}(M_T,\mathbb Z)$. We write
$\mathscr M=A_{\mathrm{int}}(U)_1$.

For $w\in N_T\otimes_\mathbb Z\mathbb R$ and a nonzero Laurent polynomial
$f=\sum_{a\in M_T}c_a z^a$, its support, Newton polytope, and Gauss valuation are
\[ \Supp(f)=\{a:c_a\ne0\},\qquad \Newt(f)=\conv\Supp(f),\qquad \nu_w(f)=\min_{c_a\ne0}\langle a,w\rangle. \]
We use the term of least weight as the leading term whenever the
minimum is attained at a unique exponent.

The ring $\mathcal O(U)$ is a localization of the factorial ring $R_X$
of Lemma~\ref{lem:homogeneous-cone}. Away from the cone vertex the cone is a $\mathbb G_m$-bundle over $X$.
The inversion removes the vertex, so $U$ is smooth. Thus
$\operatorname{Pic}(U)=0$, and $\mathscr M$ is a finitely generated
normal domain by \cite[Corollary~10.4]{ThetaBases}. On every dense open
torus of $\operatorname{Spec}\mathscr M$ the standard logarithmic form
extends to a generator of the dualizing sheaf
\cite[Proposition~9.1]{ThetaBases}. Its order at every prime divisor is zero.
Here and below, the order of a logarithmic volume form at a divisor
means its order as a rational top-degree form.

We use the \emph{intrinsic Laurent expansion} of
\cite[Lemma~A.4 and Proposition~A.5]{ThetaBases}. In a marked
torus whose standard logarithmic volume form agrees with that of $U$
up to a nonzero scalar, suppose the mutable coordinates are regular
on $U$ and the frozen coordinates are units. These conditions refer
to the original seed characters, before the change to Newton coordinates.
Counting disks with
one input gives an injective algebra map after setting $q^\beta=1$,
under the finiteness condition below. The trace of a product is its coefficient at $\vartheta_0$. By
multiplicativity of the Laurent expansion and the constant-term
formula of \cite[Lemma~A.4 and Proposition~A.5]{ThetaBases}, it
equals the constant term of the product of the expansions. On the prepared
compactification of \cite[\S A.1]{ThetaBases}, the expansions are
Laurent polynomials in a chamber where a regular function has a
minimizing Newton vertex negative in every mutable coordinate.
In each family we exhibit the chamber and use regular source functions
to bound the support before computing the coefficients.

All character changes include the frozen directions. We take the differences of exponents in the Laurent supports and choose
a basis of the saturation of their span in $M_T$. We extend this
basis to a basis of $M_T$. The dual coordinates
are $z_1,\ldots,z_r,\kappa_1,\ldots,\kappa_c$; the coefficient ring is
$\mathscr S=\mathbb C[\kappa_1^{\pm1},\ldots,\kappa_c^{\pm1}]$.
If $U=V\times T'$ with $T'$ a split torus of cocharacter lattice
$N_{T'}$, the product formula \cite[Lemma~3.7]{ThetaBases} gives
\[ A_{\mathrm{int}}(V\times T')_1 \simeq A_{\mathrm{int}}(V)_1\otimes_{\mathbb C}\mathbb C[N_{T'}]. \]
It sends the theta function of a pair $(m,n)$ to $\vartheta_m\otimes z^n$. This formula restores the torus factors after the
comparison in the remaining coordinates.

\subsection{Support bounds and coefficient recognition}

Suppose there are $s$ coordinate divisors on $U$ outside its torus.
The \emph{contact map} $\mathsf N:\mathbb Z^s\to N_T$ sends the
basis vector for each divisor to the cocharacter given by the orders
of vanishing of torus characters along it. In our applications
$\mathsf N$ is injective. Thus the possible corrections form the
pointed monoid $\mathsf N\mathbb Z_{\ge0}^s$. To compare monomials
in a marked theta expansion, fix a linear functional equal to one
on the columns of $\mathsf N$ and break ties by a lexicographic order
in a lattice basis. We transport this order under each change of
characters. Every nonzero correction increases it, so the straight
term is the unique least term \cite[Propositions~A.2--A.3]{ThetaBases}.
For a label $m\in N_T$ and regular functions $\psi_j$ with minimizing
exponents $h_j$ in the chosen chamber, set
\[ \delta_j(m)=\langle h_j,m\rangle- \min_{a\in\Supp\psi_j}\langle a,m\rangle. \]
Let $H$ have rows $h_j$, and let $\delta(m)$ have entries $\delta_j(m)$.
For a vector $d$ of contact multiplicities, the slope inequalities
for the regular functions $\psi_j$ \cite[Lemma~A.1]{ThetaBases} give
\[ d\ge0,\qquad H\mathsf N d\ge-\delta(m). \]
If a nonnegative row vector $\lambda$ satisfies
$\lambda H\mathsf N\le-\epsilon\mathbf1$ for some $\epsilon>0$, then
$\sum_i d_i\le\lambda\delta(m)/\epsilon$. Conversely, if
$d\ge0$ and $H\mathsf N d\ge0$ force $d=0$, Farkas' lemma gives
such a vector $\lambda$ over $\mathbb Q$.

\begin{lemma}
\label{lem:finite-curve-classes}
Suppose the contact map satisfies \cite[Assumption~20.27]{KY} for
$\mathsf N\mathbb Z_{\ge0}^s$. Fix the incoming direction of
an infinitesimal cylinder, or fix the label and generic evaluation point
of a local theta expansion. Only finitely many numerical curve classes
contribute with contact vector in a given finite set.
\end{lemma}
\begin{proof}
Choose $k$ larger than the total degree of every allowed contact vector.
Since $\mathsf N$ is injective, the corresponding monomials survive
modulo the $k$th power of the ideal generated by nonzero contact
monomials. Keel--Yu prove finiteness in this truncation for
infinitesimal cylinders and for local theta expansions in
\cite[Lemmas~20.29 and~20.31]{KY}, respectively.
\end{proof}

Given a finite set of possible exponents, we impose the divisibility
conditions \eqref{eq:newton-divisibility} on the unknown coefficients
\cite[Lemma~B.1 and \S B.5.1]{ThetaBases}. Once we know the theta
function is Laurent in the adjacent charts, its coefficients satisfy
these linear equations. If the solution with leading coefficient one
is unique, it gives the theta function. The ancillary files give the matrices and
nonzero maximal minors for the exceptional generators and boundary functions.

\subsection{Contact equations in toric blowup charts}
\label{subsec:contact-interpolation}

Let $U$ be smooth and contain a torus $T$ with character lattice $M_T$
and cocharacter lattice $N_T$.  Suppose an open part of $U$ is obtained
from toric ray charts by blowing up centres $F_a=0$ in their boundary
divisors and removing the strict transforms of those divisors.
We index the resulting coordinate divisors by $a\in I$ and write
$n_a\in N_T$ for their primitive cocharacters, so
$\langle\chi,n_a\rangle$ is the order of the character $\chi$ along divisor $a$.
Near a generic contact the chart has the form
$x_aw_a=F_a$
with the other torus characters invertible and $F_a$ independent of
$x_a$.  Distinct divisors may have the same centre equation.
These coordinate divisors lie inside $U$.

Use the open set on which the chosen compactification and the toric
blowup charts agree. We describe the maps whose images lie in this
set away from the two marked ends. We use \emph{spine} and
\emph{toric tail} in the sense of \cite[\S\S4,9]{KY}: the spine records
the marked tropical curve, and the entire punctured tail beyond an
end cut must map to the torus. A curve is \emph{skeletal} if it
satisfies the equivalent conditions of \cite[Theorem~8.18 and
Definition~8.19]{KY}; in particular, the convex hull of its marked
points maps into the essential skeleton.

\begin{proposition}
\label{prop:contact-interpolation}
Fix two nonzero end directions, a contact vector $(b_a)_{a\in I}$,
and a geometric evaluation point $c$ over a generic monomial point
of $T$.  Suppose the relevant counted maps have stable domains with
three distinguished points, meet the coordinate divisors transversely
at distinct points, and avoid the complement of the toric blowup
charts away from their marked ends.  Normalize the ends and evaluation
to $0,\infty,1$ and write $m\in N_T$ for the incoming direction.
Write $t_{a,1},\ldots,t_{a,b_a}$ for the contact points on the
normalized domain. Along each such map $f$, the characters satisfy
\begin{equation}
\label{eq:contact-interpolation}
 \chi(f(z))=\chi(c)z^{\langle\chi,m\rangle}
 \prod_{a\in I}\prod_{\alpha=1}^{b_a}
 \left(\frac{z-t_{a,\alpha}}{1-t_{a,\alpha}}\right)^{
                  \langle\chi,n_a\rangle},\qquad \chi\in M_T.
\end{equation}
The contact parameters satisfy the centre equations $F_a=0$ after
substitution, and the outgoing direction is $-m-\sum_a b_an_a$.
Suppose some linear functional is strictly positive on every
contact direction that occurs.
For a two-ended expansion with the outer cut at the Gauss point of
the unit disk, all contacts satisfy $0<|t_{a,\alpha}|<1$. If there
is also a finite inner cut, they retract strictly between the cuts.

Conversely, consider solutions of these equations with distinct contact
parameters in the prescribed annuli.  Assume that the interpolated maps
lie in the common toric blowup model, have the prescribed spine,
and satisfy the open-stratum and toric-tail conditions at both ends. On this locus,
the incidence scheme and the geometric evaluation fibre agree.
An isolated solution at which evaluation is \'etale contributes one.
Parameters of the same divisor type are unordered.
\end{proposition}
\begin{proof}
Work over a completed algebraic closure of the completed residue field
of the chosen monomial point, the analytic point defined by the Gauss
valuation. The evaluation fixes the value $\chi(c)$ of every character.  The smooth,
stable-domain assertion of \cite[Lemmas 8.20--8.21]{KY} allows the
normalization to a three-pointed $\mathbb P^1$ in the stated locus.
The divisor of each character is determined by the two ends and the
contacts.  A rational function with that divisor is unique up to a
constant, which evaluation at $1$ fixes.  This proves
\eqref{eq:contact-interpolation} and the balancing formula at infinity.
Characters invertible on $U$ have no unmarked zeros or poles.

At a simple contact of type $a$, the map lifts to $x_aw_a=F_a$ exactly
when $F_a$ vanishes there.  This is divisibility by a local parameter
on the domain.  The quotient is the value of $w_a$; a further condition
$w_a\ne0$, when required, must be checked and is not implied by the
centre equation alone.  The prescribed leading coefficients at
$0,\infty$ give the two marked boundary contacts.  The toric-tail
condition of \cite[Construction~9.3]{KY} requires each punctured
tail to map to the torus. The leg leading to the evaluation marking
at $1$ is contracted \cite[Lemma~8.22]{KY}. Near its attachment
point, \eqref{eq:contact-interpolation} gives the slope along this
leg as the sum of the contact vectors with $|1-t_{a,\alpha}|<1$.
Applying the positive linear functional shows that this sum can
vanish only when it is empty. The outer toric tail then excludes all remaining parameters
with $|t_{a,\alpha}|\ge1$. The inner tail, when present, imposes the
strict bound at the other cut.

Conversely, the formulas construct a map to the compactification under
the stated hypotheses. Recovering the contacts and interpolating the
characters are inverse constructions in families on this open locus.
They identify the incidence scheme with the evaluation fibre. An
isolated \'etale point has length one. The three marks fix the
parametrization, contacts of the same type are unordered, and each
map determines its own curve class.
\end{proof}

To apply the proposition to the full counting fibre, we must also
exclude curves outside its stated locus.  Once the maps are in the
appropriate moduli space, \cite[Lemmas 3.9 and 8.21]{KY} allow generic
evaluation to avoid fixed codimension-two loci and ensure generic
transversality.  Lemma~\ref{lem:finite-curve-classes} permits one generic
choice for the finitely many relevant classes.  We check the end-stratum and toric-tail conditions in each family.

\subsection{From local expansions to the full mirror}
\label{subsec:comparison-criterion}

Once the primitive walls are identified, consistency gives the adjacent
expansions. Their finiteness follows from the next lemma whenever the denominator
has nonnegative coefficients and a positive constant term.

\begin{lemma}\label{lem:positive-denominator}
Let $f$ be a nonnegative formal series in finitely many translates of a
pointed monoid, and let $D$ be a nonnegative polynomial with positive
constant term. If $Df$ is a finite Laurent polynomial, so is $f$.
\end{lemma}
\begin{proof}
The positive constant term gives $\Supp f\subseteq\Supp(Df)$.
\end{proof}

Let $L_0,\ldots,L_r$ be the initial and adjacent Laurent rings of the
proposed mirror seed. In each family the Laurent expansion map $\Phi$ has image $\mathscr R$
satisfying
\[ \mathscr S[x_i,x_i':1\le i\le r]\subseteq \mathscr R=\Phi(\mathscr M) \subseteq\bigcap_{i=0}^rL_i. \]
The intersection is the full upper LP algebra by
Theorem~\ref{thm:newton-starfish}. For the Cayley plane we exhibit its
generators in $\mathscr R$. For the half-spin and Freudenthal varieties
we use \cite[Proposition~B.8]{ThetaBases}. Since $\mathscr R$ is
noetherian and normal, it suffices to show that no height-one prime
contains two distinct initial mutable coordinates.

For the latter method, let $w$ be the character-value vector of a
normalized divisorial valuation of volume order zero, with $w\ne0$, and write
$m_f(w)=\min_{a\in\Supp f}\langle a,w\rangle$.
The divisorial valuation formula of \cite[Proposition~B.9]{ThetaBases} gives an
irreducible Laurent polynomial $q$ in the characters of value zero.
More precisely, write $w=dw_0$, with $w_0$ primitive, and choose a
character $t$ with $\langle t,w_0\rangle=1$. Write a Laurent polynomial as $\sum_j t^j f_j$ with $f_j$ in
the group ring of $\ker w_0$. Then
\[ \nu\!\left(\sum_jt^j f_j\right) =\min_j\{dj+\operatorname{ord}_q(f_j)\}. \]
Consequently, every regular $f$ with $m_f(w)<0$ satisfies
$q^{-m_f(w)}\mid\operatorname{in}_w(f)$.
Here $\operatorname{in}_w(f)$ is the sum of the terms of least
$w$-weight. If every irreducible factor of this initial form has
multiplicity at most $b_f$, then $m_f(w)\ge-b_f$.

\begin{corollary}\label{dnint:toric-face}
Let $f$ be regular with $m_f(w)<0$. If its initial form is a
character times an irreducible Laurent polynomial of multiplicity one, then $w$ is primitive, $m_f(w)=-1$, and $\nu(f)=0$.
For this valuation, all such negative faces define the same hypersurface
in the torus with character lattice $\ker w_0$.
\end{corollary}
\begin{proof}
The divisibility forces $-m_f(w)=1$. Since $m_f(w)$ is divisible by
$d$, we have $d=1$. The preceding formula for $\nu$ gives value zero
on the lowest power of $t$ and nonnegative value on every other term.
The irreducible factor at the lowest power is associated to $q$.
\end{proof}

\section{Algebraic mirrors of the half-spin varieties}
\label{sec:classical-mirror-seeds}
\label{sec:classical-boundary}

Fix $n\ge4$ and set
\[ m=n-1,\qquad N=\binom n2+1,\qquad r_0=\binom{n-2}{2},\qquad r=\frac{n(n-3)}2. \]
We use the interval seed of Section~\ref{sec:classical-spinor}, writing
$h=q_\varnothing$, $X_{ij}=q_{[i,j]}$, and $X_{i,i-1}=h$.
Let
\[ \mathcal M=\{(i,j):2\le i\le j\le m-1\},\qquad \mathcal B_n=\{h,X_{11},\ldots,X_{1m},X_{2m},\ldots,X_{mm}\}. \]
The interval seed has $N$ coordinates, of which the $r_0$ indexed by
$\mathcal M$ are mutable. Its mirror has $r$ mutable coordinates,
$n+1$ coefficient units, and $2n-2$ boundary functions indexed by
$\mathcal B_n$.

\subsection{An integral system of Newton coordinates}
\label{dnmirror:sec:lattice}

On the interval torus, define the following characters:
\begin{align}
 \chi_{B_i}&=\frac{X_{i+2,i+2}X_{i,i+1}}
                   {X_{ii}X_{i+1,i+2}}
 &&(1\le i\le m-3),\label{dnmirror:eq:chiB}\\
 \chi_{E_i}&=\frac{X_{i,m-2}X_{i-1,m}}
                   {X_{i-1,m-2}X_{im}}
 &&(2\le i\le m-2),\notag\\
 \chi_{R_{ij}}&=\frac{X_{ij}X_{i-1,j+1}X_{i+1,j+2}}
                     {X_{i+1,j+1}X_{i-1,j}X_{i,j+2}}
 &&(2\le i\le j\le m-2),\notag\\
 \chi_P&=\frac{hX_{m-2,m}}{X_{m-2,m-2}X_{m-1,m}},
 &\chi_Q&=\frac{X_{m-2,m-1}X_{mm}}
                    {X_{m-2,m-2}X_{m-1,m}}.\label{dnmirror:eq:chiPQ}
\end{align}
To these $r$ characters we adjoin
\begin{equation}
\label{dnmirror:eq:gauge}
 \begin{split}
 g_0&=\begin{cases}
 X_{1,m-2},&n\text{ odd},\\
 X_{2,m-1},&n\text{ even},
 \end{cases}\\
 (g_1,\ldots,g_n)&=(X_{1,m-1},X_{1m},X_{2m},\ldots,X_{mm}).
 \end{split}
\end{equation}
Here $\rho$ ranges over the labels $B_i,E_i,R_{ij},P,Q$ occurring
above. Let $C$ be the matrix whose rows are the exponents of $(\chi_\rho,g_j)$
in the interval coordinates, with the mutable coordinates first.
For an interval coordinate $a$, the column $Ce_a$ records its exponent
in each of the new characters.

\begin{proposition}\label{dnmirror:prop:unimod}
The characters in \eqref{dnmirror:eq:chiB}--\eqref{dnmirror:eq:gauge}
form an integral basis.  The $\chi_\rho$ generate the saturated
support-difference lattice of the spinor-coordinate expansions.
Its rank is $r=N-(n+1)$.
\end{proposition}
\begin{proof}
Work in the quotient of the character lattice by the subgroup
generated by the $\chi_\rho$. Write $x_{ij}$ for the additive class of
$X_{ij}$, and let
$P_j=x_{1j}$ and $S_i=x_{im}$, so $P_m=S_1$. For $m\ge4$, set
\[ \Delta_{ij}=x_{ij}+x_{i-1,j+1}-x_{i-1,j}-x_{i,j+1}. \]
The $R$ relations say $\Delta_{ij}=\Delta_{i+1,j+1}$, and the $E$ relations say $\Delta_{i,m-2}+\Delta_{i,m-1}=0$. Hence, with $s=\Delta_{22}$,
$\Delta_{ij}=(-1)^{j-i}s$.
Let $\ind_{\mathcal P}$ be $1$ if the condition $\mathcal P$ holds
and $0$ otherwise. Set $A_i=\ind_{i\,\mathrm{even}}$ and
$D_j=\sum_{t=j}^{m-1}(-1)^t$. Summing the differences gives
\[ x_{ij}=P_j+S_i-S_1+sA_iD_j\qquad(2\le i\le j\le m). \]
The remaining $B$ relations become
\[ P_{i+1}-P_i=S_{i+1}-S_{i+2}+\ind_{m\,\mathrm{even}}(-1)^i s. \]
Writing $[h]$ for the class of $h$, the $Q$ and $P$ relations give
\[ P_{m-1}-P_{m-2}+S_m-S_{m-1}-\ind_{m\,\mathrm{even}}s=0, \qquad [h]=P_{m-2}+S_{m-1}-S_1. \]
For $m$ even, $s$ is determined integrally by $P_{m-2},P_{m-1}$ and the $S_i$. For $m$ odd, $P_{m-2}=P_{m-1}+S_m-S_{m-1}$, and
$s=x_{2,m-1}-P_{m-1}-S_2+S_1$.
In either parity the classes of \eqref{dnmirror:eq:gauge} therefore
generate the quotient over $\mathbb Z$. Together with the $\chi_\rho$
they give $N$ generators of a lattice of rank $N$, hence a basis.
For $m=3$, \eqref{dnmirror:eq:gauge} already contains all interval
coordinates except $X_{11}$ and $h$. The characters $\chi_Q$ and
$\chi_P$ in \eqref{dnmirror:eq:chiPQ} recover these in turn.

Each $\chi_\rho$ has homogeneous half-spin weight zero. The interval coordinates have weights
$(1,\ind_{1\in I},\ldots,\ind_{m\in I},|I|\bmod2)$,
whose rank is $m+2=n+1$. Since the lattice generated by the
$\chi_\rho$ is saturated and has complementary rank, it is the
kernel of this grading. By Lemma~\ref{dnmirror:lem:sweep}, every
$\chi_\rho$ occurs alongside the constant term in a normalized
complementary-interval coordinate. Its exponent is therefore a
support difference. These differences generate the kernel.
\end{proof}

Write
\[ z=(B_i,E_i,R_{ij},P,Q;\kappa_0,\ldots,\kappa_n) \]
for the dual torus coordinates and let
$\mathscr S_n=\mathbb C[\kappa_0^{\pm1},\ldots,\kappa_n^{\pm1}]$.
We use $Z_\rho$ for any of the mutable mirror coordinates
$B_i,E_i,R_{ij},P,Q$. The corresponding source character is
$\chi_\rho$. An original cocharacter $v$ gives the mirror monomial $z^{Cv}$.

\subsection{The mirror seed}
\label{subsec:spinor-mirror-seed}

For $a=(i,j)\in\mathcal M$, set $c_a=Ce_a$ and define
\begin{equation}
\label{dnmirror:eq:Eab}
 \mathcal E_a=z^{[c_a]_+}+z^{[-c_a]_+}.
\end{equation}
Here $[c]_+$ is the coordinatewise positive part of $c$.
The exchange polynomials are
\[
\begin{aligned}
 F_{B_i}^\vee&=\mathcal E_{i+1,i+1},&
 F_{R_{ij}}^\vee&=\mathcal E_{i,j+1},\\
 F_{E_i}^\vee&=\mathcal E_{i,m-1},&
 F_P^\vee=F_Q^\vee&=\mathcal E_{m-1,m-1}.
 \end{aligned}
\]
For each $a$, let $\mathcal I_a$ be the set of positions assigned to
$\mathcal E_a$.  The sets with more than one element are
\begin{equation}
\label{dnmirror:eq:pairs}
 \{P,Q\},\qquad \{E_i,R_{i,m-2}\}\quad(2\le i\le m-2).
\end{equation}
For $\rho\in\mathcal I_a$, the exchange Laurent polynomial and
the new variable are
\begin{equation}
\label{dnmirror:eq:hat}
 \widehat F_\rho^\vee
 =\frac{\mathcal E_a}{\prod_{\sigma\in\mathcal I_a\setminus\{\rho\}}Z_\sigma},
 \qquad
 Z_\rho'=Y_a:=\frac{\mathcal E_a}{\prod_{\sigma\in\mathcal I_a}Z_\sigma}.
\end{equation}
Thus the $r$ mutations of the initial seed give $r_0$ distinct new variables.

\begin{proposition}\label{dnmirror:thm:seed}
Equations \eqref{dnmirror:eq:Eab}--\eqref{dnmirror:eq:hat} define an
LP seed $\Sigma_n^\vee$ over $\mathscr S_n$.  This seed is obtained by Newton
reconstruction from the interval-Pfaffian seed.  Its mutable rank is
$r=n(n-3)/2$.
\end{proposition}
\begin{proof}
Each $c_a$ is primitive because $C$ is unimodular.  Hence
$1+z^{c_a}$ is irreducible in the full Laurent ring, and clearing its
coprime monomial denominator gives the irreducible polynomial
$\mathcal E_a$. This polynomial is independent of its assigned variable since
$C_{\rho,a}=0$ for $\rho\in\mathcal I_a$.  Distinct columns give
nonassociate binomials. Setting a variable to zero in another binomial
leaves either a monomial or that binomial itself. Neither is divisible
by $\mathcal E_a$. For $\rho\in\mathcal I_a$, normalization removes one factor
$Z_\sigma$ for each $\sigma\in\mathcal I_a\setminus\{\rho\}$.  This proves
\eqref{dnmirror:eq:hat}.

For the Newton reconstruction, the complementary-interval functions
have mutable leading gradients $-e_a$. At the adjacent label
\begin{equation}
\label{dnmirror:eq:mu}
 \mu_a=-\sum_{\rho\in\mathcal I_a}e_\rho+[-c_a]_+,
\end{equation}
Lemma~\ref{dnmirror:thm:two} shows that the regular-function
inequalities allow exactly the two exponents $\mu_a$ and $\mu_a+c_a$.
Their normalized binomial is
$z^{\mu_a}(1+z^{c_a})=\mathcal E_a/\prod_{\rho\in\mathcal I_a}Z_\rho$,
as in \eqref{dnmirror:eq:hat}. Proposition~\ref{dnint:facet-wall}
identifies this binomial with the intrinsic theta function.
\end{proof}

For odd $n$, the exchanges contain no coefficient variables.  For even
$n$, only $\kappa_0$ occurs, in the exchange assigned to $(2,m-1)$.
For $n=4$ the two mutable variables have the same exchange and the same mutation:
\[ F_P^\vee=F_Q^\vee=1+\kappa_0,\qquad P'=Q'=\frac{1+\kappa_0}{PQ}. \]
The polynomial $1+\kappa_0$ is irreducible and noninvertible in $\mathscr S_4$.
For $D_5$, the five mutable variables are $B_1,E_2,R_{22},P,Q$, with
\[
\begin{aligned}
 F_{B_1}^\vee&=E_2R_{22}+PQ,\\
 F_{E_2}^\vee=F_{R_{22}}^\vee&=B_1+Q,\\
 F_P^\vee=F_Q^\vee&=B_1+R_{22}.
 \end{aligned}
\]

\subsection{Boundary functions}

Let $e_h,e_{ij}$ denote the standard basis indexed by the interval
coordinates. Define $W_h=z^{Ce_h}$ and $W_{1m}=z^{Ce_{1m}}$. For
the other frozen coordinates, set
\begin{align}
 W_{1k}&=\sum_{t=0}^{m-k-1}
 z^{C(e_{1k}+\sum_{j=1}^{t}e_{j+1,j+k})}
 &&(1\le k<m),\label{eq:classical-prefix}\\
 W_{im}&=\sum_{t=0}^{m-i}
 z^{C(e_{im}+\sum_{j=1}^{t}e_{i,m-j})}
 &&(2\le i\le m).\label{eq:classical-suffix}
\end{align}
For each of the $2m$ frozen coordinates $b$, the initial label of $W_b$ is $Ce_b$.

\begin{proposition}\label{thm:classical-boundary}
Every $W_b$ belongs to $\mathcal U(\Sigma_n^\vee)$.  Their sum has
$m(m-1)+2$ distinct Laurent monomials, each with coefficient one.
\end{proposition}
\begin{proof}
Appendix~\ref{app:spinor-boundary-regularity} shows that whenever a
mutable coordinate has negative exponent along either chain, its
exponent is $-1$ in two consecutive terms. Their ratio is $z^{c_a}$
for the corresponding exchange, so the coefficient of degree $-1$
is divisible by $\mathcal E_a$. By \eqref{eq:newton-divisibility}
and the starfish theorem, every $W_b$ lies in the upper algebra.
In \eqref{dnint:arrow-markings} the terms are indexed by the distinct
horizontal and vertical edges of the triangular array and its two
ends, giving $2\binom m2+2$ monomials.
\end{proof}

\subsection{The triangular potential and its Newton polytope}

Let $\mathbf1=e_h+\sum_{i\le j}e_{ij}$ and set
$\mathfrak q=z^{C\mathbf1}=\prod_{j=0}^{n}\kappa_j$.
For $1\le a\le b\le m$, let $i=m+1-b$ and define
\begin{equation}
\label{dnint:triangular-vectors}
 v_{ab}=e_h+\sum_{r=i+1}^{m}\sum_{s=r}^{m}e_{rs}
       +\sum_{r=1}^{i}\sum_{\ell=0}^{a-2}e_{r,r+\ell},
 \qquad y_{ab}=z^{Cv_{ab}}.
\end{equation}
Empty sums are zero.  The characters $\mathfrak q,y_{ab}$ form an
integral basis by Lemma~\ref{dnint:triangular-basis}.  In this basis,
\begin{equation}
\label{dnint:arrow-markings}
 \begin{aligned}
 W_h&=y_{11},&W_{1m}&=\mathfrak q/y_{mm},\\
 H_k:=W_{1k}&=\sum_{b=k+1}^{m}\frac{y_{k+1,b}}{y_{kb}}
 &&(1\le k<m),\\
 V_i:=W_{im}&=\sum_{a=1}^{m+1-i}
                 \frac{y_{a,m+2-i}}{y_{a,m+1-i}}
 &&(2\le i\le m).
 \end{aligned}
\end{equation}
Consequently the potential is
\begin{equation}
\label{eq:classical-triangular-potential}
 W=y_{11}+\sum_{1\le a<b\le m}\frac{y_{a+1,b}}{y_{ab}}
          +\sum_{1\le a\le b<m}\frac{y_{a,b+1}}{y_{ab}}
          +\frac{\mathfrak q}{y_{mm}}.
\end{equation}

Fix $\mathfrak q\ne0$ and let $\Delta_m$ be the Newton polytope of $W$
in the $y_{ab}$. Give the triangular set
$P_m=\{(a,b):1\le a\le b\le m\}$ the componentwise order.
Its \emph{order polytope} $\mathcal O(P_m)$ consists of the
order-preserving maps $P_m\to[0,1]$. With
$\mathbf h=(a+b-1)_{(a,b)\in P_m}$, we have
\[ \Delta_m^\circ=2m\,\mathcal O(P_m)-\mathbf h, \]
where $\Delta_m^\circ$ denotes the polar with convention
$\langle v,u\rangle\ge-1$.
Indeed, the vertices defining $\Delta_m$ are
\[ e_{11},\quad -e_{mm},\quad e_{a+1,b}-e_{ab}\ (a<b),\quad e_{a,b+1}-e_{ab}\ (b<m). \]
Substituting $u=2m\lambda-\mathbf h$ turns the polar inequalities into
$0\le\lambda_{ab}\le1$ and the order inequalities.
The order polytope is integral \cite[Corollary~1.3]{Stanley}, and
$\mathbf h/(2m)$ lies in its interior. Thus $\Delta_m$ is reflexive.
The scale $2m=2n-2$ is the
Fano index of the spinor variety.

\section{The intrinsic mirror theorem in type \texorpdfstring{$D$}{D}}
\label{dnint:global-completion-section}

Let
\[ U_n=\operatorname{Spec}\mathbb C[\widehat{\operatorname{OG}^{+}(n,2n)}] [(\prod_{b\in\mathcal B_n}b)^{-1}],\qquad \mathcal U_n^\vee=\mathcal U(\Sigma_n^\vee). \]
We identify $\mathcal U_n^\vee$ with the intrinsic mirror algebra of
$U_n$, matching the boundary functions constructed in the preceding section.

\begin{theorem}\label{dnint:global-comparison}
For every $n\ge4$, local intrinsic expansions induce an isomorphism
\[ \Phi_n:A_{\mathrm{int}}(U_n)_1 \xrightarrow{\ \sim\ }\mathcal U_n^\vee. \]
It identifies the lattice of coefficient characters and satisfies
$\Phi_n(\vartheta_{Ce_b})=W_b$ for all $b\in\mathcal B_n$.
The algebra $\mathcal U_n^\vee$ is finitely generated, normal, and
factorial, with unit group $\mathscr S_n^\times$.  Its superpotential is
\eqref{eq:classical-triangular-potential}.
\end{theorem}

We first identify the torus charts and their boundary functions. The
Newton polytopes of the boundary functions then show that these charts
meet every prime divisor.

\subsection{The local comparison}
\label{dnint:local-section}

Let $\mathscr M_n=A_{\mathrm{int}}(U_n)_1$ and let
$L=\mathscr S_n[Z_\rho^{\pm1}]$ be the mirror Laurent ring.
Recall $Y_a=z^{\mu_a}(1+z^{c_a})$ from
\eqref{dnmirror:eq:mu} and \eqref{dnmirror:eq:hat}.

\begin{proposition}\label{dnint:local-comparison}
There is an injective algebra homomorphism
\[ \Phi_n:\mathscr M_n\hookrightarrow L, \qquad M_n=\Phi_n(\mathscr M_n), \]
with
\[ \mathscr S_n[Z_\rho,Y_a,W_b]\subseteq M_n\subseteq\mathcal U_n^\vee. \]
The adjacent and boundary functions are the following theta functions:
\[ \Phi_n(\vartheta_{\mu_a})=Y_a,\qquad \Phi_n(\vartheta_{Ce_b})=W_b. \]
The initial torus and each adjacent torus are open charts of
$\operatorname{Spec}\mathscr M_n$.
\end{proposition}
\begin{proof}
The complementary interval coordinates have mutable leading gradients
$-e_t$ for $t\in\mathcal M$. They bound each contact multiplicity by
\eqref{dnint:finite-box} and exclude nonconstant attached branches in
the chosen chamber. The integral Laurent realization of
\cite[Proposition~A.5]{ThetaBases} therefore gives $\Phi_n$, as
verified in Appendix~\ref{app:spinor-calculations}. The bounds vanish
on the initial coordinate labels, so the $Z_\rho$ and the coefficient
characters and their inverses belong to its image.

Proposition~\ref{dnint:facet-wall} identifies each primitive wall
crossing with the corresponding LP mutation, proves Laurentness in
the adjacent chart, and gives $\Phi_n(\vartheta_{\mu_a})=Y_a$.
The intersection of the initial and adjacent Laurent rings is
$\mathcal U_n^\vee$ by the starfish theorem, so $M_n\subseteq\mathcal U_n^\vee$.
For a boundary label $Ce_b$, adjacent divisibility equates the
coefficients on successive prefixes of its interval chain. The
term with exponent $Ce_b$ has coefficient one, giving $\Phi_n(\vartheta_{Ce_b})=W_b$
(Appendix~\ref{app:spinor-marked-recognition}). In each of these
charts the image contains all its coordinates. Inverting their
product gives the full Laurent ring, as claimed.
\end{proof}

\subsection{Triangular valuations}

Let $M$ be a normal finitely generated subalgebra of $L$ satisfying
$\mathscr S_n[Z_\rho,Y_a,W_b]\subseteq M\subseteq\mathcal U_n^\vee$,
and suppose the initial logarithmic form has order zero along every
prime divisor of $\operatorname{Spec}M$.
For such a divisor $E$, write
\[ w_\rho=\operatorname{ord}_E(Z_\rho)\ge0,\qquad \lambda_{ab}=\operatorname{ord}_E(y_{ab}). \]
The coefficient units have order zero. The map $w\mapsto\lambda$ is
injective. For each diagonal $0\le d<m$, its entries satisfy
\begin{equation}
\label{eq:spinor-main-partial-sums}
 \sum_{a=1}^{m-d}\lambda_{a,a+d}=0,\qquad
 \sum_{j=1}^{a}\lambda_{j,j+d}\ge0
 \quad(a<m-d).
\end{equation}
Let $\epsilon_{ab}$ be the array with a single $1$ at $(a,b)$, and
write $T_{a,d}=\sum_{j=1}^{a}\lambda_{j,j+d}$. For $w=e_\rho$ the
array $\lambda$ depends on $Z_\rho$ as follows:
\[
\begin{array}{c|l}
 B_i&\epsilon_{1,m-i}-\epsilon_{2,m-i+1}\\
 R_{ij}&\epsilon_{j-i+2,m+1-i}-\epsilon_{j-i+3,m+2-i}\\
 E_i,\ a=m-i&\epsilon_{a,a}+\epsilon_{a,a+1}
                  -\epsilon_{a+1,a+2}-\epsilon_{a+2,a+2}\\
 P&\epsilon_{11}+\epsilon_{12}-\epsilon_{23}-\epsilon_{33}\\
 Q&\epsilon_{12}-\epsilon_{23}.
\end{array}
\]
The diagonal partial sums of each array are nonnegative, and its
diagonal totals are zero. Lemma~\ref{dnint:flow-columns} recovers $w$
from the partial sums.

\subsubsection*{Diagonal rigidity}

In the triangular array, a horizontal arrow increases $a$ by one and
a vertical arrow increases $b$ by one. Its value is the entry at its
head minus the entry at its tail. The next two lemmas concern
real arrays satisfying \eqref{eq:spinor-main-partial-sums}.

\begin{lemma}
\label{dnint:both-descents}
If $\lambda\ne0$ satisfies \eqref{eq:spinor-main-partial-sums}, then
some horizontal arrow and some vertical arrow have negative value.
\end{lemma}
\begin{proof}
The outermost diagonal has a single entry and is zero.  Suppose first
that all horizontal arrows are nonnegative.  If the next outer diagonal
is zero, the horizontal arrows into the current diagonal force every
entry except its first to be nonnegative.  The first is nonnegative
because $T_{1,d}\ge0$.  Since the total on the diagonal is zero, every
entry vanishes.  Descending induction makes the whole array zero.

If all vertical arrows are nonnegative, a zero outer diagonal forces
every entry of the current diagonal except its last to be nonpositive.
The last is also nonpositive, being the negative of a nonnegative
proper partial sum.  Again the zero total and descending induction make
the whole array zero.  Both conclusions contradict $\lambda\ne0$.
\end{proof}

\begin{lemma}
\label{dnint:one-square}
Let $\lambda$ satisfy \eqref{eq:spinor-main-partial-sums}. Suppose
every arrow has nonnegative value except the four directed sides of the square
\[ (k,\ell),\quad(k,\ell+1),\quad (k+1,\ell),\quad(k+1,\ell+1),\qquad 1\le k<\ell\le m-1, \]
and each of these four arrows has value $-1$. Let $d=\ell-k$.
If $d\ge2$, then
$\lambda=\epsilon_{k,\ell}-\epsilon_{k+1,\ell+1}$.
If $d=1$, then for some $t\in[0,1]$,
\[ \lambda=\epsilon_{k,k+1}-\epsilon_{k+1,k+2} +t(\epsilon_{k,k}-\epsilon_{k+2,k+2}). \]
If $\lambda$ is the image of $w\in\mathbb Z_{\ge0}^r$ under the
map above, then $w=e_\rho$ for some $\rho$.
\end{lemma}
\begin{proof}
Write $A^{(s)}_a=\lambda_{a,a+s}$.  Whenever the relevant arrows are
nonnegative, their inequalities are
\begin{equation}
\label{dnint:diagonal-interlacing}
 A^{(s+1)}_{a-1}\le A^{(s)}_a\le A^{(s+1)}_a.
\end{equation}
At the first and last positions the missing bounds are respectively
$A^{(s)}_1\ge0$ and $A^{(s)}_{m-s}\le0$, by the partial-sum conditions.

Every diagonal of gap greater than $d$ is zero, by downward induction
using \eqref{dnint:diagonal-interlacing}.  On diagonal $d$, the vertical
exception from $(k,\ell)$ to $(k,\ell+1)$ forces the value $1$ at
$(k,\ell)$. The horizontal exception from $(k,\ell+1)$ to
$(k+1,\ell+1)$ forces the value $-1$ at $(k+1,\ell+1)$.
The bounds on interior and extreme entries force all other entries to vanish.

On diagonal $d-1$, the other two exceptional arrows both force the
entry at $(k+1,\ell)$ to be zero.  The bounds
\eqref{dnint:diagonal-interlacing} leave only two other possible
nonzero entries: the entry at position $k$ lies in $[0,1]$, and that
at position $k+2$ lies in $[-1,0]$.  The zero total makes these $t$ and
$-t$.  If $d\ge2$, the entry at position $k+1$ of diagonal $d-2$
satisfies
$t\le A^{(d-2)}_{k+1}\le0$.
Thus $t=0$, and the remaining inner diagonals vanish by downward
induction.  If $d=1$ there is no further inner diagonal, giving the
stated family.

For an array coming from the seed, equations
\eqref{dnint:near-zero}--\eqref{dnint:far-flows} finish the argument.
When $d\ge2$, the only nonzero proper diagonal partial sum is
$T_{k,d}=1$, so exactly one $B_i$ or $R_{ij}$ has order one.
When $d=1$, the
only nonzero diagonal-one partial sum is $T_{k,1}=1$, and the
diagonal-zero partial sums are $T_{k,0}=T_{k+1,0}=t$.
The recovery formulas give orders $t$ and $1-t$ to the two variables
in the corresponding repeated-exchange pair, and order zero to every
other initial variable. Since $t$ is integral, exactly one member of
the pair has order one.
\end{proof}

\subsubsection*{Boundary Newton simplices}

\begin{lemma}
\label{dnint:marked-simplex-directions}
For any positive-dimensional face of the Newton polytope of a boundary
function in \eqref{dnint:arrow-markings}, divide its face polynomial
by one of its monomials. The result defines a smooth irreducible
hypersurface in the torus whose character lattice is generated by the
exponent differences on the face. This lattice is saturated in the
full character lattice and hence in any intermediate lattice.

Distinct horizontal boundary functions have disjoint sets of column
directions, and so do distinct vertical boundary functions.  The sets for $H_k$
and $V_i$ intersect in the single column $c_{ij}$, where $j=i+k-1$,
when $(i,j)$ is mutable, and are disjoint otherwise. If positive-dimensional
faces of two distinct boundary Newton polytopes are translates, each is
an edge joining consecutive exponents of its chain. The two chains
belong to some $H_k$ and $V_i$ and share the column of that edge.
\end{lemma}
\begin{proof}
In the initial indexing, the successive support differences are
\begin{align*}
H_k:&\quad c_{2,k+1},c_{3,k+2},\ldots,c_{m-k,m-1},\\
 V_i:&\quad c_{i,m-1},c_{i,m-2},\ldots,c_{i,i}.
\end{align*}
All are distinct columns of the unimodular matrix $C$.  A cumulative
chain built from part of an integral basis is a unimodular simplex:
its differences from the first vertex are related to those columns by
a triangular integral matrix with diagonal entries one.  Every face of
this simplex is unimodular in its affine lattice.  A nonmonomial face
polynomial is therefore, after a Laurent monomial change and a unit
factor, $1+t_1+\cdots+t_s$ with $s\ge1$.  This is smooth and
irreducible on the corresponding torus. Saturation passes to every
intermediate lattice because the corresponding quotient embeds in
the ambient torsion-free quotient.

The index difference $j-i$ distinguishes the horizontal chains, and
the first index $i$ distinguishes the vertical chains. This proves the
disjointness assertions and the formula for their unique possible
intersection.  Because all $c_a$ are part of a basis, the linear spans
of two sets of columns intersect in the span of their set-theoretic
intersection.  Equal nonzero face-direction spaces therefore require
one horizontal and one vertical chain and must be the line
$\mathbb R c_{ij}$.  Each face is consequently an edge.  A difference
between two vertices of a cumulative chain is a sum of consecutive
distinct basis columns, so it is parallel to a single column only when
the vertices are consecutive at that column.
\end{proof}

\begin{proposition}\label{dnint:divisor-visibility}
For every prime divisor of $\operatorname{Spec}M$, the vector $w$ is
zero or a coordinate vector $e_\rho$.
\end{proposition}
\begin{proof}
Suppose $w\ne0$. Then $\lambda\ne0$, so Lemma~\ref{dnint:both-descents}
gives a horizontal boundary function $H_k$ and a vertical one $V_i$
with negative minimum value. The corresponding face polynomial
has at least two terms, since the boundary function is regular at
the divisor. Each such polynomial defines a reduced irreducible
hypersurface by Lemma~\ref{dnint:marked-simplex-directions}.
Corollary~\ref{dnint:toric-face}
then shows that all these faces have minimum $-1$ and define the
same hypersurface. Their Newton polytopes are translates.

Lemma~\ref{dnint:marked-simplex-directions} now identifies the faces
as consecutive edges of exactly one $H_k$ and one $V_i$, at their
shared column. The four corresponding arrows bound one elementary
square and have value $-1$. All other arrow values are nonnegative
by integrality. Lemma~\ref{dnint:one-square} gives $w=e_\rho$.
\end{proof}

\subsection{Global comparison}

\begin{proof}[Proof of Theorem~\ref{dnint:global-comparison}]
Since $U_n$ is smooth and factorial, $\operatorname{Pic}(U_n)=0$.
Its intrinsic mirror algebra is finitely generated and normal by
\cite[Corollary~10.4]{ThetaBases}. Proposition~\ref{dnint:local-comparison}
identifies the initial torus as an open chart of $\operatorname{Spec}M_n$.
Its logarithmic volume form has order zero along every prime divisor
by \cite[Proposition~9.1]{ThetaBases}. Proposition~\ref{dnint:divisor-visibility}
thus shows that two distinct initial mutable coordinates cannot both
vanish along a prime divisor. Since $M_n$ contains every first
mutation and is Laurent in the initial and adjacent charts,
\cite[Proposition~B.8]{ThetaBases} gives
$M_n=\mathcal U_n^\vee$. The local comparison identifies the boundary
functions, and Proposition~\ref{thm:newton-ufd} gives
factoriality and the unit group.
\end{proof}

\begin{remark}\label{dnint:type-b}
Under $B_n/P_n\simeq D_{n+1}/P_{n+1}$, the signed subset coordinates
and prefix--suffix Coxeter boundary agree
(Remark~\ref{rem:spinor-type-b}).  The mirror theorem, including its boundary functions, therefore
transfers by replacing the type-$D$ index with $n+1$.
For $B_1/P_1=\mathbb P^1$ and $B_2/P_2=\mathbb P^3$, the
complements of the frozen coordinate divisors in the affine cones are
tori. Their mirrors are the dual tori with
the sums of the boundary characters as potentials.
\end{remark}

\subsection{The quadric case $D_4$}
\label{dnint:lowrank}

For $n=4$ the mirror has two mutable variables $P,Q$, with common
exchange polynomial $1+\kappa_0$.  Set
\[ \mathscr S_4=\C[\kappa_0^{\pm1},\ldots,\kappa_4^{\pm1}],\qquad R=\frac{1+\kappa_0}{PQ}. \]
The first mutation in either position gives $R$. Subsequent mutations
recover $P$ or $Q$. Thus $P,Q,R$ generate the LP algebra
$\mathcal A_4^\vee=\mathcal A(\Sigma_4^\vee)$ over $\mathscr S_4$.

\begin{proposition}\label{dnint:d4-model}
There are isomorphisms preserving the boundary functions
\[ A_{\rm int}(U_4)_1\simeq\mathcal A_4^\vee =\mathcal U_4^\vee =\mathscr S_4[P,Q,R]/(PQR-1-\kappa_0). \]
For $a,b\in\Z$, $k\in\Z^5$ and $d=\max(0,-a,-b)$, the theta
function with label $(a,b;k)$ is
\[ \Theta_{(a,b;k)} =\kappa^kP^aQ^b(1+\kappa_0)^d =\kappa^kP^{a+d}Q^{b+d}R^d. \]
\end{proposition}
\begin{proof}
The complementary spinor coordinate bounds the contact degree by $d$.
Since the unique contact direction is the $\kappa_0$ direction, write
the intrinsic expansion as $\kappa^kP^aQ^bf(\kappa_0)$, where
$\deg f\le d$ and $f(0)=1$.  Laurentness in the adjacent $P$ chart
forces $(1+\kappa_0)^{\max(0,-a)}$ to divide $f$, and the $Q$ chart
forces exponent $\max(0,-b)$.  The combined exponent is their maximum,
namely $d$.  Hence $f=(1+\kappa_0)^d$.

The monomials $P^iQ^jR^\ell$ with $i,j,\ell\ge0$ and
$\min(i,j,\ell)=0$ form a free $\mathscr S_4$-basis of this quotient:
use the monic relation to reduce every factor $PQR$.  Their images
are linearly independent in $\mathscr S_4[P^{\pm1},Q^{\pm1}]$, since the
exponent pair $(i-\ell,j-\ell)$ determines the triple in this normal
form.  The same divisibility calculation describes the upper LP algebra.
This proves the presentation and the asserted equalities.
\end{proof}

The six boundary functions, in Coxeter order, are
\[ P,\quad R,\quad\kappa_1Q,\quad\kappa_2P,\quad \kappa_3R,\quad\kappa_4Q. \]
In particular
$W=(1+\kappa_2)P+(\kappa_1+\kappa_4)Q+(1+\kappa_3)R$.

\section{Exceptional mirrors}
\label{sec:exceptional-mirrors}
\subsection{The Cayley-plane mirror}
\label{sec:e6-intrinsic-comparison}

Let $R_6$ be the Cayley-plane coordinate ring, with the twelve frozen
coordinates of Section~\ref{sec:exceptional-source}.  Set
\[ U_{\mathrm C}=\operatorname{Spec}R_6[(a_1\cdots a_{12})^{-1}],\qquad \mathscr S_{E_6}=\mathbb C[\zeta_6^{\pm1},\ldots,\zeta_{12}^{\pm1}]. \]
For the Newton construction we choose the chart
\[ (x_1,x_7,z_3,x_4,t_1),\qquad t_1=x_1x_4x_7x_{10}-a_3a_6a_9a_{12}. \]
The chart belongs to family $J$ of Daisey and Ducat
\cite[Theorem~5.4]{DD}. Appendix~\ref{app:cayley-transition} gives
the three mutations relating it to their representative. The integral
Newton characters in Appendix~\ref{app:e6-calculations} determine the
following rank-ten mirror seed $\Sigma_{E_6}^\vee$.

\subsubsection{The seed and affine model}
\label{subsubsec:e6-mirror-seed}

The mutable variables are $(s,u,v,p_1,\ldots,p_7)$.  Define
\[
\begin{gathered}
 P=\prod_{i=1}^{7}p_i,\qquad \Pi=p_1p_2p_3,\qquad
 T=p_5p_6p_7,\qquad Q=p_4T,\\
 R=p_2p_3p_6p_7,\qquad L=p_3T,\qquad H=p_1p_2p_4p_7,\\
 E=(1+R)(1+Q)+uvL(1+H).
 \end{gathered}
\]
The exchange polynomials $F_x$ and exchange Laurent polynomials $\widehat F_x$ are
\begin{equation}
\label{e6mirror:eq:seed}
 \begin{array}{c|c|c}
 x&F_x&\widehat F_x\\\hline
 s&E&E/u\\
 u&1+Q&1+Q\\
 v&1+s+Q&(1+s+Q)/Q\\
 p_i&1+s&(1+s)/(P/p_i).
 \end{array}
\end{equation}
Mutating once gives four distinct variables:
\begin{equation}
\label{e6mirror:eq:neighbors}
 f=\frac{E}{su},\qquad
 \bar u=\frac{1+Q}{u},\qquad
 \bar v=\frac{1+s+Q}{vQ},\qquad
 k=\frac{1+s}{P}.
\end{equation}
The mutation word $(u,v,s)$ gives one further function,
\begin{equation}
\label{e6mirror:eq:g}
 g=\frac{E+s(1+R)}{svT}
  =\frac{p_4(1+R)\bar v+p_3u(1+H)}{s}.
\end{equation}

Define
\begin{equation}
\label{e6mirror:eq:Y}
 \mathscr B_6=
 \frac{\mathbb C[p_1,\ldots,p_7,k,u,\bar u,v,\bar v,f,g]}
 {\left(
 \begin{array}{l}
 u\bar u-1-Q,\\
 v\bar v-1-\Pi k,\\
 Tvg-uf-1-R,\\
 p_4\bar v f-\bar u g-p_3(1+H)
 \end{array}\right)}.
\end{equation}
In this ring,
$s=Pk-1=Qv\bar v-u\bar u$.

\begin{proposition}\label{e6mirror:thm:main}
The ring $\mathscr B_6$ is a smooth integral ten-dimensional complete
intersection.  The formulas above identify it with the ordinary and
upper LP algebras of the coefficient-free seed
\eqref{e6mirror:eq:seed}.  Restoring the seven coefficient characters gives
\[ \mathcal A(\Sigma_{E_6}^\vee)=\mathcal U(\Sigma_{E_6}^\vee) =\mathscr S_{E_6}\otimes_{\mathbb C}\mathscr B_6. \]
The initial and adjacent tori meet every prime divisor.
\end{proposition}
\begin{proof}
The affine calculations in Appendix~\ref{app:e6-affine-proof} cover the
model by $D(s)$ and $D(Pk)$, since $Pk-s=1$. On $D(s)$ the
last two equations eliminate $f,g$ with determinant $s$. On $D(Pk)$
the unimodular change of characters eliminates $Q,\Pi k,R,H$.
These are smooth integral charts of dimension ten. The same calculation
proves that $s,u,v,p_1,\ldots,p_7$ are distinct prime elements and
that along the zero divisor of each, its mutation partner is generically
nonzero. By normality, the ring is the intersection of the Laurent
rings of these eleven charts. The starfish theorem identifies this
intersection with the upper LP algebra.
All fourteen generators occur under mutation, so the generated and
upper LP algebras coincide as well.
\end{proof}

\subsubsection{The twelve boundary functions}

The boundary functions have the following polynomial representatives:
\[
\begin{aligned}
 W_1&=k,&W_2&=p_4,\\
 W_3&=p_1p_2p_4p_5kf-p_2\bar u-p_5v(1+H),&W_4&=p_1,\\
 W_5&=p_7,&W_6&=\zeta_6g,\\
 W_7&=\zeta_7p_2,&W_8&=\zeta_8p_6,\\
 W_9&=\zeta_9(kf-p_7v),&W_{10}&=\zeta_{10}p_3,\\
 W_{11}&=\zeta_{11}p_5,&
 W_{12}&=\zeta_{12}(p_1p_5p_6kg-p_6\bar v-p_1u).
 \end{aligned}
\]
Although these representatives contain minus signs, their initial
Laurent expansions have positive coefficients. For the three
representatives with subtractions, they are
\begin{align*}
W_3&=\frac{E+s(1+Q)}{su\,p_3p_6p_7},\\
 W_9&=\zeta_9\frac{E+s((1+R)(1+Q)+uvL)}{suP},\\
 W_{12}&=\zeta_{12}
 \frac{E+s(2+Q+R+uvL)+s^2}{sv\,p_2p_3p_4p_5p_6p_7^2}.
\end{align*}
They follow from \eqref{e6mirror:eq:Y} and $Pk=1+s$.
The superpotential is $W=\sum_{i=1}^{12}W_i$.

\subsubsection{Intrinsic identification}

\begin{theorem}\label{thm:e6-intrinsic}
Local theta expansions induce an isomorphism
\[ A_{\mathrm{int}}(U_{\mathrm C})_1 \xrightarrow{\ \sim\ } \mathscr S_{E_6}\otimes_{\mathbb C}\mathscr B_6. \]
The theta function indexed by the divisor $a_i=0$ maps to $W_i$ for each
$1\le i\le12$.
\end{theorem}
\begin{proof}
The integral change of characters splits off a seven-dimensional torus,
giving $U_{\mathrm C}=X\times\mathbb G_m^7$.
For $X$, the four wall calculations in
Appendix~\ref{app:e6-intrinsic-details} identify the adjacent charts.
Equation~\eqref{eq:e6-contact-11} embeds the intrinsic algebra in
the intersection of their Laurent rings with the initial Laurent
ring, which is $\mathscr B_6$ by Proposition~\ref{e6mirror:thm:main}.
By Proposition~\ref{prop:e6-finite-recognition}, its image contains
$f,\bar u,\bar v,k,g$. Together with the initial coordinates these
generate $\mathscr B_6$, proving equality. The same proposition
identifies the three remaining boundary functions $W_3,W_9,W_{12}$
after removing their coefficient units. Restoring the torus factor by
\cite[Lemma~3.7]{ThetaBases} gives the asserted isomorphism with all
twelve boundary labels.
\end{proof}

\subsection{The Freudenthal mirror}
\label{sec:e7-mirror}

Let
\[ U_{\mathrm F}=\operatorname{Spec}R_7[(a_0\cdots a_{17})^{-1}],\qquad \mathscr S_{E_7}=\mathbb C[\zeta_0^{\pm1},\ldots,\zeta_7^{\pm1}]. \]
For the seed of Theorem~\ref{thm:primary-freudenthal-lpa}, the
twenty characters $\chi_i$ in Appendix~\ref{app:primary-newton}
define the chamber $\operatorname{val}(\chi_i)>0$. The dual mutable
coordinates are $v_1,\ldots,v_{20}$. The remaining eight dual
characters are the coefficient variables $\zeta_0,\ldots,\zeta_7$.

\subsubsection{The seed and boundary functions}
\label{subsubsec:e7-mirror-seed}

Let $I_1=\{1,5,15,18\}$, $I_2=\{6,7,12,13,20\}$,
$I_3=\{11,14\}$, and $I_4=\{16,17,19\}$.  The ordinary exchanges are
\[
\begin{array}{c|l}
 i&E_i\\\hline
 I_1&v_{11}+v_3\\
 I_2&v_2+v_8v_9\\
 I_3&v_1v_4+v_{19}v_3\\
 I_4&v_{14}v_2+v_{20}v_4\\
 2&v_{10}v_{16}v_{17}v_9+v_{12}v_{13}v_{20}v_4v_6\\
 3&v_1v_{15}v_{17}v_{18}v_5+v_{11}v_{14}\\
 4&v_{10}v_{15}v_{16}v_{17}v_{19}+v_{11}v_{14}v_2\\
 8&v_{13}v_{20}+v_{17}\\
 9&v_{12}v_{13}v_{19}v_6v_7+v_2\\
 10&v_{12}v_4+v_2v_5.
\end{array}
\]
For $i\in I_\ell$ the exchange Laurent polynomial is
$\widehat E_i=E_i\big/\!\prod_{j\in I_\ell\setminus\{i\}}v_j$.
For $i=2,3,4,8,9,10$, it equals $E_i$.  These formulas define the
mirror LP seed $\Sigma_{E_7}^\vee$.

For the boundary functions we use the following mutation partners:
\[
\begin{aligned}
 \eta_1&=\frac{v_{11}+v_3}{v_1v_5v_{15}v_{18}},&
 \eta_2&=\frac{v_2+v_8v_9}{v_6v_7v_{12}v_{13}v_{20}},\\
 \eta_3&=\frac{v_1v_4+v_{19}v_3}{v_{11}v_{14}},&
 \eta_4&=\frac{v_{14}v_2+v_{20}v_4}{v_{16}v_{17}v_{19}},\\
 \tau_8&=\frac{v_{13}v_{20}+v_{17}}{v_8},&
 \tau_9&=\frac{v_{12}v_{13}v_{19}v_6v_7+v_2}{v_9},&
 \tau_{10}&=\frac{v_{12}v_4+v_2v_5}{v_{10}}.
\end{aligned}
\]
Write $W_j=\epsilon_j\overline W_j$, where $\epsilon_j=\zeta_j$ for
$0\le j<8$ and $\epsilon_j=1$ otherwise.  The eighteen functions are
\[
\begin{aligned}
 \overline W_0&=v_{15},& \overline W_1&=v_5,& \overline W_2&=v_{18},\\
 \overline W_3&=\frac{v_{17}+v_{14}\eta_1}{v_3},&
 \overline W_4&=\eta_3,&
 \overline W_5&=\frac{v_{10}v_{15}+v_{11}\eta_4}{v_4},\\
 \overline W_7&=v_{13},&\overline W_9&=v_7,&\overline W_{10}&=v_{12},\\
 \overline W_{11}&=v_6,&\overline W_{12}&=\tau_8,&\overline W_{13}&=\eta_2,\\
 \overline W_{14}&=\frac{v_{10}v_7+\eta_4\tau_9}{v_2},&
 \overline W_{16}&=\eta_1,&\overline W_{17}&=v_1,
\end{aligned}
\]
with
\[
\begin{aligned}
 \overline W_6&=\frac{v_{16}\tau_8}{v_{13}v_{20}}
 +\frac{v_{16}v_{17}v_9}{v_{13}v_2v_{20}}+\frac{v_6\tau_{10}}{v_2},&
 \overline W_8&=\frac{v_{19}+v_{20}\eta_2}{v_9},\\
 \overline W_{15}&=\frac{v_{16}}{v_3}
 +\frac{v_{18}\tau_{10}}{v_4}
 +\frac{v_{15}v_{16}v_{17}v_{18}v_5\eta_3}{v_3v_4}.
\end{aligned}
\]
The superpotential $W=\sum_{j=0}^{17}W_j$ has forty distinct Laurent
monomials in the full character lattice, all with coefficient one.
The degree character is $\mathfrak q_{E_7}=\prod_{j=0}^7\zeta_j$.

\subsubsection{Newton reconstruction}

\begin{proposition}\label{prop:primary-newton}
The seed $\Sigma_{E_7}^\vee$ and the functions $W_j$ are the Newton
reconstructions from $\Sigma_{E_7}$ in the chamber
$\operatorname{val}(\chi_i)>0$.  All $W_j$ belong to
$\mathcal U(\Sigma_{E_7}^\vee)$. The character matrix is unimodular, and
the twenty $\chi_i$ span the saturated support-difference lattice.
\end{proposition}
\begin{proof}
The linear coordinates and the cubic mutation $f^\sharp=F_f/(hf)$
form a family of $57$ regular functions.  The least monomial of
$G=x_{15}^{\,2}x_2y_{14}x_5y_{11}x_{10}x_{13}x_0^{\,2}y_1^{\,3}$
has exponent $(-1,\ldots,-1)$ in the ten mutable coordinates.
The regular-function inequalities therefore bound a contact correction
$\beta\in\mathbb Z_{\ge0}^{10}$ by
$\sum_i\beta_i\le\delta_G(m)$ at label $m$.
Appendix~\ref{app:primary-newton} gives the finite support and adjacent
Laurent-divisibility calculations. At each facet the bounds allow
only the two exponents of the proposed exchange. Their difference is
primitive and the two monomials are coprime, so the binomial is
irreducible. Normalization divides by every other variable with the
same exchange, once each. No other factor occurs, since setting a
variable to zero in a different binomial leaves either a monomial
or a nonassociate binomial.
Proposition~\ref{prop:direct-facet-counts} determines the wall
coefficients by counting the corresponding contacts.
For each boundary label, the linear equations for Laurentness in the
adjacent charts have a one-dimensional solution space. Taking the
least coefficient to be one gives $W_j$. The starfish theorem
\cite[Theorem~1.3]{Fei} then gives $W_j\in\mathcal U(\Sigma_{E_7}^\vee)$.
The determinant and support-lattice calculations give the last assertion.
\end{proof}

\subsubsection{Intrinsic comparison}

\begin{proposition}\label{prop:direct-facet-counts}
Let $\beta^{(i)}$ be the nonzero contact vector at facet $i$ in
\S\ref{subsec:freudenthal-support-bounds}, and let $b_i$ be the sum
of its contact directions, counted with multiplicity. In the
$\chi_j$-coordinates, $b_i$ is the oriented exponent difference of $E_i$.
At that facet of the chamber $\operatorname{val}(\chi_j)>0$, the
primitive wall function is $1+v^{b_i}$, where
$v^{b_i}=\prod_{j=1}^{20}v_j^{(b_i)_j}$.
\end{proposition}

At twelve facets the curve meets just one coordinate divisor, and the
centre equation has a simple root after reduction. The other eight facets
require five counts with two contacts and three with three contacts.
Appendix~\ref{app:direct-contact-counts} computes these counts.

\begin{proposition}
\label{prop:direct-rigidity}
Let $\nu$ be a normalized divisorial valuation for which the
logarithmic volume form has order zero and $\nu(\zeta_j)=0$ for all
coefficient characters. Suppose $w=(\nu(v_1),\ldots,\nu(v_{20}))$
is nonnegative and that every first mutation $v_i'$ and every
boundary function $W_j$ has nonnegative valuation. Then $w=0$ or
$w=e_i$ for some $i$.
\end{proposition}

The proof of Proposition~\ref{prop:direct-rigidity} in
Appendix~\ref{app:direct-global} considers all eighty possible
irreducible factors of face polynomials of negative weight. For each
factor, an exact computation with rational inequalities leaves only
zero and the coordinate vectors as possible values of $w$.

\begin{theorem}
\label{thm:e7-global-mirror}
There is an isomorphism of $\mathscr S_{E_7}$-algebras
\[ A_{\mathrm{int}}(U_{\mathrm F})_1\xrightarrow{\ \sim\ } \mathcal U(\Sigma_{E_7}^\vee) \]
carrying the theta function indexed by $a_j=0$ to $W_j$ for every
$0\le j\le17$.  The upper LP algebra is finitely generated, normal, and
factorial, and its unit group is $\mathscr S_{E_7}^\times$.
Its superpotential is $W=\sum_{j=0}^{17}W_j$.
\end{theorem}

\begin{proof}
The regular function in Proposition~\ref{prop:primary-newton} has a
Newton vertex negative in every mutable direction. It gives the
marked Laurent realization of \cite[Proposition~A.5]{ThetaBases}
in the primary chamber. Proposition~\ref{prop:direct-facet-counts}
and \S\ref{app:direct-intrinsic-functions} identify the twenty first
mutations and all eighteen boundary theta functions. The intrinsic
image $\mathscr R_{E_7}$ therefore satisfies
\[ \mathscr S_{E_7}[v_i,v_i',W_j]\subseteq\mathscr R_{E_7}\subseteq\mathcal U(\Sigma_{E_7}^\vee). \]
It is finitely generated and normal, and the logarithmic volume on its initial
torus has order zero along every prime divisor
\cite[Corollary~10.4 and Proposition~9.1]{ThetaBases}. By
Proposition~\ref{prop:direct-rigidity}, two distinct initial mutable
coordinates cannot both vanish along such a divisor. The codimension-one criterion
\cite[Proposition~B.8]{ThetaBases} gives
$\mathscr R_{E_7}=\mathcal U(\Sigma_{E_7}^\vee)$, and
Proposition~\ref{thm:newton-ufd} gives factoriality and the unit group.
\end{proof}

\section{The integral theta basis}
\label{sec:minuscule-theta-upgrade}

\subsection{Integral descent}
At each mutation choose the primitive integral representative of the
exchange polynomial, up to sign, and use the same normalizing monomial
as over $\mathbb C$. Let
$\mathcal U_{X,\mathbb Z}^\vee$ be the upper LP algebra over
$\mathbb Z[\kappa_j^{\pm1}]$, with $\zeta$ in place of $\kappa$ in the
exceptional cases. Write $A_{\mathrm{int},\mathbb Z}(U_X)_1$ for the
integral counting algebra at the specialization $q^\beta=1$.

\begin{theorem}
\label{thm:minuscule-integral}
The isomorphisms of Theorem~\ref{thm:intro-mirror} restrict to
\[ A_{\mathrm{int},\mathbb Z}(U_X)_1 \xrightarrow{\ \sim\ }\mathcal U_{X,\mathbb Z}^\vee. \]
The intrinsic basis has nonnegative integral structure constants and
nonnegative integral expansions in the marked initial chart. Every
theta function is a Laurent polynomial with integer coefficients in
every LP seed.
\end{theorem}
\begin{proof}
The structure constants are counts, and the local expansions in the
marked chart have nonnegative integer coefficients and distinct monic
least terms for the order of \S\ref{sec:newton-program}
\cite[Propositions~A.3 and~A.5]{ThetaBases}. By
Theorem~\ref{thm:intro-mirror}, each expansion is Laurent over
$\mathbb C$ in every seed. Suppose it is integral in one seed. For
a mutation in direction $i$, each coefficient of $x_i^{-d}$, $d>0$,
is divisible over $\mathbb C$ by $F_i^d$ in the other Laurent
coordinates, by \eqref{eq:newton-divisibility}. The polynomial $F_i^d$
is primitive. Gauss's lemma gives the same divisibility over
$\mathbb Z$, and the normalizing monomial is a unit. Induction along
a mutation path proves integral Laurentness.

Conversely, an element of $\mathcal U_{X,\mathbb Z}^\vee$ has a finite
complex theta expansion by Theorem~\ref{thm:intro-mirror}. In the marked
chart its least coefficient is the coefficient of the unique theta
summand with that least exponent, hence is an integer. Subtract this
integer multiple of the theta function. The remainder is integral and
has one fewer summand. Induction gives integral coefficients throughout.
\end{proof}

\subsection{Valuative independence of the intrinsic basis}

\begin{theorem}\label{thm:minuscule-valuative-existence}
\label{thm:minuscule-theta-criterion}\label{subsec:newton-minimality}
In each comparison of Theorem~\ref{thm:intro-mirror}, the intrinsic
theta basis is valuatively independent for every real monomial
valuation in the marked initial chart and in every reachable LP
seed. In particular, in any such seed and for any finite family of
complex coefficients $c_m$, not all zero,
\[ \Newt\!\left(\sum_m c_m\Theta_m\right) =\conv\bigcup_{c_m\ne0}\Newt(\Theta_m). \]
Every regular extended cluster monomial equals an intrinsic theta
function up to sign. Of the two signed representatives, the theta
function is the one whose least term in the marked initial chart has
positive coefficient.
\end{theorem}
\begin{proof}
In each family the marked chart comes from a regular function with
a Newton vertex negative in every mutable coordinate. Thus
\cite[Theorem~4.10]{ThetaBases} gives valuative independence there.
The full lattice change is unimodular, and LP mutation preserves
the logarithmic volume up to sign. Valuative independence therefore
holds in every reachable seed \cite[Proposition~A.13]{ThetaBases}.
A regular monomial $M$ in a seed has a one-point Newton polytope.
Every constituent of its theta expansion must therefore be a scalar
multiple of the same monomial in that seed. Linear independence
leaves a single term, say $M=c\Theta_m$. By
Theorem~\ref{thm:minuscule-integral}, $c$ is an integer. In the seed
where $M$ is a monomial of coefficient one, the coefficient of $M$
in $\Theta_m$ is $1/c$, also an integer. Hence $c=\pm1$. The least
term of $\Theta_m$ in the marked chart has coefficient one, which
determines the sign.
\end{proof}

In all three families, the integral theta basis is
\emph{atomic in the intrinsic local charts}. This means that an
element of the integral algebra has nonnegative coefficients
in the intrinsic local expansion at every generic point of the marked
source skeleton precisely when it is a nonnegative integer combination
of theta functions \cite[Theorem~A.11]{ThetaBases}. The theorem applies
on the same compactification as the Laurent realization. For the
quadric below we also prove atomicity using just its three LP charts.

\begin{corollary}\label{prop:newton-intersection}
Let $P$ be a bounded rational polytope in $M_{\mathbb R}$, where $M$
is the character lattice of the marked initial chart, and define
\[ A_P=\mathcal U(\Sigma_X^\vee)\cap \operatorname{Span}_{\mathbb C}\{z^a:a\in P\cap M\}. \]
Then
\[ A_P=\bigoplus_{\Newt(\Theta_m)\subseteq P}\mathbb C\Theta_m. \]
In particular the theta labels occurring in $A_P$ belong to the
finite set $P\cap M$. On a known finite support, Laurentness in the
adjacent charts imposes finitely many linear equations on the coefficients.
\end{corollary}
\begin{proof}
Apply the preceding theorem to a theta expansion of an element of
$A_P$. Every nonzero constituent has Newton polytope contained in
$P$. Conversely, each theta function on the right belongs to $A_P$.
Its label occurs as an exponent in its marked expansion.
\end{proof}

We can now describe equality in the smallest-polytope property
of \cite[Theorem~2.1]{ThetaBases}. In the marked chart, write
$\Delta(m)=\Newt(\Theta_m)$ and let $\Delta^-(m)$ be the convex hull
of the lattice points of $\Delta(m)$ other than its vertices. We
allow the empty hull and set $A_{\varnothing}=0$. An element is
\emph{monic} if its least term has coefficient one.

\begin{proposition}\label{prop:minuscule-rigid-window}\label{prop:newton-vertex}
Every monic element with least exponent $m$ has Newton polytope
containing $\Delta(m)$. Those with Newton polytope exactly
$\Delta(m)$ form the affine space $\Theta_m+A_{\Delta^-(m)}$.
In particular, $\Theta_m$ is the unique such element precisely when
$A_{\Delta^-(m)}=0$.
\end{proposition}
\begin{proof}
Distinct theta functions have distinct monic least terms, so the
coefficient of $\Theta_m$ in the expansion is one. The Newton
polytope formula gives the first assertion. Suppose another
constituent supported in $\Delta(m)$ contains a vertex of $\Delta(m)$.
Choose a weight minimized uniquely at that vertex. Both theta
functions then have a single least term at the same exponent.
A linear combination cancelling these two terms contradicts
valuative independence. Thus every other constituent is supported
in $\Delta^-(m)$. Conversely, adding an element of $A_{\Delta^-(m)}$
changes no vertex coefficient, so the least term and the polytope
are preserved.
\end{proof}

\subsection{The quadric mirror}
\begin{corollary}\label{cor:d4-theta-basis}
The basis of Proposition~\ref{dnint:d4-model} is valuatively independent
and Laurent-positive in every seed over the specified integral coefficient
ring. Its elements are precisely the extended cluster monomials, and it
is atomic for the LP atlas.
\end{corollary}
\begin{proof}
By Proposition~\ref{dnint:d4-model} the theta functions are exactly
the monomials $\kappa^kP^iQ^jR^\ell$ with $i,j,\ell\ge0$ and
$\min(i,j,\ell)=0$. Each is a monomial in one of the three clusters.
In the $P,Q$ chart, eliminating $R$ by $R=(1+\kappa_0)/(PQ)$ gives
nonnegative coefficients. If $\ell>0$, either $i=0$ or $j=0$, so
every term then has a negative $P$- or $Q$-exponent. Hence the
coefficient of $\kappa^kP^iQ^j$ for $i,j\ge0$ in any theta expansion
is exactly the basis coefficient of that monomial. The same argument
in the other two charts detects all basis coefficients. Positivity in
the three charts is therefore equivalent to being a nonnegative
integer combination of theta functions. Valuative independence follows
from Theorem~\ref{thm:minuscule-valuative-existence}.
\end{proof}

\section{Lie-theoretic structure}
\label{sec:lie-theory}

The coefficient torus of each mirror is determined by the degrees
and weights of the minuscule coordinates. In type $D$, the Newton
polytope of the potential also recovers the minuscule root poset.

\subsection{The coefficient torus and the weight lattice}

Let $G$ be simply connected, let $T_G\subset G$ be a maximal torus,
and write $\ell=\operatorname{rank}G$.
Cone scaling and $T_G$ act on $R_X$.
Let $\Lambda$ be the character lattice of the initial torus of $U_X$.
The homomorphism $\gamma_X:\Lambda\to\mathbb Z\oplus X^*(T_G)$ sends
each initial coordinate to its homogeneous degree and its weight
as a function. Its image $\Gamma_X$ is the character lattice of
the effective degree-and-weight torus acting on the cone.

Let $L_X\subset\Lambda$ be the saturated lattice generated by the
support differences in the Newton construction.

\begin{proposition}\label{prop:lie-coefficient-torus}
For each of the three families,
\[ L_X=\ker(\gamma_X),\qquad \Lambda/L_X\simeq\Gamma_X, \qquad \operatorname{rank}\Gamma_X=\ell+1. \]
The mirror coefficient lattice is canonically
$L_X^\perp=\operatorname{Hom}(\Gamma_X,\mathbb Z)$.
Consequently the coefficient torus is dual to the effective
degree-and-weight torus acting on the cone.
\end{proposition}
\begin{proof}
The initial coordinates and the regular functions used to construct
$L_X$ are homogeneous $T_G$-eigenvectors.  Two monomials in the Laurent
expansion of one such function have the same degree and weight.
Hence $L_X\subseteq\ker(\gamma_X)$.
The action of $\mathbb G_m\times T_G$ on the cone has finite kernel.
Indeed, a torus element acting as a scalar on this representation is
central, and the simple group $G$ has finite centre. Since the initial coordinates generate
the function field, their degree-and-weight characters have rank
$\ell+1$.

By Proposition~\ref{dnmirror:prop:unimod} and
Appendices~\ref{app:e6-calculations}--\ref{app:primary-newton},
the $\dim\widehat X-\ell-1$ Newton characters form part of an integral
basis of $\Lambda$.
Thus $L_X$ is saturated and has the same rank as $\ker(\gamma_X)$,
so the two lattices agree. In the dual basis, the mirror coefficient
characters span the annihilator of $L_X$. This annihilator is
$\operatorname{Hom}(\Lambda/L_X,\mathbb Z)=\Gamma_X^*$.
\end{proof}

The coefficient torus is isogenous to $\mathbb G_m\times T_G^\vee$,
where $T_G^\vee$ is the dual torus. Its rank is $n+1$, $7$, or $8$
according as the type is $D_n$, $E_6$, or $E_7$. The inclusion of the
coefficient ring gives a morphism
\[ \operatorname{Spec}\mathcal U(\Sigma_X^\vee) \longrightarrow\operatorname{Spec}\mathbb C[\Gamma_X^*]. \]
The character $\mathfrak q$ corresponds to cone scaling. Fixing its
value leaves $\ell$ independent coefficient parameters on the dual torus.

\subsection{The minuscule root poset in type $D$}

For $X=\operatorname{OG}^+(n,2n)$ and $m=n-1$, the triangular
poset $P_m$ is the minuscule poset of the half-spin representation.
Write $\varepsilon_1,\ldots,\varepsilon_n$ for the standard orthonormal
basis in the Euclidean realization of $D_n$. The identification with
the positive roots outside the Levi of $P_n$ is
\[ (a,b)\longmapsto \beta_{ab}=\varepsilon_{n-b}+\varepsilon_{n-a+1}. \]
The root order agrees with the poset order, and
$\operatorname{ht}(\beta_{ab})=a+b-1=\mathbf h_{ab}$.
Thus the horizontal and vertical ratios in the potential are indexed
by covering relations in the minuscule root poset. The other two terms
correspond to its minimum and maximum.

If $\Delta_m$ is the Newton polytope of the fixed-$\mathfrak q$
potential, Section~\ref{sec:classical-mirror-seeds} gives
$\Delta_m^\circ=(2n-2)\mathcal O(P_m)-\mathbf h$.
For the minuscule embedding, Spacek and Wang identify this order
polytope with a Newton--Okounkov body and prove that the Pl\"ucker
coordinates form a Khovanskii basis \cite[Theorem~1.1]{SWChevalley}.
In particular, for every integer $d\ge0$,
\[ \#\bigl(d\mathcal O(P_m)\cap\mathbb Z^{P_m}\bigr) =\dim H^0(X,\mathcal O_X(d)). \]

\subsection{Comparison with canonical homogeneous-space mirrors}

Rietsch constructs Landau--Ginzburg models for $G/P$ using the Langlands
dual group and an open Richardson variety \cite{Rietsch}. For
cominuscule $G/P$, Spacek computes the potential on a Lusztig torus
\cite{SpacekLaurent}. Spacek and Wang give canonical Pl\"ucker-coordinate models for all
cominuscule spaces and identify them with Rietsch's models
\cite{SWCanonical}. Their exceptional and orthogonal constructions
are given in \cite{SWExceptional,SWOrthogonal}.
Our construction starts from the complement of the Coxeter boundary
and identifies the theta function of each component. To compare the
resulting Landau--Ginzburg models, one must identify the affine
domains and their potentials. Already for the six-dimensional quadric,
the two affine domains differ.

\begin{example}[The six-dimensional quadric]\label{ex:lie-quadric-difference}
At $\mathfrak q=1$,
the $D_4$ mirror in Section~\ref{dnint:global-completion-section} has
coordinate ring
\[ \frac{\mathbb C[\kappa_0^{\pm1},\kappa_1^{\pm1}, \kappa_2^{\pm1},\kappa_3^{\pm1},P,Q,R]} {(PQR-1-\kappa_0)}. \]
Its units modulo constants are generated by the four $\kappa_i$.
The morphism defined by these units has a nonsmooth fibre precisely
over $\kappa_0=-1$, an irreducible hypersurface in the unit torus.

The canonical mirror of $Q^6$ has coordinate ring
\[ \frac{\mathbb C[A^{\pm1},B^{\pm1},C^{\pm1},D^{\pm1}, x,x',y,y']} {(xx'-C-D,\ yy'-AB-D)}; \]
this is the specialization $m=4$, $p_0=1$ of
\cite[\S5.2, equation~(51)]{PRW}, with
$(A,B,C,D)=(p_3,p'_3,p_6,\delta_1)$ and
$(x,x',y,y')=(p_1,p_5,p_2,p_4)$.
Its units modulo constants are generated by $A,B,C,D$.
Indeed, localizing at $x,y$ makes any unit a Laurent monomial.
Regularity of that unit and its inverse along $x=0$ and $y=0$
forces the exponents of $x,y$ to vanish.
Its unit morphism has nonsmooth fibres over the two distinct
irreducible hypersurfaces $C+D=0$ and $AB+D=0$.
An isomorphism of affine varieties identifies their groups of units
and hence these morphisms up to an automorphism and translation of
the target torus. The numbers of irreducible components of the
nonsmooth fibre loci differ, so the two affine domains are not isomorphic.
\end{example}

A uniform construction of the Coxeter-boundary mirrors from root
subgroups or generalized minors remains open.

\appendix
\phantomsection
\addcontentsline{toc}{part}{Appendices}
\section{Freudenthal coordinate ring and chart comparisons}
\label{supp:aux-original}
\label{app:primary-comparisons}

We prove Theorem~\ref{thm:primary-freudenthal-lpa} by passing through
the auxiliary seed $\Sigma_{E_7}^\circ$. Until the comparison of the two
seeds in \S\ref{supp:comparison}, we omit the superscript $\circ$ from
its variables $h,b,c,d,e,f,g,r,q,u$. In particular, $d$ denotes $y_{10}$
in the auxiliary seed and $x_{16}$ in the primary seed.

\subsection{Coordinate convention}\label{app:e7-coordinate-convention}
We follow the upper-sign convention of \cite[Section~6.1]{DD}.
The Coxeter element shifts the indices of $a_i,x_i,y_i$ modulo $18$
and interchanges $z_1,z_2$. The cyclic translates of the following
eight quadrics generate the defining ideal.
\begin{equation}
\label{eq:e7-defining-quadrics}
 \begin{aligned}
 x_1x_2={}&a_3x_{17}+a_2y_0+a_1y_3+a_0x_4+a_{17}a_4,\\
 y_{14}y_1={}&x_{15}y_4-a_0x_{10}-a_{15}x_5+x_0y_{11}+x_{13}x_2,\\
 y_2y_1={}&a_2y_{12}+y_5x_0+y_{16}x_3+a_1y_9+a_5a_{16},\\
 x_4y_1={}&x_2y_5+a_5x_{17}+a_4y_{16}-a_2y_8-a_1x_7,\\
 x_2x_6={}&x_4y_4-a_4z_2-a_5y_0-a_3y_8+a_1a_7,\\
 y_1y_3={}&x_{17}x_5+x_2z_1+a_0x_7+a_4x_{15}-a_2y_{11},\\
 y_4y_{16}={}&y_1z_2-y_8x_0-y_{12}x_2-a_1x_{10}+a_5a_{15},\\
 z_1z_2={}&y_3y_{12}+y_7y_{16}+y_8y_{17}
       +x_1x_{10}+x_3x_{12}+x_5x_{14}\\
 &+a_0a_9+a_2a_{11}-a_3a_{12}+a_4a_{13}+a_6a_{15}.
\end{aligned}
\end{equation}
Gaussian elimination over $\mathbb Q$ gives rank $133$ for the
coefficient matrix of the $144$ translates. The elimination data are in
\nolinkurl{anc/freudenthal_quadric_rank_certificate.json}.

\subsection{Coordinates and exchanges}
\label{subsec:e7-source}

Let $R_7=\mathbb C[\widehat{E_7/P_7}]$. Its $56$ linear coordinates are
$a_i,x_i,y_i$ for $i\in\mathbb Z/18$ and $z_1,z_2$. The first three
families are Coxeter orbits of length $18$, while $z_1,z_2$ form an orbit
of length two. The frozen variables $a_i$ generate the coefficient
ring $S_{E_7}=\mathbb C[a_0,\ldots,a_{17}]$.

The three higher-degree functions in the auxiliary cluster are
\begin{equation}
\label{eq:e7-webs}
\begin{aligned}
r&=x_{17}y_{10}-a_{17}x_9,\qquad
 q=x_6y_{13}-a_6x_{14},\\
 u&=x_{14}x_4y_7-a_{14}x_4x_6-a_3x_{14}x_9-a_4x_{14}y_{10}.
\end{aligned}
\end{equation}
The initial cluster is
\begin{equation}
\label{eq:e7-source-cluster}
 (h,b,c,d,e,f,g,r,q,u)
 =(x_1,x_{11},x_9,y_{10},x_6,x_{14},x_4,r,q,u).
\end{equation}
The cluster variables have degrees $(1,1,1,1,1,1,1,2,2,3)$ in this order.

\subsection{Exchange polynomials}

Set
\[ P=a_6a_{11}f+a_7bf+a_9a_{14}e+a_{10}ef+a_{12}de+a_{13}ce. \]
The ten ordinary exchange polynomials are
\begin{align*}
F_h={}&efq\bigl(a_0dg+a_3r+a_{17}(a_3c+a_4d)\bigr)
       +df(er+u)(a_1a_6+a_2e)+a_1dq(u+a_{14}eg),\\
 F_b={}&a_{11}(a_6f+q)+e(a_9a_{14}+a_{10}f+a_{12}d+a_{13}c),\\
 F_c={}&fg(a_6a_{11}+a_7b+a_8d+a_{10}e)
                      +a_9(a_4df+a_{14}eg+u),\\
 F_d={}&r+a_{17}c,\quad F_e={}q+a_6f,\quad  F_f={}u+a_{14}eg,\\
 F_g={}&u+a_3cf+a_4df,\qquad F_q={}hP+b(er+u),\\
 F_r={}&g(a_{16}d+a_{17}b)(hP+bu)+hdgq(a_{11}a_{16}+a_{15}b)\\
       &+bq\bigl(dg(a_0f+a_1a_{14})+a_{17}f(a_3c+a_4d)+a_{17}u\bigr),\\ 
 F_u={}&c\left.F_r\right|_{u=0}
       +br\left\{cf\bigl(d(a_1a_6+a_2e)+a_3q\bigr)+h\bigl(\left.F_c\right|_{u=0}+a_5cdf+a_{13}ceg\bigr)\right\}.
\end{align*}
The associated Laurent exchange polynomials are $\widehat F_v=F_v/M_v$,
where
\[
\begin{array}{c|cccccccccc}
v&h&b&c&d&e&f&g&r&q&u\\\hline
M_v&def&e&f&1&1&1&1&bg&1&bd\\
\end{array}
\]
Thus $v'=F_v/(vM_v)$.

Each $F_v$ is independent of $v$ and has no mutable monomial factor.
In the order $h,b,c,d,e,f,g,r,q,u$, the polynomials are primitive and linear
in $a_0,a_{10},a_8,r,q,u,$ $u,a_{15},a_7,a_5$, respectively.
The linear coefficients are monomials coprime to the constant terms,
so Gauss's lemma proves irreducibility over $\mathbb C$.
The LP normalization gives the monomials $M_v$ in the table.

\subsection{The first mutations}

Mutation in each of the ten directions gives the following polynomials
in the linear coordinates.
\begin{align*}
b'={}&x_{12},\quad d'={}x_{17},\quad e'={}y_{13},\\
 c'={}&x_4x_8-a_3a_9,\qquad q'={}x_{11}y_0-a_{11}x_1,\\ 
 f'={}&x_4y_7-a_4y_{10}-a_3x_9,\qquad g'={}x_{14}y_7-a_{14}x_6,\\
 r'={}&x_{14}(y_2y_7-x_3y_{10}-x_1x_8+a_3x_{11})
                   -x_6(a_{13}x_1+a_{14}y_2),\\
 h'={}&x_2q-a_7(a_2x_{14}+a_1y_{13})-(a_1a_6+a_2x_6)x_{12},\\
 u'={}&x_9(x_1y_{16}-a_2x_{14}-a_1y_{13})-a_9x_1x_{17}.
\end{align*}
Their exchange identities $vM_vv'=F_v$ hold by substitution in
the injective Laurent chart constructed below.

\subsection{The upper coordinate ring}

\begin{proposition}\label{thm:e7-upper}
The rank-ten seed \eqref{eq:e7-source-cluster} satisfies
$\mathcal A(\Sigma_{E_7}^\circ)\subseteq\mathcal U(\Sigma_{E_7}^\circ)=R_7$.
Every cluster variable is regular on the Freudenthal cone.
\end{proposition}
\begin{proof}
To construct the initial chart, let
\[ L_0=S_{E_7}[h^{\pm1},b^{\pm1},c^{\pm1},d^{\pm1},e^{\pm1},f^{\pm1},g^{\pm1},r^{\pm1},q^{\pm1},u^{\pm1}]. \]
We compute Laurent expressions in $L_0$ for the $56$ coordinates
from the cyclic quadratic relations. The complete expressions are in
\nolinkurl{anc/freudenthal_source_coordinates.json}, and the
adjacent-chart divisibilities are recorded in
\nolinkurl{anc/freudenthal_source_divisibilities.json}.
All identities can be checked over $\mathbb Q$. For example,
\[ x_{17}=\frac{r+a_{17}c}{d},\qquad y_{13}=\frac{q+a_6f}{e},\qquad y_7=\frac{u+a_{14}eg+a_3cf+a_4df}{fg}. \]
The expressions satisfy the $144$ cyclic translates of the defining
quadrics in \eqref{eq:e7-defining-quadrics} and hence define a homomorphism
$R_7\to L_0$. The eighteen frozen coordinates, seven initial linear
coordinates, and three functions in \eqref{eq:e7-webs} map to the
$28$ independent indeterminates of $L_0$. The image has transcendence
degree $28$, so the homomorphism is injective because $R_7$ is a
$28$-dimensional domain. After inverting the ten mutable functions,
we obtain
$R_7[(hbcdefgrqu)^{-1}]=L_0$. Applying
\eqref{eq:newton-divisibility} to the negative powers of each mutable
variable gives $204$ divisibility conditions, including those at poles
of order two. The identities in the second file verify all of them.
Thus $R_7$ is contained in
all ten adjacent Laurent rings.

By Lemma~\ref{lem:homogeneous-cone}, $R_7$ is factorial and each
initial degree-one variable is prime. For the higher-degree variables,
we grade by degree and by the weight for the rank-seven maximal torus.
All $56$ degree-one weights are distinct. The connected torus acts
trivially on the finite set of irreducible factors of a semi-invariant,
up to associates. Each such factor is therefore itself a semi-invariant.
The same argument applies to the grading by degree. Thus a reducible degree-two or
degree-three variable has a degree-one coordinate factor.

Since $r,q,u$ are units in the initial Laurent ring, such a degree-one
factor must be a unit there as well.  The Laurent expressions show that the only degree-one coordinates invertible
in $L_0$ are $h,b,c,d,e,f,g$, since the frozen coordinates have not
been inverted. For each of these seven coordinates $v$, none of
$r/v,q/v,u/v$ belongs to the weight space it would have to occupy in
$R_7$. In degree one, this amounts to comparison with a single
coordinate when the weight occurs. In degree two, the coordinate
products of the required weight span the weight space since $R_7$ is
generated in degree one, and there are at most six such products in
each case. It follows that $r,q,u$ are prime.
The ten initial variables have distinct degree-and-weight vectors,
so no height-one prime contains two of them. The first mutants lie
in $R_7$ by their polynomial formulas. Proposition~\ref{prop:newton-hartogs}
now identifies $R_7$ with the upper LP algebra over $S_{E_7}$. The Laurent
phenomenon gives $\mathcal A(\Sigma_{E_7}^\circ)\subseteq R_7$.
\end{proof}

\subsection{Infinite type}

\begin{proposition}\label{thm:e7-infinite}
The rank-ten Freudenthal seed \eqref{eq:e7-source-cluster} is of
infinite type.  More precisely, after mutating first at $h$ and then at
$g$, freezing the other eight mutable variables leaves a rank-two LP
pattern of exchange degrees $(1,4)$.
\end{proposition}
\begin{proof}
Write $H=h'$ and $G=g'$ for the two new variables, and set
\begin{align*}
K&=u+a_3cf+a_4df,\\
 \mathsf A&=(a_{16}d+a_{17}b)P+dq(a_{11}a_{16}+a_{15}b),\\
 \mathsf B&=b\bigl((a_{16}d+a_{17}b)u+dq(a_0f+a_1a_{14})\bigr),\\
 \mathsf C&=deq(a_0f+a_1a_{14}),\\
 \mathsf D&=a_{17}efq(a_3c+a_4d)
                 +du\bigl(f(a_1a_6+a_2e)+a_1q\bigr).
\end{align*}
The initial exchanges satisfy
\[ \left.F_h\right|_{r=0}=g\mathsf C+\mathsf D, \qquad F_r=gh\mathsf A+g\mathsf B+a_{17}bqK. \]
Since $\widehat F_h=F_h/(def)$, the first mutation gives
\[ F_r^{(h)}=g^2\mathsf A\mathsf C +g(\mathsf A\mathsf D+defH\mathsf B) +a_{17}bdefqHK. \]
In the resulting seed $\widehat F_g=F_g=K$. We substitute $g=K/G$,
multiply by $G^2$, and divide out the common factor $K$. This gives
the ordinary exchange polynomial
\begin{equation}
\label{eq:e7-ranktwo-quartic}
 \mathcal Q(d)=K\mathsf A\mathsf C
       +G(\mathsf A\mathsf D+defH\mathsf B)
       +a_{17}bdefqHG^2.
\end{equation}
There is no further factor of $K$ in \eqref{eq:e7-ranktwo-quartic}.
Indeed, at $u=-2$ with all other variables equal to $1$, we have $K=0$ and
$\mathcal Q=-57$.

Both mutations leave $F_d=r+a_{17}c$ unchanged.  In the final seed
the associated exchanges in these two directions are
\[ \widehat F_d=r+a_{17}c, \qquad \widehat F_r=\frac{\mathcal Q(d)}{befGq}. \]
All the factors $b,e,f,G,q$ become coefficient units when the eight
variables $H,b,c,e,f,G,q,u$ are frozen.  In particular the active
exchange degrees are unchanged.  From \eqref{eq:e7-ranktwo-quartic} we obtain
\begin{align*}
[d^4]\mathcal Q
   &=a_4a_{12}a_{16}e^2fq(a_0f+a_1a_{14})\ne0,\\
 [d^0]\mathcal Q
   &=a_3a_{17}^2bcefGq
       (a_6a_{11}f+a_7bf+a_9a_{14}e+a_{10}ef+a_{13}ce)\ne0.
\end{align*}
Hence the two degrees are exactly $(1,4)$.

The rank-two classification gives infinitely many denominator vectors
for the degree pair $(1,4)$ \cite[Theorem~6.4 and Corollary~6.5]{LP}.
Freezing commutes with mutation in the two remaining directions
\cite[Proposition 3.7]{LP}, so these vectors already distinguish
infinitely many cluster variables of the rank-ten pattern.
\end{proof}

\subsection{Comparison of the Freudenthal charts}
\label{supp:comparison}

We number the auxiliary variables as in \eqref{eq:e7-source-cluster}
and read mutation words from left to right, keeping the positions fixed.

\begin{proposition}
\label{prop:primary-chart-change}
The word $(4,9,8,10,4)$ gives the primary
seed of Theorem~\ref{thm:primary-freudenthal-lpa}, including its stated
global polynomial coordinates.  It fixes each frozen coordinate and
identifies both the generated and upper LP algebras.
\end{proposition}
\begin{proof}
Use $r^\circ,q^\circ,u^\circ$ for the auxiliary functions in
\eqref{eq:e7-webs} and $r,q,u$ for the primary ones in
Section~\ref{sec:primary-freudenthal-original}. Substitution in the five
successive exchange relations gives the replacements
\[ y_{10}\mapsto x_{17},\quad q^\circ\mapsto q,\quad r^\circ\mapsto r,\quad u^\circ\mapsto u,\quad x_{17}\mapsto x_{16}. \]
The final exchanges and their normalizing monomials are those of
Section~\ref{sec:primary-freudenthal-original}.

For a direct irreducibility check, in the given order the ten primary
exchange polynomials are linear in
$a_1,a_{11},a_4,a_0,a_1,a_1,a_4,a_2,a_0,a_2$, respectively. Each
leading coefficient is a monomial coprime to the constant term.
The LP normalizations are taken over $S_{E_7}$.

The five mutations fix $S_{E_7}$. The two seeds have the same mutation
class, hence the same generated and upper LP algebras.
\end{proof}

\section{Spinor mirror calculations}
\label{app:spinor-calculations}

We prove the recurrence and triangular-coordinate identities used
in Sections~\ref{sec:classical-mirror-seeds} and
\ref{dnint:global-completion-section}.  Throughout, $m=n-1$ and the
characters and the sets $\mathcal I_a$ are those of
\eqref{dnmirror:eq:chiB}--\eqref{dnmirror:eq:pairs}.

\subsection{Normalized cube recurrence}\label{dnmirror:sec:sweep}

We normalize each interval exchange by its first summand.  Extend the
character notation by
\[ \rho_{s,t}=\chi_{R_{st}}\quad(s\le t\le m-2),\qquad \rho_{s,s-1}=\chi_{B_{s-1}}\quad(s\le m-2),\qquad \rho_{m-1,m-2}=\chi_Q, \]
and set $\xi_s=\chi_{E_s}$ for $2\le s\le m-2$ and
$\xi_{m-1}=\chi_P$.  Introduce the monomials
\begin{equation}
\label{dnint:V-ribbons}
 V_{i,m-1}=\xi_i,\qquad
 V_{ij}=\rho_{i,j-1}\rho_{ij}V_{i+1,j+1}\quad(j\le m-2).
\end{equation}
An empty product equals one. Some of the index sets are empty when $n=4$.
If $A_{ij}$ is the first summand of the interval exchange $F_{ij}$, then
cancellation of monomials in the interval coordinates gives
\begin{equation}
\label{dnint:normalized-exchanges}
 \begin{split}
 N_{ii}:=F_{ii}/A_{ii}&=1+\rho_{i,i-1}+V_{ii},\\
 N_{ij}:=F_{ij}/A_{ij}&=1+\rho_{i,j-1}+V_{ij}
                         +\rho_{i,j-1}V_{i+1,j}\quad(i<j).
 \end{split}
\end{equation}
At the terminal positions, these specialize to
\[ N_{m-1,m-1}=1+\chi_P+\chi_Q,\qquad N_{i,m-1}=1+\rho_{i,m-2}+\xi_i+\rho_{i,m-2}\xi_{i+1}. \]
To prove \eqref{dnint:V-ribbons}, set
$D_{it}=\frac{X_{it}X_{i-1,t+1}}{X_{i-1,t}X_{i,t+1}}$.
Then $\rho_{it}=D_{it}/D_{i+1,t+1}$ and
$\xi_i=D_{i,m-2}D_{i,m-1}$, so the products telescope.  The same
cancellation, with $X_{i,i-1}=h$, applies when $i=j$ and gives the
four ratios in \eqref{dnint:normalized-exchanges}.

For $0\le a\le b\le c\le m$, set
$Z(a,b,c)=q_{[1,a]\cup[b+1,c]}$.
For $1\le a<b<c\le m$, the cube with common set
$[1,a-1]\cup[b+1,c-1]$ replaces $Z(a-1,b-1,c-1)$ by $Z(a,b,c)$.
Mutating in lexicographic order on the triples gives the
complementary-interval chart after $\binom m3$ mutations.

\begin{lemma}\label{dnmirror:lem:sweep}
For $1\le a<b<c\le m$, the least term of $Z(a,b,c)$ in the positive
$\chi$ chamber is
\begin{equation}
\label{dnmirror:eq:leadingZ}
 \operatorname{lead}Z(a,b,c)
 =L(a,b,c):=\frac{X_{1a}X_{b-a+1,c}}{X_{b-a+1,b}}.
\end{equation}
The quotient $P_{abc}=Z(a,b,c)/L(a,b,c)$ is a polynomial in the
$\chi$ characters, with constant term one and linear part
$\sum_{\rho\in\mathcal I_{(b-a+1,b)}}\chi_\rho$.
\end{lemma}
\begin{proof}
The third product in the cube recurrence gives the leading term in
\eqref{dnmirror:eq:leadingZ}.  The ratios of the other two leading
products are the nonconstant monomials $M_1,M_2$ in
\eqref{dnint:cube-normalized} below.  Induction therefore gives
$P_{abc}$ as a formal power series with constant term one.
The Laurent phenomenon gives an integral Laurent polynomial in the
interval coordinates \cite[Theorem~5.1]{LP}. By homogeneity and the
integral change of characters, $P_{abc}$ belongs to
$\mathbb Z[\chi^{\pm1}]$. Its power series expansion therefore
belongs to $\mathbb Z[\chi]$.
The axis calculation in Lemma~\ref{dnint:axis} gives the linear part.
\end{proof}

For the initial cases $a=0$, $a=b$, or $b=c$, we have $P_{abc}=1$.
Below, $\mathbf1_{\mathcal P}$ equals one when $\mathcal P$ holds
and zero otherwise.

\begin{lemma}\label{dnint:axis}
For every mirror position $\rho$ and every interval $t$,
\[ \left.N_t\right|_{\chi_\sigma=0\ (\sigma\ne\rho)} =1+\mathbf1_{t=a(\rho)}\chi_\rho. \]
Moreover $N_t$ has total degree at most one in the variables of its
set $\mathcal I_t$. For $1\le a<b<c\le m$,
\begin{equation}
\label{dnint:cube-axis}
 \left.P_{abc}\right|_{\chi_\sigma=0\ (\sigma\ne\rho)}
 =1+\mathbf1_{a(\rho)=(b-a+1,b)}\chi_\rho.
\end{equation}
\end{lemma}
\begin{proof}
The exchange assertions follow from \eqref{dnint:normalized-exchanges}.
If $j<m-1$, every nonconstant summand is divisible by the one assigned
character $\rho_{i,j-1}$, and contains it just once.  The remaining
factors in the two longer products have other indices. If $j=m-1$,
the formulas for $N_{i,m-1}$ give both assertions, including the
positions that share an exchange polynomial.

For the cube recurrence, let $d=b-a+1$ and $\ell=m-c$. Dividing by
the leading monomials gives
\begin{equation}
\label{dnint:cube-normalized}
\begin{aligned}
P_{abc}P_{a-1,b-1,c-1}
 &=M_1P_{a-1,b,c-1}P_{a,b-1,c}
   +M_2P_{a,b-1,c-1}P_{a-1,b,c}
 +P_{a-1,b-1,c}P_{a,b,c-1},
\end{aligned}
\end{equation}
where
$M_2=\prod_{t=b-1}^{c-2}\rho_{d,t}$
and
\[
M_1=\begin{cases}
 \xi_d\prod_{t=b-1}^{m-3}\rho_{d,t},&\ell=0,\\[2mm]
 \xi_{d+\ell}
 \left(\prod_{t=b-1}^{c-2}\rho_{d,t}\right)
 \left(\prod_{k=0}^{\ell-1}\rho_{d+k,c-1+k}\right)
 \left(\prod_{k=0}^{\ell-2}\rho_{d+k+1,c-1+k}\right),&\ell\ge1.
 \end{cases}
\]
Every product of length at least two in these formulas contains two
distinct characters. The horizontal indices differ, and a terminal
$\xi$ differs from each $\rho$.

We prove \eqref{dnint:cube-axis} by the lexicographic cube induction.
If $c>b+1$, both $M_1$ and $M_2$ vanish on each axis. The factors
$P_{a-1,b-1,c-1}$ and $P_{a-1,b-1,c}$ are either both degenerate or
both indexed by the interval $(d,b-1)$ in \eqref{dnint:cube-axis}.
Their restrictions cancel, leaving the restriction of $P_{a,b,c-1}$
for the interval $(d,b)$.
If $c=b+1<m$, only $M_2=\rho_{d,b-1}$ can survive on a single axis.
On its own axis all four accompanying factors have restriction one,
and the restriction is $1+\rho_{d,b-1}$. On every other axis the
same two factors cancel. If $c=b+1=m$, the only monomials that can
survive are the two distinct characters
$\xi_d$ and $\rho_{d,m-2}$.  Each contributes one on its own assigned
axis and zero on the other. This proves the formula also for the two
positions at the last interval.
\end{proof}

For $t=(u,v)\in\mathcal M$, write
$\psi_t=q_{[m]\setminus[v-u+2,v]}=X^{h_t}P_t(\chi)$.
Its leading term is $X_{1,v-u+1}X_{u,m}/X_{uv}$; hence
$h_t^{\rm mut}=-e_t$. Lemma~\ref{dnint:axis} applies to $P_t$.

The full adjacent support is determined by the following
tropical identity.

\begin{lemma}\label{dnint:indicator}\label{dnmirror:lem:defect}
For $1\le a<b<c\le m$ and every $s\in\mathcal M$,
\[ -\min_{\alpha\in\Supp P_{abc}} \langle\alpha,\mu_s\rangle =\mathbf1_{s=(b-a+1,b)}. \]
In particular the defect of $\psi_t$ at $\mu_s$ is $\mathbf1_{t=s}$.
\end{lemma}
\begin{proof}
We use induction in the normalized recurrence.  A character $\rho_{u,v-1}$ has value
\[ -\mathbf1_{s=(u,v)}+\mathbf1_{s=(u+1,v)} +\mathbf1_{s=(u-1,v-1)}+\mathbf1_{s=(u,v+1)} \]
at $\mu_s$, with inadmissible intervals omitted.  A terminal character
$\xi_u$ has value
$-\mathbf1_{s=(u,m-1)}+\mathbf1_{s=(u-1,m-2)}$.
As above, let $d=b-a+1$. Write $T=\mathbf1_{s=(d,b)}$, $O=\mathbf1_{s=(d,b-1)}$,
$A=\mathbf1_{s=(d+1,b)}$, $B=\mathbf1_{s=(d-1,b-1)}$, and
$\varepsilon=\mathbf1_{c>b+1}$.  If $\lambda_i$ is the value of $M_i$,
the three terms on the right of \eqref{dnint:cube-normalized} have values
\[ \lambda_1-\varepsilon A-B,\qquad \lambda_2-A-B,\qquad -O-\varepsilon T. \]
Summing the values of the factors of $M_2$ gives
\[ \lambda_2-A-B=-T+\mathbf1_{s=(d,c)} +\sum_{v=b+1}^{c-1}\mathbf1_{s=(d+1,v)} +\sum_{v=b}^{c-2}\mathbf1_{s=(d-1,v)}. \]
In the product for $M_1$, the negative contribution of each factor
after the first is cancelled by a positive contribution from the
preceding factor. The first factor also contributes positively at
$(d-1,b-1)$ and, when $\varepsilon=1$, at $(d+1,b)$. If $M_1$ has
only one factor, $\varepsilon=0$. Consequently
$\lambda_1\ge-T+B+\varepsilon A$.
If $\varepsilon=1$, the third term has value $-O-T$ and the others
are no smaller. If $\varepsilon=0$, the minimum of the second and third
values is $-O-T$, since $O$ and $T$ cannot both be one. Subtracting
the value $-O$ of $P_{a-1,b-1,c-1}$ gives $-T$. The cube recurrence
is subtraction-free, so its tropicalization computes the Newton minimum.
\end{proof}

\subsection{The adjacent supports}
\label{dnmirror:sec:reconstruction}

The least monomial of $\psi_t$ has mutable exponent $-e_t$.
The slope inequality therefore gives the bound
$0\le d_t\le\delta_{\psi_t}(\eta)$ for a correction to $\eta$;
see \eqref{dnint:slope}--\eqref{dnint:finite-box} below.
Lemma~\ref{dnint:indicator} gives
$\delta_{\psi_t}(\mu_s)=\mathbf1_{t=s}$.

\begin{lemma}\label{dnmirror:thm:two}
For $\eta=\mu_a$, the corrections satisfying \eqref{dnint:slope} for
every $f\in\mathcal O(U_n)$ are $0$ and $e_a$. The corresponding
exponents are $\mu_a$ and $\mu_a+c_a$. Assigning coefficient one
to both gives
\[ z^{\mu_a}(1+z^{c_a})=\frac{\mathcal E_a}{\prod_{\rho\in\cI_a}Z_\rho}. \]
\end{lemma}
\begin{proof}
The complementary coordinates and Lemma~\ref{dnint:indicator} restrict the bounds \eqref{dnint:finite-box} to $\{0,e_a\}$. The zero correction always satisfies the inequalities.

To see that $e_a$ satisfies the inequality for every $f$, consider
the least exponent $h_f$. For $(h_f)_a\ge0$, the assertion follows
from $\delta_f\ge0$. If $(h_f)_a=-k<0$, Laurent regularity in the
adjacent chart implies that $F_a^k$ divides the coefficient of
$X_a^{-k}$ in $f$. Let $A_a$ be the least monomial of $F_a$ and
let $\gamma_\rho$ be the exponent vector of $\chi_\rho$ in the
interval coordinates. For $\rho\in\cI_a$, the monomial
$A_a\chi_\rho$ occurs in $F_a$ by
\eqref{dnmirror:eq:chiB}--\eqref{dnmirror:eq:chiPQ}.
Newton polytopes add under multiplication. Thus the Newton polytope
of the terms with $X_a$-exponent $-k$ contains
$h_f+k\gamma_\rho$. In the dual coordinates
$\langle\gamma_\rho,\mu_a\rangle=-1$, so
$\delta_f(\mu_a)\ge k=-(h_f)_a$.
Thus $e_a$ satisfies every regular-function inequality. Finally \eqref{dnmirror:eq:mu} gives the stated Laurent polynomial.
\end{proof}

\subsection{Finite expansions and primitive contacts}

The initial and adjacent tori cover the codimension-one points of $U_n$:
its initial coordinates are nonassociate primes, and the localized chart
at $a$ is $X_aw_a=F_a$. Each centre $F_a=0$ is smooth on the torus of
the other coordinates, since a corner coordinate occurs linearly with a monomial coefficient.
The punctured spinor cone is smooth, and boundary inversion removes its
vertex.  The initial logarithmic volume form extends across every
rank-one chart, since the exchange replaces its wedge by its negative.
It is therefore a nowhere vanishing form on $U_n$.  These facts verify
the smooth affine log Calabi--Yau hypotheses for the intrinsic algebra.

Along the ray for $X_a$, the common chart is the blowup of the ideal
$(X_a,F_a)$ with the strict transform of the toric boundary removed.
The charts contain the generic points of all divisors in $U_n$.
Skeletal curves avoid their codimension-two complement
\cite[Lemma~8.21]{KY}. Thus every unmarked
toric contact is over one of these centres and has direction
$c_a$, with positive integral multiplicity.  In particular all realized
cylinder bends lie in
\[ \Pi=C_{\rm mut}\N^{r_0},\qquad r_0=\binom{n-2}{2}. \]
The columns are independent and span a saturated sublattice, so $\Pi$ is a free pointed
toric monoid.  This verifies \cite[Assumption~20.27]{KY} for the given
blowup model, including its nonbinomial centres.

For a regular function $f$ with unique minimizing exponent $h_f$
in the positive $\chi$ chamber, the principal-divisor slope formula
\cite[Lemma~15.3 and Theorem~15.7]{KY} gives, for a correction $d$ to an
incoming label $\eta$,
\begin{equation}
\label{dnint:slope}
 h_f^{\rm mut}d\ge-\delta_f(\eta),\qquad
 \delta_f(\eta)=\langle h_fC^{-1},\eta\rangle
       -\min_{u\in\Supp f}\langle uC^{-1},\eta\rangle.
\end{equation}
The least mutable exponent of $\psi_t$ is $-e_t$, so the product of the
complementary functions has a minimizing vertex negative in every mutable
coordinate. Applying the inequality to each $\psi_t$ gives
\begin{equation}
\label{dnint:finite-box}
 0\le d_t\le\delta_{\psi_t}(\eta)\qquad(t\in\mathcal M).
\end{equation}
The same slope formula excludes a nonconstant attached tropical branch rooted in
this chamber.  Such a branch comes from an unmarked analytic disk with
one boundary point and image in $U_n$.  If its vector directed from the
root into the disk is $C_{\rm mut}d$, a regular function has nonnegative
slope there: the slope is its number of zeros in the disk.  Applying
the complementary functions gives $-d_t\ge0$ for every $t$.  Hence
$d=0$. A disk with no contacts maps to the torus and has constant
tropicalization.

The free contact monoid and \eqref{dnint:finite-box}, together with
Lemma~\ref{lem:finite-curve-classes}, give finitely many terms and curve
classes before specialization to $q^\beta=1$.
The constant-term trace and the Laurent realization
\cite[Lemma~A.4 and Proposition~A.5]{ThetaBases} therefore give the
injective algebra map
\[ \Phi_n:\mathscr M_n\hookrightarrow \mathscr S_n[Z_\rho^{\pm1}], \qquad M_n=\Phi_n(\mathscr M_n). \]
The zero-contact term is monic. For nonnegative mutable labels the
only possible correction is zero. Thus the initial variables, the
coefficient characters, and their inverses in the coefficient torus
are straight theta functions in $M_n$.

\subsection{All primitive facet walls and the adjacent variables}

\begin{proposition}\label{dnint:facet-wall}
At a generic point of the positive-chamber facet
$\operatorname{val}(\chi_\rho)=0$, the intrinsic wall function is
$1+z^{c_{a(\rho)}}$.  Moreover $\Theta_{\mu_a}=Y_a$ for every
$a\in\mathcal M$.
\end{proposition}
\begin{proof}
Take a sufficiently small transverse primitive crossing with incoming
direction $-e_\rho$.  The axis restriction in Lemma~\ref{dnint:axis}
is the entire local face polynomial of each normalized complementary
function.  Its gradient changes by one precisely for $t=a(\rho)$.
The slope formula for the infinitesimal cylinder consequently gives
$0\le d_t\le\mathbf1_{t=a(\rho)}$.
Thus only the zero-contact configuration and one simple contact at
$a=a(\rho)$ can occur.  Tangency is automatic because $(c_a)_\rho=0$.

We count the single-contact cylinders directly. Normalize the smooth
three-marked domain at $0,\infty,1$ and write the torus evaluation as
$c=(c_\sigma)$.  With contact parameter $\tau$, its character map is
\begin{equation}
\label{dnint:one-contact-map}
 \chi_\sigma(w)=c_\sigma w^{-\delta_{\sigma\rho}}
             \left(\frac{w-\tau}{1-\tau}\right)^{(c_a)_\sigma}.
\end{equation}
In the full character basis the same formula also determines the
coordinates of the split torus factor.
Every exponent of $N_a$ pairs to zero with $c_a$, since the interval exchange is independent of $X_a$.  The contact factors therefore cancel
in the centre equation.  By \eqref{dnint:normalized-exchanges},
$N_a=A(\chi_{\ne\rho})+\chi_\rho B(\chi_{\ne\rho})$ with
$A(0)=B(0)=1$, and the incidence equation is
\[ A(c_{\ne\rho})\tau+c_\rho B(c_{\ne\rho})=0. \]
Give $c_\rho$ valuation $\delta>0$ sufficiently small relative to the
generic positive valuations of the other $\chi$ coordinates.  The
unique solution has valuation $\delta$, and the derivative is a unit.
Applying $C^{-1}$ to \eqref{dnint:one-contact-map}, any interval
coordinate has the form
\[ X_s(w)=X_s(c)w^{-(C^{-1}e_\rho)_s} \left(\frac{w-\tau}{1-\tau}\right)^{\delta_{sa}}. \]
Thus only $X_a$ vanishes at the unmarked contact, and it has a simple
zero.  Moreover $N_a(w)=A+c_\rho B/w$ has a simple zero there.
Consequently $F_a/X_a$ is nonzero at the contact, and the map extends
through the rank-one chart.

On the annulus $0<\operatorname{val}(w)<2\delta$, the principal spine has its only
bend at $\operatorname{val}(w)=\delta$. We can choose the tangential
coordinates of $c$ so that this bend is at the prescribed generic
point of the facet \cite[Definition~20.2]{KY}. Both exterior tails
map to the torus away from their marked ends. The valuations of the
leading coefficients at the two essential ends are $\operatorname{val}(c)$ and
$\operatorname{val}(c)+\delta c_a$.  All their $\chi$ entries are
positive after shrinking $\delta$, because $(c_a)_\rho=0$.
If a terminal ray bears another blowup centre, its normalized
equation has residue one there. Thus both marked ends lie in open essential toric
strata.  Start with the partial toric fan consisting of the mutable-coordinate
and terminal rays, and perform the specified centre blowups.  Choose
a smooth compactification preserving this partial model, in particular
the open strata over all these rays.  The simple incidence
solution makes evaluation generically \'etale. We may therefore pass
to a common resolution by \cite[Lemmas~3.6 and~3.9]{KY} while avoiding its fixed
codimension-two loci. Proposition~\ref{prop:contact-interpolation}
therefore identifies the simple incidence solution with a cylinder
of multiplicity one. The toric curve with no contacts also contributes
one, giving the wall function $1+z^{c_a}$.

Continuation across this wall, followed by the unimodular basis
change replacing $e_\rho$ by $\mu_a$, is the first LP mutation. The rational transform of
any finite initial theta polynomial has as its only nonmonomial
denominator a power of $1+z^{c_a}$. The continued theta series has
nonnegative coefficients, so Lemma~\ref{lem:positive-denominator}
gives a Laurent polynomial in the adjacent chart. Applying this at
every position and using the LP
starfish theorem \cite[Theorem~1.3]{Fei} gives
$M_n\subseteq\mathcal U_n^\vee$.

For $\eta=\mu_a$, Lemma~\ref{dnint:indicator} and
\eqref{dnint:finite-box} restrict the theta
support to $\{\mu_a,\mu_a+c_a\}$.  Hence
$\Theta_{\mu_a}=z^{\mu_a}(1+\lambda z^{c_a})$.  In any adjacent
position $\rho\in\mathcal I_a$ both terms have exponent $-1$ in
$Z_\rho$.  Laurent divisibility by $\mathcal E_a$ forces $\lambda=1$.
Thus $\Theta_{\mu_a}=Y_a$, including the cases where several variables
share an exchange polynomial.
\end{proof}

\subsection{Boundary theta functions}
\label{app:spinor-marked-recognition}

The functions $W_b$ are defined in
\eqref{eq:classical-prefix}--\eqref{eq:classical-suffix}.
\begin{proof}[Proof of the boundary identities in Proposition~\ref{dnint:local-comparison}]
The complementary coordinate $\psi_t$ and each frozen coordinate $b$
are distinct degree-one primes in the spinor coordinate ring. Hence
$\psi_t$ has order zero along $b=0$, and its least $b$-exponent in
the initial Laurent chart is zero. The leading
numerator of $\psi_{(u,v)}$ is
$X_{1,v-u+1}X_{u,m}$, so \eqref{dnint:finite-box} restricts the
corrections for $Ce_{1k}$ to zero-one choices on
\[ a_1=(2,k+1),\ a_2=(3,k+2),\ldots,\ a_\ell=(m-k,m-1). \]
For $Ce_{im}$ the corresponding chain is
\[ a_1=(i,m-1),\ a_2=(i,m-2),\ldots,\ a_\ell=(i,i). \]
The boxes for $h$ and $X_{1m}$ are zero.

Let $d_1,\ldots,d_\ell\in\{0,1\}$ be the allowed correction coefficients along either chain.  For
$j\ge2$ apply \eqref{dnint:slope} to the regular mutation partner
$F_{a_j}/X_{a_j}$.  Its least monomial is the first summand of $F_{a_j}$
divided by $X_{a_j}$.  On the chain its mutable gradient is exactly
$e_{a_{j-1}}-e_{a_j}$, and its frozen defect at $Ce_b$ is zero.
For a prefix chain this follows from the factor
$X_{u-1,v-1}/X_{uv}$; for a suffix chain it follows from
$X_{u,v+1}/X_{uv}$.  The singleton exchange has the same restrictions
at the marked end.  The other factors are off the chain.  Thus
$d_1\ge d_2\ge\cdots\ge d_\ell$. The only possible supports are
the successive prefixes in
\eqref{eq:classical-prefix}--\eqref{eq:classical-suffix}.

Write their unknown coefficients as $\lambda_0,\ldots,\lambda_\ell$,
with $\lambda_0=1$.  For the edge assigned to $a_j=(u,v)$ choose the
mirror position $\rho_{u,v-1}$: it is $R_{u,v-1}$ for $u<v$, $B_{u-1}$
for a nonterminal singleton, and $Q$ for the terminal singleton.
Exactly two prefix monomials have negative exponent at this position,
those indexed by $j-1$ and $j$. Both exponents are $-1$.
Their monomial ratio is $z^{c_{a_j}}$.  Adjacent Laurentness consequently
requires
$1+z^{c_{a_j}}$ to divide
$\lambda_{j-1}+\lambda_j z^{c_{a_j}}$ in the Laurent ring in the unchanged coordinates.
Since $c_{a_j}$ is primitive and nonzero, this is equivalent to
$\lambda_j=\lambda_{j-1}$. Since $\lambda_0=1$, all coefficients
equal one and $\Theta_{Ce_b}=W_b$ for every $b$.

Proposition~\ref{dnint:facet-wall} gives the remaining inclusions.
After inverting the initial coordinates, or $Y_a$ and the unchanged
coordinates in an adjacent seed, the image is the corresponding Laurent
ring. Hence these tori are open subsets of the intrinsic mirror.
\end{proof}

\subsection{Adjacent regularity of the boundary sums}
\label{app:spinor-boundary-regularity}

Index the monomials in each boundary chain from zero.
On a prefix chain \(W_{1k}\), the pairs of monomials with negative
exponent in \(B_a,E_a,R_{ab}\)
occur respectively when \(k=1,m-a,b-a+2\), at positions
\((a-1,a),(a-2,a-1),(a-2,a-1)\). The pair for \(P,Q\) occurs when
\(k=1\), at \((m-3,m-2)\). On a suffix chain \(W_{im}\), the pairs
for \(B_a,E_a,R_{ab}\) occur respectively when \(i=a+1,a,a\), at
\((m-a-2,m-a-1),(0,1),(m-b-2,m-b-1)\); the pair for \(P,Q\)
occurs when \(i=m-1\), at \((0,1)\). Empty indexed families are omitted.
All other monomials have nonnegative exponent in the variable in question.
In each pair, the ratio of the two monomials is $z^{c_a}$ for the
corresponding interval $a$. Their sum is therefore divisible by its
exchange binomial in the remaining variables. This gives Laurent
regularity in each adjacent chart and hence membership in the upper
LP algebra by \cite[Theorem~1.3]{Fei}. Distinctness
follows from the chain exponents, or equivalently from the monomial
coordinates below.

\subsection{Integral triangular coordinates and their flows}
\label{dnint:triangular-flows}

The vectors $v_{ab}$ and the characters $y_{ab},\mathfrak q$ are
those of \eqref{dnint:triangular-vectors}.

\begin{lemma}
\label{dnint:triangular-basis}
The characters $\mathfrak q$ and $y_{ab}$ form a basis of the character
lattice of the initial mirror torus.  Their boundary expressions are those of \eqref{dnint:arrow-markings}.
\end{lemma}
\begin{proof}
Since $C$ is unimodular, we may work in the initial lattice basis.
The inverse formulas are
\[ e_h=v_{11},\qquad e_{1m}=\mathbf1-v_{mm},\qquad e_{1j}=v_{j+1,m}-v_{jm}\quad(j<m). \]
For $2\le i\le j\le m$, define
\[ D(i,j)=v_{j-i+1,m+2-i}-v_{j-i+1,m+1-i}. \]
Directly subtracting the two sums in
\eqref{dnint:triangular-vectors} gives
$D(i,j)=\sum_{s=j}^{m}e_{is}$.  Consequently
\[ e_{im}=D(i,m),\qquad e_{ij}=D(i,j)-D(i,j+1)\quad(j<m). \]
Every initial basis vector has therefore been expressed integrally in
these $N$ vectors.  This proves unimodularity.

For a horizontal arrow, with $i=m+1-b$, the same subtraction gives
\[ v_{k+1,b}-v_{kb}=\sum_{r=1}^{i}e_{r,r+k-1} =e_{1k}+\sum_{t=1}^{m-b}e_{t+1,t+k}. \]
As $b$ decreases from $m$ to $k+1$, these are exactly the cumulative
exponents of the coordinates defining $W_{1k}$.  The vertical arrow with index $a$
has exponent
\[ v_{a,m+2-i}-v_{a,m+1-i} =\sum_{s=i+a-1}^{m}e_{is}. \]
As $a$ decreases from $m+1-i$ to $1$, these are exactly the cumulative
exponents defining $W_{im}$.  The other two boundary functions follow from
the first two inverse formulas.
\end{proof}

We call the arrow $y_{a+1,b}/y_{ab}$ \emph{horizontal} and
$y_{a,b+1}/y_{ab}$ \emph{vertical}. Give the initial variables
nonnegative real values $w_\rho$ and give every $\kappa_j$ value zero.
Set
\[ \lambda_{ab}=w(y_{ab}),\qquad T_{a,d}=\sum_{j=1}^{a}\lambda_{j,j+d} \quad(0\le d\le m-1,\ 1\le a\le m-d). \]
Let $\epsilon_{ab}$ denote the array supported at the single cell
$(a,b)$ with value one.

\begin{lemma}
\label{dnint:flow-columns}
When $w_\rho=1$ and all other weights are zero, the array
$(\lambda_{ab})$ is given by the formula for $\rho$ below.
\begin{equation}
\label{dnint:flow-table}
 \begin{array}{c|l}
 B_i&\epsilon_{1,m-i}-\epsilon_{2,m-i+1}\\
 R_{ij}&\epsilon_{j-i+2,m+1-i}-\epsilon_{j-i+3,m+2-i}\\
 E_i\ (a=m-i)&\epsilon_{a,a}+\epsilon_{a,a+1}
                          -\epsilon_{a+1,a+2}-\epsilon_{a+2,a+2}\\
 P&\epsilon_{11}+\epsilon_{12}-\epsilon_{23}-\epsilon_{33}\\
 Q&\epsilon_{12}-\epsilon_{23}.
\end{array}
\end{equation}
In particular,
\begin{equation}
\label{dnint:positive-partial-sums}
 T_{m-d,d}=0,\qquad T_{a,d}\ge0\quad(a<m-d).
\end{equation}
More precisely, set
\[
\begin{gathered}
p_1=w_P,\qquad q_1=w_Q,\qquad p_0=p_{m-1}=0,\\
p_a=w_{E_{m-a}},\qquad q_a=w_{R_{m-a,m-2}}
\quad(2\le a\le m-2).
\end{gathered}
\]
Then
\begin{align}
 T_{a,0}&=p_{a-1}+p_a&& (1\le a<m),\label{dnint:near-zero}\\
 T_{a,1}&=p_a+q_a&&(1\le a<m-1),\notag\\
 T_{a,d}&=
 \begin{cases}
  w_{B_{m-d-1}},&a=1,
\\
  w_{R_{m+1-a-d,m-d-1}},&a\ge2,
 \end{cases}
 &&(d\ge2,\ 1\le a<m-d).\label{dnint:far-flows}
\end{align}
The map $w\mapsto\lambda$ is injective.
\end{lemma}
\begin{proof}
Fix a cell $(a,b)$ and let $L=m+1-b$. Write
$A_r=\mathbf1_{r\le L}$ and $U_d=\mathbf1_{a\le d+1}$.
The coefficient of $e_{rs}$ in $v_{ab}$ is
$[v_{ab}:e_{rs}]=1-A_rU_{s-r}$.
This remains valid for an empty interval $X_{r,r-1}=h$, since
$U_{-1}=0$.  Pairing the exponent vector of $\chi_{R_{ij}}$ with this formula gives
\[ (A_{i+1}-A_i)U_{j-i} +(A_{i-1}-A_{i+1})U_{j-i+1} +(A_i-A_{i-1})U_{j-i+2}. \]
It equals $1$ exactly at
$(a,b)=(j-i+2,m+1-i)$, equals $-1$ exactly at
$(j-i+3,m+2-i)$, and is zero elsewhere.  The character $\chi_{B_i}$ gives
$(A_i-A_{i+2})U_0+(A_{i+1}-A_i)U_1$, giving its two
indicated cells.  With $a_0=m-i$, the character $\chi_{E_i}$ gives
\[ A_i\mathbf1_{a\in\{a_0,a_0+1\}} -A_{i-1}\mathbf1_{a\in\{a_0+1,a_0+2\}}. \]
The domain $a\le b$ restricts its nonzero cells to precisely the four
shown in \eqref{dnint:flow-table}.  Substituting $i=m-1$ in this last
calculation gives the exponent vector of $\chi_P$, using $X_{m-1,m-2}=h$.
Finally the character $\chi_Q$ gives
$-(\mathbf1_{L=m-2})U_1+
(\mathbf1_{L=m-2}+\mathbf1_{L=m-1})U_0$, which is
$\epsilon_{12}-\epsilon_{23}$.

Each contribution has zero sum on every diagonal. On diagonal zero
the contribution of $E_i$ is the sum of two successive differences
of consecutive cells, and on diagonal one it is one such difference.
The same description holds for $P$ at $a=1$. The contribution of $Q$
is supported on diagonal one. In every case the proper diagonal
partial sums are nonnegative, proving \eqref{dnint:positive-partial-sums}.

Taking the partial sums of these individual columns gives
\eqref{dnint:near-zero}--\eqref{dnint:far-flows}.  These equations also
recover $w$ from $\lambda$. The sums on diagonals $d\ge2$ give the
corresponding $B$ and $R$ weights. On the last two diagonals, the
recursion $p_a=T_{a,0}-p_{a-1}$ starts at $p_0=0$, and then
$q_a=T_{a,1}-p_a$.
\end{proof}

\section{Calculations for the Cayley-plane mirror}
\label{app:e6-calculations}

We describe the change of characters on the Cayley-plane torus, the affine charts, and
the contact counts used in Theorem~\ref{thm:e6-intrinsic}.

\subsection{The Cayley-plane transition}
\label{app:cayley-transition}
Starting with the ordered cluster $(x_1,x_2,x_3,x_4,y_3)$ of
\cite[Proposition~5.3]{DD}, the mutations $(3,2,5)$ give
$(x_1,x_7,z_3,x_4,t_1)$. The first exchange gives
$z_3=(y_3+a_3x_2+a_{10}x_4)/x_3$, and the next two give $x_7$ and
$t_1=x_1x_4x_7x_{10}-a_3a_6a_9a_{12}$.
The five exchange polynomials have $2,2,5,2,12$ terms, respectively,
and the cluster variables have degrees $1,1,1,1,4$. This chart is in
family $J$ of Daisey and Ducat, whose representative uses $z_2$
\cite[Table~3]{DD}.

\subsection{The Cayley-plane chart and Newton coordinates}
Let $\kappa=a_3a_6a_9a_{12}$. In the chart just constructed, consider
the following ten characters of the initial torus.
\begin{align*}
\sigma&=t_1/\kappa,&
 \mu&=x_1x_7/(a_3a_9),\\
 \nu&=x_1x_7/(a_6a_{12}),&
 \rho_1&=a_4x_1/(a_1a_9),\\
 \rho_2&=a_7x_1x_4/(a_1a_{12}a_9),&
 \rho_3&=a_{10}x_1x_7x_4/(a_1a_{12}a_3a_9),\\
 \rho_4&=a_2x_1z_3/(a_1a_{12}a_9),&
 \rho_5&=a_{11}x_1x_7z_3/(a_1a_{12}a_6a_9),\\
 \rho_6&=a_8x_1x_7x_4z_3/(a_1a_{12}a_3a_6a_9),&
 \rho_7&=a_5x_1^2x_7x_4z_3/(a_1a_{12}^2a_3a_6a_9).
\end{align*}
Their exponent vectors, followed by those of \(a_6,\ldots,a_{12}\),
form a unimodular basis of the seventeen-dimensional character lattice
of the Cayley-plane torus. The characters of the mirror torus
corresponding to the dual basis are
$(s,u,v,p_1,\ldots,p_7,\zeta_6,\ldots,\zeta_{12})$, in that order.

Choose the chamber in which all ten characters of the initial torus have positive
valuation. The normalized numerators of the regular functions
\(x_{10},z_2,y_3\), respectively, are
\[ N_x=1+\sigma,\qquad N_z=(1+\mu)(1+\nu)+\sigma,\qquad N_t=(1+\nu)(1+\rho_1+\rho_2+\rho_3)+\rho_4+\cdots+\rho_7. \]
Their leading mutable denominators are
\(x_1x_7x_4\), \(x_1x_7z_3\), and \(t_1\). Thus the product
$x_{10}z_2y_3$ has a minimizing vertex with mutable exponents
$(-2,-2,-1,-1,-1)$ in the order $x_1,x_7,z_3,x_4,t_1$.
For a label $m=(m_\sigma,m_\mu,m_\nu,m_{\rho_1},\ldots,m_{\rho_7})$,
we write a correction in the five mutable directions as
$b=(b_1,b_7,b_z,b_4,b_t)\in\N^5$. Regularity gives
\begin{equation}\label{eq:e6-three-bounds}
 b_1+b_7+b_4\le A(m),\qquad b_1+b_7+b_z\le B(m),\qquad b_t\le C(m).
\end{equation}
Here
\begin{align*}
A(m)&=\max(0,-m_\sigma),\\
 B(m)&=\max(0,-m_\mu,-m_\nu,-m_\mu-m_\nu,-m_\sigma),\\
 C(m)&=\max\bigl(0,-m_\nu,\{-m_{\rho_i}\}_{i=1}^7,
                       \{-m_\nu-m_{\rho_i}\}_{i=1}^3\bigr).
\end{align*}
These are the tropical defects of $x_{10},z_2,y_3$. Pairing their
least mutable exponents with $b$ gives the left sides of
\eqref{eq:e6-three-bounds} after a change of sign.
The number of possible corrections is at most
\[ (C+1)\sum_{j=0}^{\min(A,B)}(j+1)(A-j+1)(B-j+1) \]
since there are $j+1$ choices for $(b_1,b_7)$ with
$b_1+b_7=j$, followed by independent choices for $b_4,b_z,b_t$.
The intrinsic support bound follows from the model for contacts with the mutable-coordinate divisors
and the slope inequality proved below.

\subsection{Affine charts and prime divisors}
\label{app:e6-affine-proof}

Let $Y_6=\Spec\mathscr B_6$, with $\mathscr B_6$ as in
\eqref{e6mirror:eq:Y}. Write $D(a)$ for the open set where $a$
is invertible.

\subsubsection{The open set where $s$ is invertible}
Let
\[ Z=\Spec\frac{\C[p_1,\ldots,p_7,k,u,\ubar,v,\vbar]} {(u\ubar-1-Q,\ v\vbar-1-\Pi k)}. \]
The two equations involve disjoint sets of variables, so $Z$ is a product of two smooth fivefolds of the form
$ab=1+c_1c_2c_3c_4$.
At a singular point one would have $a=b=0$ and hence all $c_i\ne0$.
But then the partial derivatives with respect to the $c_i$ are
nonzero. The defining polynomial is primitive and linear in $a$,
so the hypersurface is also integral.

The last two equations of \eqref{e6mirror:eq:Y} are the linear system
\[
\begin{pmatrix}u&-Tv\\p_4\vbar&-\ubar\end{pmatrix}
\begin{pmatrix}f\\g\end{pmatrix}
=\begin{pmatrix}-(1+R)\\p_3(1+H)\end{pmatrix}.
\]
Its determinant is $s$. Therefore
$Y_6|_{s\ne0}\simeq Z|_{s\ne0}$,
and Cramer's rule yields
\[ sf=(1+R)\ubar+vL(1+H),\qquad sg=p_4(1+R)\vbar+p_3u(1+H). \]
These imply \eqref{e6mirror:eq:neighbors}--\eqref{e6mirror:eq:g} on the initial torus.

\subsubsection{The open set where $Pk$ is invertible}
Here all $p_i$ and $k$ are units. Let $J=\Pi k$ and $\widetilde g=Tg$. The eight characters
$(Q,J,R,H,L,p_5,p_6,k)$
are a unimodular basis of the torus with coordinates $(p_1,\ldots,p_7,k)$. The exponent matrix is
\[
\begin{pmatrix}
0&0&0&1&1&1&1&0\\
1&1&1&0&0&0&0&1\\
0&1&1&0&0&1&1&0\\
1&1&0&1&0&0&1&0\\
0&0&1&0&1&1&1&0\\
0&0&0&0&1&0&0&0\\
0&0&0&0&0&1&0&0\\
0&0&0&0&0&0&0&1
\end{pmatrix},\qquad\det=1.
\]
The inverse is
\begin{align*}
p_1&=HLp_6/(QR),&p_2&=Rp_5/L,\\
p_3&=QJ/(Hp_5p_6k),&p_4&=Q^2J/(HLp_5p_6k),&
p_7&=HLk/(QJ),
\end{align*}
with $p_5,p_6,k$ unchanged.

The defining equations eliminate four unit characters:
\begin{equation}
\label{e6mirror:eq:unitelim}
 \begin{aligned}
Q&=u\ubar-1,&J&=v\vbar-1,\\
R&=v\widetilde g-uf-1,&
H&=\frac{(u\ubar-1)\vbar f-\ubar\widetilde g-L}{L}.
\end{aligned}
\end{equation}
Thus this open is a localization of
$\C[u,\ubar,v,\vbar,f,\widetilde g,L^{\pm1},p_5^{\pm1},p_6^{\pm1},k^{\pm1}]$,
obtained by inverting the four numerators in \eqref{e6mirror:eq:unitelim}. It is smooth and integral of dimension ten.

Since $Pk-s=1$, these two open sets cover $Y_6$. Their intersection
meets the initial torus, so $Y_6$ is smooth and integral of dimension
ten. Its four defining equations have codimension four in affine
$14$-space and hence define a complete intersection.

\subsubsection{The coordinate divisors}

On $p_i=0$ one has $s=-1$. If $i\le3$, the equation
$v\vbar=1+\Pi k$ reduces to $v\vbar=1$. If $i\ge4$, the equation
$u\ubar=1+Q$ reduces to $u\ubar=1$. In either case the product
description of $Z$ shows that the quotient is a domain. Thus every
$p_i$ is prime.

On $u=0$, the chart $D(s)$ is an open subset of the integral
hypersurface in $Z$ defined by $u=0$. Indeed, $Q=-1$ and the other
fivefold factor remains integral. The chart $D(Pk)$ is a localization
of the ring in the preceding calculation with $u=0$. These two integral
open sets intersect, so $\mathscr B_6/(u)$ is a domain. Interchanging
the roles of the two factors gives the same conclusion for $v$.

Finally, $s=0$ implies $Pk=1$, so this entire divisor is in the second open. There its equation is
$(u\ubar-1)v\vbar-u\ubar=0$.
As a polynomial in $\vbar$, its leading coefficient $(u\ubar-1)v$
is coprime to its constant term $-u\ubar$. Hence it is irreducible,
and the localized quotient is a nonzero domain. Thus $s$ is prime as
well. The ten prime divisors just described are distinct.

\paragraph{The torus charts.}
All fourteen generators of \eqref{e6mirror:eq:Y} are cluster variables
for \eqref{e6mirror:eq:seed}. The variables $u,v,p_i$ are initial,
$k,\ubar,\vbar,f$ occur in adjacent clusters, and the mutations
$(u,v,s)$ give $g$. Also $s=Pk-1$.

By the Laurent phenomenon \cite[Theorem~5.1]{LP}, $\mathscr B_6$
embeds in the Laurent ring of every seed. Localizing at the product
of the variables of any initial or adjacent cluster gives its Laurent
ring. The corresponding torus is therefore open in $Y_6$.

At the prime divisor $s=0$, $f$ is nonzero at the generic point; at $u=0$ and $v=0$, the same holds for $\ubar$ and $\vbar$; and at each $p_i=0$, it holds for $k$. All other initial coordinates are units at the corresponding generic point. Hence these eleven tori meet every codimension-one point. Normality gives
\begin{equation}
\label{e6mirror:eq:intersection}
 \mathscr B_6=L_0\cap L_s\cap L_u\cap L_v\cap\bigcap_{i=1}^7L_{p_i}.
\end{equation}
Every generator of $\mathscr B_6$ is a cluster variable, and the
upper LP algebra lies in the intersection \eqref{e6mirror:eq:intersection}.
The Laurent phenomenon now identifies both LP algebras of the
coefficient-free seed with $\mathscr B_6$, proving
Proposition~\ref{e6mirror:thm:main}.

\paragraph{The volume form and units.}
The initial logarithmic form
\[ \omega=\frac{ds}{s}\wedge\frac{du}{u}\wedge\frac{dv}{v} \wedge\frac{dp_1}{p_1}\wedge\cdots\wedge\frac{dp_7}{p_7} \]
agrees up to sign with the analogous form on every adjacent LP torus: an LP exchange replaces one logarithmic differential by its negative plus a linear combination of the other differentials. Therefore $\omega$ has no zero or pole at any codimension-one point. Smoothness and extension of sections of a line bundle across codimension two make it a global nowhere-vanishing volume form.

By Proposition~\ref{thm:newton-ufd}, the upper algebra $\mathscr B_6$
is factorial with unit group $\mathbb C^\times$. After restoring the
seven coefficient characters its unit group is $\mathscr S_{E_6}^\times$.

\subsection{The torus factor and the contact directions}
\label{app:e6-intrinsic-details}

The initial torus of $U_{\mathrm C}$ has a factor
$H=(\mathbb G_m)^7$ that scales $a_6,\ldots,a_{12}$ independently
and fixes $\sigma,\mu,\nu,\rho_1,\ldots,\rho_7$. In the order
$(x_1,x_7,z_3,x_4,t_1)$, the following five vectors give the
orders of these ten invariant characters along the mutable coordinate divisors.
\begin{equation}
\label{eq:e6-contact-1}
 \begin{array}{c|rrrrrrrrrr}
 &\sigma&\mu&\nu&\rho_1&\rho_2&\rho_3&\rho_4&\rho_5&\rho_6&\rho_7\\\hline
n_1&0&1&1&1&1&1&1&1&1&2\\
n_7&0&1&1&0&0&1&0&1&1&1\\
n_z&0&0&0&0&0&0&1&1&1&1\\
n_4&0&0&0&0&1&1&0&0&1&1\\
n_t&1&0&0&0&0&0&0&0&0&0
\end{array}
\end{equation}
They are independent and generate a saturated sublattice.  All entries
are nonnegative.  The normalized centre equations in the corresponding
toric blowup charts are
\begin{equation}
\label{eq:e6-contact-2}
 \begin{array}{c|c}
 x_1,x_7,x_4&1+\sigma\\
 z_3&(1+\mu)(1+\nu)+\sigma\\
 t_1&(1+\nu)(1+\rho_1+\rho_2+\rho_3)+\rho_4+\rho_5+\rho_6+\rho_7.
\end{array}
\end{equation}
Thus three distinct toric boundary divisors carry the same centre
equation $N_x=1+\sigma$.

The normalized exchange numerators in \eqref{eq:e6-contact-2} are
$H$-invariant. Hence the variables in the initial and adjacent
clusters are $H$-eigenfunctions. The corresponding charts cover
$U_{\mathrm C}$ in codimension one. By normality, their Laurent
rings intersect in $\mathcal O(U_{\mathrm C})$, which is therefore
$\mathbb Z^7$-graded. The units
$a_6,\ldots,a_{12}$ have the seven standard basis degrees. Each
homogeneous element is consequently an invariant times a Laurent
monomial in these units. This gives
\[ U_{\mathrm C}\simeq X\times H,\qquad X=\Spec\mathcal O(U_{\mathrm C})^H. \]
We regard each eigenfunction as a function on $X$ after division by
the unique Laurent monomial in $a_6,\ldots,a_{12}$ of the same
$H$-degree. We use this convention for the mutable functions and for
$x_{10},z_2,y_3$. The divisor directions and centre equations in
\eqref{eq:e6-contact-1}--\eqref{eq:e6-contact-2} are unaffected by
division by these units.

\subsection{Contact interpolation on the Cayley-plane complement}

The Cayley-plane coordinate ring is factorial, and its five initial mutable functions
are pairwise nonassociate primes.  Its initial and adjacent LP charts
therefore cover codimension one.  On the open where the other coordinates are invertible, an associated exchange
$x_i x_i'=F_i/M_i$ becomes
$x_i w_i=F_i,\qquad w_i=M_i x_i'$.
This is the blowup of the ideal $(x_i,F_i)$ in the toric chart for the
ray $n_i$, with the strict transform of its toric boundary removed.
The derivatives of the three centre polynomials with respect to
$\sigma,\sigma,\rho_4$, respectively, are all one. These characters
are invertible on the corresponding ray orbits, and their exponents
annihilate the corresponding ray directions. Thus each centre is
smooth. Write $X^\circ$ for the union of the rank-one charts and the
initial torus in $X$. Its complement has codimension at least two.

The punctured Cayley-plane cone is smooth because it is the complement
of the zero section in the tautological line bundle. Inverting the boundary
coordinates removes its vertex. The product decomposition therefore
implies that $X$ is smooth. On its initial torus take the standard logarithmic
volume form.  In a smooth rank-one chart $x_iw_i=F_i$, choose $F_i$
as a local coordinate.  The identity
$(dx_i/x_i)\wedge dF_i=dx_i\wedge dw_i$ shows that this form extends without a zero or pole across the
generic point of each missing mutable-coordinate divisor.  The boundary complement is smooth,
and the rank-one charts cover codimension one, so the form extends
to a nowhere-vanishing form on $X$. In the unimodular character basis,
its wedge with $\bigwedge_{j=6}^{12}d\log a_j$ gives the volume form
on $U_{\mathrm C}$ up to sign. Together with the open torus
this gives the log Calabi--Yau and maximal-boundary hypotheses of
\cite[Section~2]{KY}.

Choose a compactification satisfying the hypotheses of \cite{KY}.
The common toric-blowup model can be enlarged by the toric rays of
this compactification.  Away from a fixed codimension-two subset it
agrees with $X^\circ$ and with the generic points of the essential
boundary divisors.  The counted maps lie in the smooth evaluation locus by
\cite[Lemmas 8.20--8.21]{KY}; generic avoidance then follows from
\cite[Lemma 3.9]{KY}.  We also exclude the intersections of distinct
coordinate divisors.  After the curve-class bound below, one generic
evaluation point suffices for all cases being counted.

To apply Proposition~\ref{prop:contact-interpolation}, consider the
end directions $m$ and $-m-\sum_i b_i n_i$. Substitution from
\eqref{eq:e6-contact-1} shows that, among the cases of
\eqref{eq:e6-contact-8} and the ten positive coordinate labels, an
end lies on a centre ray only for the two straight curves with
labels $\pm e_\sigma$. Add these finitely many end rays
to the partial toric fan.  The open toric divisors of the new rays
are disjoint from the blowup centres, so nonzero leading
angular coefficients suffice there.  In the two exceptions the
relevant centre polynomial $N_t$ has residue one. Hence these
marked ends also lie in the open essential stratum.

One can first complete this partial toric blowup without
altering its open ray divisors.  The incidence solutions then give
maps with the required boundary contacts in that compactification.
Their simple incidence Jacobians make evaluation generically
\'{e}tale.  The deformation calculation in
\cite[Lemma~3.6]{KY} gives the trivial logarithmic tangent pullback,
and the argument of \cite[Lemma~3.9]{KY} lets generic such curves
avoid every fixed codimension-two locus.  Apply this to the centres
of a common resolution with a compactification of $X$.
The resulting identification preserves the generic evaluation fibre
and the multiplicity of each solution. For arbitrary incoming labels
we use only the necessary slope inequalities.

\subsection{Finite expansions in the adjacent charts}

Let $\mathcal C_+$ be the chamber in which all ten character
valuations are positive.  For an incoming label $m$, the total
correction is $b_1n_1+b_7n_7+b_zn_z+b_4n_4+b_tn_t$ with $b_i\ge0$.
The three functions $x_{10},z_2,y_3$ give exactly the bounds
\eqref{eq:e6-three-bounds}, with $A,B,C$ defined in the preceding
Newton-coordinate calculation. These follow from the principal-divisor
slope formula for regular source functions.

These functions also exclude a nonconstant tropical branch attached in $\mathcal C_+$. Indeed, such a branch would give $b\ge0$, $b\ne0$,
and the outgoing slope of every regular function at its
root is nonnegative.  The three slopes in question are
$-b_1-b_7-b_4$, $-b_1-b_7-b_z$, and $-b_t$, which force $b=0$.

For each of the ten character coordinates, let $\mathcal C_i$ be
the chamber where that coordinate is negative and all others are
positive.  Each entire orthant lies in one chamber of the three
centre tropicalizations.  The unique minimizing terms of the last two
centres, and their slopes on $b$, give the following recession tests:
\[
\begin{array}{c|ccc}
\text{negative coordinate}
 &x_{10}\text{ slope}&z_2\text{ slope}&y_3\text{ slope}\\\hline
\sigma&-b_1-b_7-b_4+b_t&-b_1-b_7-b_z+b_t&-b_t\\
\mu&-b_1-b_7-b_4&-b_z&-b_t\\
\nu&-b_1-b_7-b_4&-b_z&b_1+b_7-b_t\\
\rho_i&-b_1-b_7-b_4&-b_1-b_7-b_z&
                                  \langle\rho_i,\sum b_jn_j\rangle-b_t.
\end{array}
\]
Nonnegativity of each triple, together with $b\ge0$, forces
$b=0$. Hence no nonconstant tropical branch is attached in these chambers, and they have
bounded correction polytopes for every incoming label.
The actual contact directions generate a free pointed correction
monoid, including the bends of infinitesimal cylinders.
Lemma~\ref{lem:finite-curve-classes} therefore bounds the contributing
classes.  The specialized local expansions are Laurent polynomials in all
eleven chambers.  The straight coefficient is one.

In $\mathcal C_i$, the theta labels $-e_i$ and $e_j$ for $j\ne i$
are straight. To see this, trace a contributing spine
backwards from its terminal point.  Every intermediate exponent is its
incoming label plus a nonnegative combination of \eqref{eq:e6-contact-1}.
For $j\ne i$ these exponents have nonnegative $j$-component.
Consequently those coordinates stay at least as large as their
strictly positive values at the marked ends.  The entire spine lies in
$\mathcal C_i$, $\mathcal C_+$, or their common facet.
Neither open chamber permits a bend.  Every possible facet bend
has zero $i$-component: on the $\sigma$ facet the $y_3$ slope forces
$b_t=0$; on the $\mu$ facet the $x_{10},y_3$ slopes leave only $b_z$;
on the $\nu$ facet the $x_{10}$ slope leaves only $b_z,b_t$;
on a $\rho_i$ facet the $x_{10},z_2$ slopes leave only $b_t$.
In each case the remaining directions have zero component normal
to that facet.  Thus the $i$-component of the spine direction is
unchanged.  It is $-1$ for $-e_i$, and zero for each unchanged coordinate
$e_j$, so the backwards spine cannot reach the facet from its
incoming end.  There is no bend anywhere.
The corresponding local expansions are therefore precisely
$z^{-e_i}$ and $z^{e_j}$.
At a generic point of the common facet there is only the one
integral hyperplane in question.  The wall-crossing automorphism
is therefore determined by its value on this one transverse
monomial, by \cite[Theorem~20.9 and Proposition~20.13]{KY}.

The expansions in the positive chamber are as follows.
\begin{equation}
\label{eq:e6-contact-8}
 \begin{array}{c|c|c}
\text{incoming label}&\Theta_m\text{ in }\mathcal C_+
 &\text{allowed contact types}\\\hline
-e_\sigma&E/s&
 \varnothing,1,7,z,4,\{4,z\}\\
-e_\mu&(1+Q)/u&\varnothing,z\\
-e_\nu&(1+s+Q)/v&\varnothing,z,t\\
-e_{\rho_i}&(1+s)/p_i&\varnothing,t .
\end{array}
\end{equation}
Every listed incidence scheme has length one.  The formula for $-e_\sigma$ follows
by placing an $x$-contact at $-\sigma$ and a $z$-contact at
$-\sigma/((1+\mu)(1+\nu))$; the mixed $\{4,z\}$ contacts are distinct
for generic evaluation. For a single contact in these cases, the
relevant centre polynomial is $A+B y$ in the transverse character
$y$, with $A$ and $B$ of residue one at the evaluation point. The
contact factor cancels from the centre equation, which reduces to
$Ar+B y(c)=0$ for the contact parameter $r$ and evaluation $c$.
This gives one simple root of valuation $\operatorname{val}(y(c))$.
For $-e_\nu$ the only additional possibility is
$\{z,t\}$.  With contact parameters $r,t$, subtraction of the two
centre equations factors as
\[ (r-t)\left[ (1+\mu)(1-t) \left(1+\frac{t(\rho_4+\cdots+\rho_7)} {(1+\rho_1+\rho_2+\rho_3)(1-r)}\right) +\sigma r\right]=0. \]
All evaluation coordinates have positive valuation.  Thus
$1+\rho_1+\rho_2+\rho_3$ and $1-r$ are units, while
$t(\rho_4+\cdots+\rho_7)/((1+\rho_1+\rho_2+\rho_3)(1-r))$
and $\sigma r$ have positive valuation.  The bracket consequently
has residue $1$.  Hence $r=t$, and the remaining centre equation
gives $r=t=-\nu$.  This collision is excluded.
This proves \eqref{eq:e6-contact-8}.

The resulting wall functions are
\[ E,\qquad 1+Q,\qquad 1+s+Q,\qquad 1+s \quad\text{(the last repeated seven times)}. \]
The common compactification and bounds \eqref{eq:e6-three-bounds}
give the marked Laurent realization by \cite[Proposition~A.5]{ThetaBases}.
Its adjacent expansions are related by these wall transformations.
The associated normalizers are monomials in the unchanged variables,
so these transformations give exactly the ten adjacent LP Laurent
rings. Their straight coordinates form unimodular monomial systems;
localizing the intrinsic algebra at them identifies the corresponding
open tori. By the intersection calculation \eqref{e6mirror:eq:intersection},
\begin{equation}
\label{eq:e6-contact-11}
 \Phi:A_{\mathrm{int}}(X)_1\hookrightarrow
 \mathscr B_6\subset
 \mathbb C[s^{\pm1},u^{\pm1},v^{\pm1},p_1^{\pm1},\ldots,p_7^{\pm1}].
\end{equation}

\subsection{Recognition of generators and markings by Laurent regularity}
\label{app:e6-recognition-short}

The map \eqref{eq:e6-contact-11} gives Laurent expansions in the
initial and ten adjacent charts. On a fixed finite support, the
slice divisibilities of \cite[Lemma~B.1]{ThetaBases} are linear
conditions on the coefficients. We apply them in the notation of
\S\ref{sec:e6-intrinsic-comparison}.

\paragraph{A finite refinement of the source bounds.}
Write a contact vector in the order
$\beta=(\beta_1,\beta_7,\beta_z,\beta_4,\beta_t)$.
We refine \eqref{eq:e6-three-bounds} using four further regular
coordinates $x_3,x_5,x_9,x_{11}$. For each coordinate the table
gives the negative mutable exponent of its least term, in the order
$(x_1,x_7,z_3,x_4,t_1)$, and its tropical defect at each of the
four incoming labels. We name the labels by the proposed functions
$g,W_3,W_9,W_{12}$, omitting their coefficient characters.
\[
\begin{array}{c|r|rrrr}
 &-h^{\mathrm{mut}}&\delta(g)&\delta(W_3)&\delta(W_9)&\delta(W_{12})\\\hline
 x_3&(1,1,1,0,1)&1&2&2&2\\
 x_5&(1,0,0,0,1)&1&1&1&2\\
 x_9&(2,1,1,1,1)&2&2&3&2\\
 x_{11}&(1,1,0,1,1)&2&1&2&2
\end{array}
\]
Substitution in the Cayley-plane quadrics gives the entries. By
homogeneity all exponents after this normalization lie in the
ten-dimensional character lattice of $X$.

Each of the four coordinates gives the inequality
$-h_{x_i}^{\mathrm{mut}}\beta\le\delta_{x_i}(m)$.
Together with the three coarse bounds, these inequalities give the
following possible numerator supports, with monomials identified with
their exponent vectors. The last column is the rank of the linear
system imposed by Laurent regularity in the adjacent charts.
\[
\begin{array}{c|l|r|r}
 \text{function}&\text{possible numerator monomials}&\text{size}&\text{rank}\\\hline
 f&\Supp E&6&5\\
 \bar u&1,Q&2&1\\
 \bar v&1,Q,s,sQ&4&3\\
 k&1,s&2&1\\
 g&\Supp E\ \cup\ \{s,sR\}&8&7\\
 W_3&\Supp E\ \cup\ \{s,sQ\}&8&7\\
 W_9&\Supp E\ \cup\ \{s,sR,sQ,sRQ,suvL\}&11&10\\
 W_{12}&\Supp E\ \cup\ \{s,sQ,sR,suvL,s^2\}&11&10
\end{array}
\]
The three initial bounds suffice for $f,\bar u,\bar v,k$. Adjacent
divisibility forces the coefficient of $sQ$ in the numerator of
$\bar v$ to vanish. The denominators of the eight functions, in order, are
\[ su,\quad u,\quad vQ,\quad P,\quad svT,\quad su p_3p_6p_7,\quad suP,\quad svp_2p_3p_4p_5p_6p_7^2. \]

\begin{proposition}\label{prop:e6-finite-recognition}
Each of these eight finite support spaces has a unique Laurent-regular
function with incoming coefficient one. These functions are
$f,\bar u,\bar v,k,g,W_3,W_9/\zeta_9,W_{12}/\zeta_{12}$, and hence
are the corresponding intrinsic theta expansions.
\end{proposition}
\begin{proof}
The table gives the ranks of the Laurent-divisibility systems.
In each case a minor of size one less than the support size has
determinant $\pm1$, and the proposed numerator is a nonzero kernel vector
with incoming coefficient one. It is therefore the unique normalized solution.
The exact matrices, minors and kernel vectors are in
\nolinkurl{anc/e6_recognition_certificates.json}.
For $W_{12}$, the coefficient of $s^{-1}$ is divisible by $E$,
fixing six coefficients. The numerator then has the form
$E+s(a_0+a_QQ+a_RR+a_LuvL)+a_2s^2$.
The $p_7^{-2}$ slice requires
$(1+s)^2\mid1+a_0s+a_2s^2$, hence $a_0=2$ and $a_2=1$.
The $v^{-1}$ and $p_2^{-1}$ slices then give
$a_Q=a_R=a_L=1$.

Each intrinsic expansion belongs to the indicated support space
and satisfies these divisibilities by \eqref{eq:e6-contact-11}.
The incoming coefficient one therefore identifies it uniquely.
\end{proof}

\section{Calculations for the Freudenthal mirror}
\label{app:primary-newton}

\subsection{Newton characters and support bounds}
\label{subsec:freudenthal-support-bounds}

In the Freudenthal seed of Theorem~\ref{thm:primary-freudenthal-lpa},
order the mutable variables as $(h,b,c,d,e,f,g,r,q,u)$ and the frozen
variables as $(a_0,\ldots,a_{17})$. In this order the twenty Newton
characters are as follows.
\[
\begin{array}{c|l@{\qquad}c|l}
i&\chi_i&i&\chi_i\\\hline
1&bda_4a_{17}/(qa_3a_{16})&11&hqa_5/(bdga_4)\\
2&hcra_{13}/(gua_{14})&12&fa_{10}/(ca_{13})\\
3&qa_{16}/(hba_{15})&13&bfa_7/(cea_{13})\\
4&fa_4/r&14&ra_3/(dga_4)\\
5&da_1a_6/(ea_3a_{16})&15&bdga_0/(qa_3a_{16})\\
6&fa_6a_{11}/(cea_{13})&16&bega_{15}/(fqa_5)\\
7&a_9a_{14}/(ca_{13})&17&dega_{12}/(fqa_5)\\
8&u/(hea_{12})&18&da_2/(a_3a_{16})\\
9&u/(hfa_8)&19&ga_8/(ca_5)\\
10&bega_{14}/(fqa_6)&20&fqa_5/(era_{13}).
\end{array}
\]
Let $C$ be the $28\times28$ matrix whose rows are the exponents of
$\chi_1,\ldots,\chi_{20},a_0,\ldots,a_7$ in the ordered seed.
Integer elimination gives $\det C=1$. The $56$ linear coordinates
have positive Laurent expansions with $6050$ terms in total. They
satisfy all $144$ cyclic translates of the defining quadrics.

Each of these coordinates and the mutation $f^\sharp=F_f/(hf)$ has
a unique term whose exponent is coordinatewise least in the new
basis. That term has coefficient one. After division by it, the
expansion is a polynomial in $\chi_1,\ldots,\chi_{20}$ with constant
term one. The Hermite normal form of the matrix of exponent
differences for the $56$ coordinates has nonzero part $I_{20}$ in
the $\chi_i$-coordinates. Thus these differences generate the full
lattice spanned by the $\chi_i$.

For each of the $57$ functions $\psi$, write
$N_\psi\subset\mathbb Z_{\ge0}^{20}$ for the support after this division. Let $H_\psi$ be
the vector of the first ten exponents of the least term in the
original seed. For the first twenty coordinates $m$ of a label
in the new basis, set
$\delta_\psi(m)=-\min_{a\in N_\psi}\langle a,m\rangle$.
A contact vector $\beta\in\mathbb Z_{\ge0}^{10}$ must satisfy
$H_\psi\beta\ge-\delta_\psi(m)$ for every $\psi$.
The product
$G=x_{15}^{\,2}x_2y_{14}x_5y_{11}x_{10}x_{13}x_0^{\,2}y_1^{\,3}$
has least term with original mutable exponent $(-1,\ldots,-1)$. Hence
$\sum_{j=1}^{10}\beta_j\le\delta_G(m)$. It suffices to test the
lattice points of this simplex against the $57$ inequalities.

At the $i$th facet of the positive chamber, define
\[ d_{\psi i}=\max\{a_i:a\in N_\psi,\ a_j=0\ (j\ne i)\}. \]
At a point in the relative interior of the facet, only the powers
on the $i$th axis minimize the weight. Their least and greatest
exponents are $0$ and $d_{\psi i}$, respectively. These exponents
give the minimizing terms on the two sides of a sufficiently short
transverse crossing. Applying the slope inequality on the two arms as in
the proof of \cite[Lemma~A.1]{ThetaBases} gives
$H_\psi\beta\ge-d_{\psi i}$, and tangency gives
$\sum_j C_{ij}\beta_j=0$. Summing the inequalities for the factors of
$G$, with their multiplicities, again bounds $\sum_j\beta_j$. The
table gives the unique nonzero vector satisfying these conditions at
each facet. Here $e_h,\ldots,e_u$ are the standard basis vectors in
the ten original mutable directions.
\[
\begin{array}{c|c@{\qquad}c|c}
i&\beta&i&\beta\\\hline
1,5,15,18&e_h+e_u&2&e_f\\
6,7,12,13,20&e_u&3&e_d\\
11,14&e_g+e_r+e_q&4&e_g\\
16,17,19&e_r&8&e_b+e_q\\
&&9&e_c\\
&&10&e_e+e_f+e_u.
\end{array}
\]
Applying $C$ to the two allowed exponents at each facet and clearing
the common Laurent monomial gives the support of the ordinary mirror
exchange. Proposition~\ref{prop:direct-facet-counts} gives both
coefficients.

For the boundary label $Ce_{a_j}$, the first twenty entries give the
exponent vector $m_j$ and the last eight give the coefficient character
$\epsilon_j$. Using all of $N_\psi$ in the inequalities for $m_j$
gives the following bounds and numbers of allowed exponents.
\[
\begin{array}{c|rrrrrrrrr}
j&0&1&2&3&4&5&6&7&8\\\hline
\delta_G(m_j)&0&0&0&3&3&2&3&0&2\\
\text{support size}&1&1&1&3&2&3&5&1&3\\[2pt]
j&9&10&11&12&13&14&15&16&17\\\hline
\delta_G(m_j)&0&0&0&2&1&3&6&2&0\\
\text{support size}&1&1&1&2&2&5&5&2&1.
\end{array}
\]
For a Laurent polynomial $P=\sum_k v_i^kP_k$ with one of these
support bounds, regularity in the $i$th adjacent chart is equivalent
to $E_i^{-k}\mid P_k$ for every $k<0$, by
\eqref{eq:newton-divisibility}. The divisibility is taken in the
Laurent ring of the unchanged coordinates, where the normalizing
monomial is a unit. We solve the resulting linear equations for the
boundary coefficients in \S\ref{app:direct-intrinsic-functions}.

\subsection{Intrinsic comparison in the primary chart}
\label{app:e7-direct}

Write $t_i=\chi_i$ and let $N$ be the submatrix of $C$ in its first
twenty rows and first ten columns. Its columns $n_v$, indexed by
the ten mutable variables in seed order, give the contact directions
of the corresponding coordinate divisors. The remaining eight rows
of $C$ vanish in these columns. Since $C$ is unimodular, the $n_v$
span a direct summand of $\mathbb Z^{20}$. The degree and weight
gradings make the normalized coordinate expansions independent of
$a_0,\ldots,a_7$. These eight invertible characters therefore give
a torus factor $U_{\mathrm F}=V_{\mathrm F}\times\mathbb G_m^8$, where $V_{\mathrm F}$
is the fibre over $(1,\ldots,1)$ of $(a_0,\ldots,a_7)$. We work on
$V_{\mathrm F}$ and recover the full mirror by the product formula
\cite[Lemma~3.7]{ThetaBases}.

\subsubsection{The initial intrinsic chart}

Dividing the ordinary exchange polynomial $F_v$ by its coordinatewise
least monomial in the characters $(t_1,\ldots,t_{20},a_0,\ldots,a_7)$
gives a polynomial $P_v(t)$ with positive coefficients and constant
term one. Every $\alpha\in\Supp P_v$ satisfies
$\langle\alpha,n_v\rangle=0$, since $F_v$ is independent of $v$.
Thus $P_v=0$ defines the blowup centre on the open orbit of the
toric divisor in direction $n_v$.
For instance,
\[ P_h=1+t_2t_3t_4t_5t_{10}t_{14}t_{16}t_{20},\qquad P_b=1+t_2t_4t_6t_8t_{10}t_{11}t_{17},\qquad P_g=1+t_4. \]
The ten polynomials $P_v$ are recorded in
\nolinkurl{anc/e7_calibration.json}.

Theorem~\ref{thm:primary-freudenthal-lpa} identifies the rank-one
charts along the ten coordinate divisors with the corresponding toric
blowup charts. The logarithmic Jacobian identity for LP mutation
identifies their volume forms up to sign. Each centre is smooth on
the open orbit because its equation is linear in an invertible
coordinate with monomial leading coefficient. These charts contain
the generic points of all ten divisors outside the initial torus.
We use a smooth compactification
as in \cite[Assumption~2.4]{KY}. After compatible refinements, it
agrees with the toric compactification near the generic points of
the essential boundary strata \cite[Lemmas~2.2 and~2.6(2)]{KY}.

For a fixed incoming label, the slope inequality for $G$ bounds the
contact vectors by the simplex of \S\ref{subsec:freudenthal-support-bounds}.
It also excludes a nonconstant branch rooted in the positive chamber.
The contact vector of such a branch would satisfy
$-\sum_v\beta_v\ge0$, forcing $\beta=0$. A branch without contacts is
toric and constant. Every bend is a nonnegative integral combination
of the independent $n_v$, so Lemma~\ref{lem:finite-curve-classes}
gives finiteness of the contributing numerical curve classes before
specialization.

The Laurent realization \cite[Proposition~A.5]{ThetaBases} now gives finite theta expansions
with distinct monic least terms and an injective algebra map
\[ \Phi:A_{\mathrm{int}}(V_{\mathrm F})_1\hookrightarrow \mathbb C[v_1^{\pm1},\ldots,v_{20}^{\pm1}]. \]
If a label has nonnegative coordinates, all the $\delta_\psi$ vanish.
Its theta function is therefore the corresponding monomial. Inverting the $v_i$
therefore gives the initial torus of the intrinsic spectrum.

\subsubsection{Contact counts at the twenty facets}
\label{app:direct-contact-counts}

Write $\beta^{(i)}$ for the unique nonzero contact vector allowed at
facet $i$ by \S\ref{subsec:freudenthal-support-bounds}. Its entries
are zero or one. Twelve facets require one contact, five require two,
and three require three.

Fix $i$ and write $\beta=\beta^{(i)}$ and $\Delta=N\beta$.
Tangency gives $\Delta_i=0$. Let $e_i$ be the $i$th standard basis
vector in the Newton coordinates.
Choose a point $x$ on the facet whose nineteen positive coordinates
are linearly independent over $\mathbb Q$. Work over a complete
algebraically closed valued extension of the trivially valued field
$\mathbb C$ whose valuation $\nu$ takes the required real values. Choose
$\delta>0$ rationally independent of the positive coordinates of $x$,
and set $\omega=x+\delta(e_i-\Delta)$. The unmarked ends of the tropical curve
have directions $n_v$ with multiplicities $\beta_v$. The
\emph{twigs} are the branches outside the subtree spanned by the
marked points. Their total degree is bounded by the sum of the norms
of these unmarked directions, counted with multiplicity
\cite[Definitions~4.11--4.12 and~4.22]{KY}. This bound is independent
of $\delta$. With the two marked directions fixed, only finitely many
extended curve classes can occur
\cite[Proposition~4.24 and Lemma~4.30(2)]{KY}. The classes of the
local cylinders are also finite for this displacement
\cite[Lemma~20.29]{KY}. Thus we may choose one $\delta$ small enough
that $\omega_j>100\delta$ for $j\ne i$ and the spine meets the relevant
walls only at $x$ \cite[Definition~20.2]{KY}. Let $c=(c_j)$ be a
geometric evaluation point with $\nu(c_j)=\omega_j$. These weights
are rationally independent and $\omega_i=\delta$.

For a counted cylinder, generic evaluation gives a smooth three-marked
domain and transverse contacts in the rank-one charts
\cite[Lemmas~8.20--8.21]{KY}. Place the ends at $0,\infty$ and the
evaluation marking at $1$, and write $r_v$ for the parameter of the
contact of type $v$. By Proposition~\ref{prop:contact-interpolation},
\begin{equation}
\label{eq:primary-contact-map}
 t_j(z)=c_jz^{-\delta_{ij}}
       \prod_{v:\,\beta_v=1}
       \left(\frac{z-r_v}{1-r_v}\right)^{(n_v)_j},
\end{equation}
where $\delta_{ij}$ is the Kronecker delta. To evaluate the centre
equation $P_v(t(r_v))=0$, first cancel the factor belonging to $r_v$.
It has exponent zero in every character of $P_v$. On the main annulus
write $\lambda=\nu(z)$ and
take the cuts at $0$ and $2\delta$. Since the columns $n_v$ are
independent, a linear functional takes value one on each of them.
Proposition~\ref{prop:contact-interpolation}
therefore excludes contacts on the contracted leg towards $1$ and
on either toric tail, including its attachment point. Hence
$0<\nu(r_v)<2\delta$ and $\nu(1-r_v)=0$ for every $v$.
At the Gauss point of parameter $\lambda$, \eqref{eq:primary-contact-map}
has tropicalization
\[ \omega-\lambda e_i+\sum_{v:\,\beta_v=1}\min\{\lambda,\nu(r_v)\}\,n_v. \]
As $\lambda$ passes a contact value, the slope changes by the negative
sum of the columns at that value. Independence makes each such change
nonzero. The prescribed spine bends only at $\lambda=\delta$, so every
contact parameter of a counted cylinder has valuation $\delta$.

Conversely, consider a solution of the centre equations with distinct
contacts of valuation $\delta$. The preceding formula gives the
prescribed bend at $\omega-\delta e_i+\delta\Delta=x$ and the two prescribed
slopes. All characters in \eqref{eq:primary-contact-map} are invertible
away from the contacts and the two ends, so both punctured tails lie
in the torus. At each $r_v$ the corresponding mutable coordinate has
a simple zero and the other source coordinates are units. The centre
equation makes the rank-one chart coordinate $F_v/x_v$ regular there,
where $x_v$ denotes the mutable coordinate at that ray.

Choose compatible toric and toroidal refinements
\cite[Lemmas~2.2 and~2.6]{KY} containing the rays generated by
$-e_i$ and $e_i-\Delta$. Both vectors are primitive since $\Delta_i=0$.
At zero and infinity the valuation
vectors of the leading coefficients in \eqref{eq:primary-contact-map}
are $\omega+\delta\Delta$ and $\omega$, respectively. The first is
$(I+\Delta e_i^{\mathsf T})\omega$, and this integral matrix has determinant
one. Thus distinct characters on either end orbit have distinct
valuations at the marked point. Every nonzero Laurent polynomial on that
orbit over $\mathbb C$ has a unique term of least value there. The
marked point consequently lies in every dense open subset of the
orbit defined over $\mathbb C$, including the open set where the
toric and chosen compactifications agree \cite[Lemma~2.6(2)]{KY}.

The extensions at the contacts and the ends give a stable map to the
chosen compactification. Its boundary pullback consists of $0$ and
$\infty$, each with multiplicity one by primitivity. Its
evaluation lies over the monomial point of weight $\omega$. Hence the map
is skeletal, its spine is the one computed above, and evaluation is
\'etale there \cite[Lemmas~8.20--8.22]{KY}.
Proposition~\ref{prop:contact-interpolation} identifies the resulting
incidence scheme with the geometric fibre for this spine and its toric tails.
The three marked points fix the parametrization, and each contact
type occurs only once. Each reduced solution therefore contributes one.

\begin{lemma}\label{lem:e7-single-calibration}
At each of the twelve facets with $\beta^{(i)}=e_v$, the cylinder
count for that contact vector is one.
\end{lemma}
\begin{proof}
For each such $(i,v)$, the only terms of $P_v$ supported on the
$t_i$-axis are $1$ and $t_i$, by the normalized exchanges in
\nolinkurl{anc/e7_calibration.json}.
Let $r$ be the contact parameter. Since every exponent of $P_v$ pairs
to zero with $n_v$, the contact factor in \eqref{eq:primary-contact-map}
cancels from the centre equation, leaving
\[ P_v(c_1,\ldots,c_{i-1},c_i/r,c_{i+1},\ldots,c_{20})=0. \]
The prescribed spine requires $\nu(r)=\delta$. Write $r=c_iR$, with
$R$ a unit in the valuation ring. Each term involving a $c_j$ for $j\ne i$ has positive
valuation. The equation therefore reduces to $1+R^{-1}=0$ in the
residue field. Its only root is $-1$, which is simple. After
multiplication by a power of $R$, Hensel's lemma gives exactly one
unit solution. Simplicity also shows that the centre function on the
domain has a simple zero at $z=r$. This point of the cylinder fibre
has multiplicity one.
\end{proof}

\paragraph{Pairs.}
The pairs are $(h,u)$ at $i=1,5,15,18$, and $(b,q)$ at $i=8$.
Write $s,t$ for the respective contact parameters. In
\eqref{eq:primary-contact-map}, collect the terms of each $P_v$ by
their powers of $c_i$ and of the factor for the other contact. The
centre equations become
\[ 1+Ms^{-\epsilon}\frac{1-t}{s-t}=0, \qquad U+\left(V+\frac{W}{t}\right)\frac{1-s}{t-s}=0, \]
where $\epsilon=1$ for $i=5,8$ and $\epsilon=0$ otherwise. Write
$V=LV_0$, $W=Lc_iW_0$, and $M=Lc_i^\epsilon m$. The coefficients
$U,V_0,W_0$ have residue one. The following monomials $L,m$ both
have valuation greater than $100\delta$.
\[
\begin{array}{c|c|c}
 i&L&m\\\hline
 1,15,18&c_{14}c_{16}c_{20}c_3c_4&c_{10}c_2c_5\\
 5&c_{14}c_{16}c_{20}c_3c_4&c_{10}c_2\\
 8&c_{11}c_{17}c_4&c_{10}c_2c_6.
 \end{array}
\]
If $\epsilon=0$, elimination gives
\[ s=(1+M)t-M,\qquad t=-\frac{(1+M)W}{UM+(1+M)V}. \]
Both parameters have valuation $\delta$, and $s-t=M(t-1)\ne0$.
The linear equations give a unique simple solution.
If $\epsilon=1$, the second equation gives
$s=\frac{Ut^2+Vt+W}{Ut+Vt+W}$.
The first reduces, after removing the inadmissible factor $t-1$, to
\[ UVt^3+\bigl(M(U+V)^2+UW+V^2\bigr)t^2 +2W\bigl(M(U+V)+V\bigr)t+(1+M)W^2=0. \]
Writing $\ell=\nu(L)$, the coefficient valuations, from constant to
cubic, are $2\ell+2\delta,2\ell+\delta,\ell+\delta,\ell$.
The Newton polygon gives one simple root of valuation $\delta$ and
two roots of valuation $(\ell+\delta)/2>2\delta$.
For the admissible root, $\nu(s)=\delta$ and $s-t=-M(1-t)/s\ne0$.
Thus each of the five pairs contributes one.

\paragraph{Triples of types $g,r,q$.}
At $i=11,14$, let $s,r,t$ be the parameters of the contacts of
types $g,r,q$, respectively. With $a=c_4$, the $g$-equation gives
$s=(1+a)r-a$.
Set $V=(r-t)/(1-t)$ and $\widetilde V=(t-r)/(1-r)$.
Substitution gives the other two centre equations in the table.
\[
\begin{array}{c|c|c}
 i&r\text{-equation}&q\text{-equation}\\\hline
 11&A+K(B+Y/r)/V=0&1+c_{11}a(B+Y/t)/(t\widetilde V)=0\\[1mm]
 14&A(r)+K(r)(B+L/r)/V=0&1+c_{11}a(B+L/t)/\widetilde V=0.
 \end{array}
\]
We use $\equiv$ for equality of residues. At $i=11$ the coefficients satisfy
\[ A\equiv1,\qquad K=\frac{a(1+c_{14}(1+a))}{1+a},\qquad \nu(B)>100\delta,\quad \nu(Y/B)>100\delta. \]
For $i=14$, they satisfy
\[ A(r)=A_0+T/r,\quad A_0\equiv1,\quad K(r)=\frac{a}{1+a}\left(1+\frac{(1+a)c_{14}}r\right), \]
with $\nu(B),\nu(L/B),\nu(T)>100\delta$.
These coefficients are obtained by collecting terms of the normalized
exchange polynomials in \nolinkurl{anc/e7_calibration.json}, keeping
all eighteen frozen variables independent. Their monomial factors give
the indicated valuations.

Write $H=K(B+Y/r)/A$ for $i=11$ and $H=K(r)(B+L/r)/A(r)$ for
$i=14$. The $r$-equation reads $V=-H$, so $t=(r+H)/(1+H)$.
Throughout $0<\nu(r)<2\delta$, we have $\nu(H)>2\delta$.
Thus $t$ and $s$ have the same valuation as $r$.
At $i=11$, the $q$-equation becomes
\[ t=-c_{11}\frac{aA}{K}(1+H) \frac{B+Y/t}{B+Y/r}. \]
The factor multiplying $-c_{11}$ has residue one, so $\nu(r)=\delta$.
Write $r=c_{11}R$. The unit factors in the fractions have residue one,
so clearing denominators gives the residue equation $R+1=0$ up to
a unit at $R=-1$. Its root is simple, and Hensel's lemma gives
exactly one lift.

At $i=14$, the equation instead becomes
\[ 1+\frac{(1+a)c_{14}}r =-c_{11}(1+a)A(r)(1+H) \frac{B+L/t}{B+L/r}. \]
Its right side has positive valuation, so again $\nu(r)=\delta$.
Writing $r=c_{14}R$ again gives the simple residue equation $R+1=0$.
Hensel's lemma gives a unique lift. In both cases $H\ne0$ at the
solution: for $i=14$ this follows from the nonzero right-hand side
of the last equation. Hence $t-r=H(1-r)/(1+H)$ is nonzero. Its
valuation exceeds that of $s-r=-a(1-r)$, so the three contacts are
distinct. The eliminations are reversible there, and the simple root
gives a reduced point of the incidence scheme.

\paragraph{The triple $e,f,u$.}
At $i=10$, write $z=c_{10}$, $a=c_2$, and let $s,t,w$ be the contact
parameters of types $e,f,u$, respectively. Collecting terms in the
three centre equations gives
\[
\begin{aligned}
 &(s+zaZ)(s-w)+zaA(1-w)=0,\\
 &t(t-w)+a(B+zY/t)t(1-w)=0,\\
 &B+zY/w+(C+zLY/w)V+A V/U+D V^2=0,
 \end{aligned}
\]
where $U=(w-s)/(1-s)$ and $V=(w-t)/(1-t)$.
To specify the coefficients, let $V_e=(s-w)/(1-w)$ and
$V_f=(t-w)/(1-w)$. In these variables $P_e=1+zaZ/s+zaA/(sV_e)$
and $P_f=1+a(B+zY/t)/V_f$. The last equation is the expansion
of $P_u$ in powers of $U,V$ and $w^{-1}$. In the normalized
exchanges, $B$ has residue one and $a,A,Y,Z,C,D,L$ have valuation
greater than $100\delta$. Moreover, $A$ contains the terms $c_{13}$
and $c_6$, and $Z=c_{11}c_{17}c_4c_8(c_{13}+c_6)$, so
$\nu(Z/A)>100\delta$.

Fix $w$ with $0<\nu(w)<2\delta$. The first two equations are
quadratic in $s$ and $t$, respectively. In each equation, division
by $w^2$ and substitution of $s/w$ or $t/w$ as variable gives
the reduction $X(X-1)$. The lift of $1$ satisfies
$\nu(s-w)>2\delta$ or $\nu(t-w)>2\delta$, respectively, by the
original equation. The product of the two roots shows that the
other root has valuation greater than $2\delta$. For the roots in
the annulus,
\[ U=\frac{zaA}{s+za(Z+A)},\qquad V=\frac{a(B+zY/t)}{1+a(B+zY/t)}. \]
Substitution in the third equation gives $B(1+w/z)$ up to terms of
valuation greater than $\min(0,\nu(w)-\delta)$. Hence $\nu(w)=\delta$
at any solution. Write $w=zW$, $s=w+aAS$, and $t=w+aT$. Divide the
first two equations by $zaA$ and $at$, respectively, and multiply
the third by $S$. The residue equations are
\[ WS+1=0,\qquad T+1=0,\qquad S+T=0. \]
Their unique solution is $(W,S,T)=(-1,1,-1)$. The denominators after
rescaling are units there, and the reduced Jacobian has determinant
$-1$. The multivariate Hensel lemma gives one simple lift. Conversely,
the first two equations force $S$ and $T$ to be units whenever
$\nu(w)=\delta$ and $s,t$ lie in the annulus. Thus every admissible
solution is this lift. The contacts are distinct because
$\nu(s-w)=\nu(a)+\nu(A)>\nu(a)=\nu(t-w)$.

\begin{proof}[Proof of Proposition~\ref{prop:direct-facet-counts}]
Lemma~\ref{lem:e7-single-calibration} gives coefficient one at the
twelve facets with a single contact. At each of the remaining eight
facets the preceding calculations give one reduced point of the
cylinder fibre. Since the support bounds allow no other nonzero
contact vector, these are all the nonconstant wall terms.
\end{proof}

\subsubsection{The first mutations and boundary functions}
\label{app:direct-intrinsic-functions}

Consistency of wall crossing \cite[Proposition~20.35]{KY} gives the
intrinsic expansion in each adjacent chart by the binomial
transformation at its facet. Lemma~\ref{lem:positive-denominator}
shows that these expansions are Laurent polynomials. Thus the
intrinsic functions are Laurent in the initial chart and all twenty
adjacent charts. Their intersection is the upper LP algebra by the
starfish theorem \cite[Theorem~1.3]{Fei}.

Let $\Delta^{(i)}=N\beta^{(i)}$ and let $\mathbf m_i$ be the
exponent of the normalizing monomial of the $i$th mirror exchange.
The label of the first mutation is
$m_i'=-[\Delta^{(i)}]_- -\mathbf m_i-e_i$, where $[\,\cdot\,]_-$
takes the coordinatewise minimum with zero. At $m_i'$ the support
inequalities bound $\sum_v\beta_v$ by the number of contacts in
$\beta^{(i)}$ and admit only $0$ and $\beta^{(i)}$. On these two
monomials, adjacent Laurent divisibility requires the coefficients
to agree. The least coefficient is one, so the theta function with
label $m_i'$ is $v_i'$.

For each of the eighteen boundary labels, take the support bound
of \S\ref{subsec:freudenthal-support-bounds}. Every negative
coordinate exponent is $-1$. In a coefficient divisible by an exchange
binomial, the terms occur in pairs whose exponents differ by an odd
multiple of the difference of the two exchange exponents. Modulo the
binomial, the paired monomials are negatives of one another, so their
coefficients agree. Joining each such pair gives a connected graph
on the allowed monomials for every label. All coefficients therefore
equal the least coefficient, which is one. This gives exactly $W_j$
in each case. The eighteen systems, their normalized solutions and
maximal minors of determinant $\pm1$ are recorded in
\nolinkurl{anc/e7_boundary_certificates.json}.

After restoring the coefficient torus, the intrinsic image
$\mathscr R_{E_7}$ satisfies
\[ \mathscr S_{E_7}[v_i,v_i',W_j]\subseteq\mathscr R_{E_7}\subseteq\mathcal U(\Sigma_{E_7}^\vee). \]
Inverting all $v_i$ gives the initial torus. If $d_i=\prod_{j\ne i}v_j$,
the two outer algebras have the same localization at $d_i$. Indeed,
only the initial and $i$th adjacent Laurent charts impose conditions
there. Thus
\[ \mathscr R_{E_7}[d_i^{-1}]=\frac{\mathscr S_{E_7}[v_j^{\pm1}:j\ne i][v_i,V_i]}{(v_iV_i-E_i)}, \]
where $V_i$ is $v_i'$ times its normalizing monomial. We next show
that these open sets meet every prime divisor.

\subsubsection{Linear inequalities for the divisorial valuations}
\label{app:direct-global}

Consider a valuation as in Proposition~\ref{prop:direct-rigidity},
and write $w=(\nu(v_1),\ldots,\nu(v_{20}))$. The set
$\mathscr F=\{v'_1,\ldots,v'_{20},\overline W_0,\ldots,\overline W_{17}\}$
contains $24$ distinct Laurent polynomials. Each depends only on the
mutable coordinates and has at most five terms. We may use
$\overline W_j=W_j/\epsilon_j$ because the eight coefficient
characters are units. They have value zero and contribute their
$d\log$ factors to the full logarithmic volume form.

Suppose $w\ne0$. Consider a $w$-homogeneous irreducible factor $q$
of an initial form which, up to a Laurent monomial, defines the
centre in the torus of weight-zero characters
\cite[Proposition~B.9]{ThetaBases}. Assume first that $q=A v_p+B$,
where $A=cv^a$ is a Laurent monomial with $c\ne0$, and $A,B$ are
independent of $v_p$. Below we check this condition for every possible
$q$. Choose $\alpha\in\Supp q$ and write
$\gamma=\langle\alpha,w\rangle$ for its weight. Factor the
coordinatewise least Laurent monomial from each $f\in\mathscr F$ to
write $f=v^\ell P(v)$ with $P$ a polynomial. Set $d=\deg_{v_p}P$.
In the new variable $u=A v_p+B$, expand
\[ A^dP\bigl(v_p=(u-B)/A\bigr)=\sum_{j\ge0}u^jR_j(v_{\ne p}). \]
Regularity of $f$ implies
\begin{equation}
\label{eq:direct-linear-inequality}
 \langle\ell+e-da+j\alpha,w\rangle\ge-j
 \qquad(e\in\Supp R_j).
\end{equation}
Indeed, assign weight $\gamma$ to $u$ and consider a nonzero
homogeneous part of weight $h$ in the sum. Let $j_0$ be its least
power of $u$. After division by $u^{j_0}$ its constant coefficient
is a nonzero Laurent polynomial in the other variables. It remains
nonzero at the generic point of $q=0$, where $v_p=-B/A$ and the
other variables are algebraically independent. This homogeneous part
has order exactly $j_0$ along $q=0$.
Apply \cite[Proposition~B.9]{ThetaBases} with the weight-zero
equation $q/v^\alpha$. The valuation of $f$ is the minimum of
$\langle\ell-da,w\rangle+h+j_0$ over the homogeneous parts, so
regularity makes each of these numbers nonnegative. For each term,
$h=\langle e,w\rangle+j\gamma$ and $j\ge j_0$, giving
\eqref{eq:direct-linear-inequality}.

\begin{proof}[Proof of Proposition~\ref{prop:direct-rigidity}]
Use the exchanges, normalizing monomials and boundary functions of
\S\ref{sec:e7-mirror}. If every monomial in every member of
$\mathscr F$ has nonnegative value, a nonnegative rational combination
of these inequalities gives $\sum_iw_i\le0$. Since $w\ge0$, this
forces $w=0$.

Otherwise some $f\in\mathscr F$ has negative minimum weight. By
\cite[Proposition~B.9]{ThetaBases}, an irreducible factor of its
initial form defines the centre up to a Laurent monomial.
To include every possible initial form, take the sums over all subsets
of two or more terms in each member of $\mathscr F$. The $100$ sums
have $80$ distinct nonmonomial irreducible factors up to associates.
Each is linear in some $v_p$, with monomial leading coefficient and
nonzero constant coefficient in $v_p$. In particular, these factors
remain irreducible after adjoining the coefficient characters, and
\eqref{eq:direct-linear-inequality} applies.

The one-parameter torus determined by $w$ fixes each prime factor of
a $w$-homogeneous Laurent polynomial up to a scalar, since its
connected action preserves the finite set of irreducible components
and the support of each factor. Thus each factor is homogeneous. For each
candidate $q$, we have $\langle\alpha-\alpha',w\rangle=0$ for all
$\alpha,\alpha'\in\Supp q$. Write these equations as $H_qw=0$ and
write the inequalities \eqref{eq:direct-linear-inequality}, taken
over all $f\in\mathscr F$, as $A_qw\ge b_q$. There are rational
vectors $\lambda_q\ge0$ and $\mu_q$ satisfying
\[ \lambda_q^tA_q+\mu_q^tH_q\le-(1,\ldots,1),\qquad -\lambda_q^tb_q\in\{0,1\}. \]
Multiplying by $w\ge0$ gives $\sum_iw_i\le-\lambda_q^tb_q$.
The bound is zero for seventy factors and one for the ten distinct
mirror exchange polynomials. The factorizations, inequalities and
rational multipliers, including those for the first case, are given
in \nolinkurl{anc/e7_divisor_certificates.json}. Since the $w_i$
are nonnegative integers, $w$ is zero or a standard basis vector.
\end{proof}

\subsection*{Ancillary calculations}
The ancillary files contain the coefficient equations for the Cayley
plane and the Freudenthal boundary functions, the normalized
Freudenthal exchanges, the $56$ coordinate expansions, and the
inequalities for the divisorial valuations. The accompanying scripts
verify the $144$ quadrics, the first mutations, the $204$ divisibilities in the
adjacent charts, and the primality calculations. The conventions
and instructions are in \nolinkurl{anc/README.md}.

\section*{Declaration of generative AI and AI-assisted technologies}
The author used ChatGPT to help explore and formulate most of the
proofs. The author subsequently revised and independently verified
all arguments and takes full responsibility for the mathematical
content of the paper.

\end{document}